\documentclass[11pt,a4paper]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage[a4paper,textwidth=151mm,top=27mm,bottom=27mm,headheight=22pt,headsep=11pt,footskip=28pt]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools,booktabs,tabularx,array,enumitem,fancyhdr}
\usepackage[expansion=false]{microtype}
\usepackage{xcolor}
\definecolor{ink}{HTML}{163653}
\definecolor{sea}{HTML}{11625F}
\definecolor{quiet}{HTML}{506070}
\usepackage[unicode,colorlinks=true,linkcolor=ink,citecolor=sea,urlcolor=sea,bookmarksnumbered=true,pdfencoding=auto,psdextra]{hyperref}
\hypersetup{pdftitle={The p-curvature conjecture for Gauss-Manin summands}, pdfauthor={AI-generated manuscript},
 pdfsubject={A proposed proof using arithmetic tensor geometry and Hodge filtrations},
 pdfkeywords={Gauss-Manin, p-curvature, Hodge filtration, geometric monodromy}}
\usepackage{bookmark}
\usepackage{titlesec}
\titleformat{\section}{\large\bfseries\color{ink}}{\thesection.}{.55em}{}
\titleformat{\subsection}{\normalsize\bfseries\color{ink}}{\thesubsection}{.65em}{}
\titlespacing*{\section}{0pt}{3ex plus .7ex minus .25ex}{1.1ex}
\titlespacing*{\subsection}{0pt}{2.1ex plus .4ex minus .2ex}{.8ex}
\setlist{leftmargin=1.75em,itemsep=.32em,topsep=.38em,parsep=0pt}
\renewcommand{\headrulewidth}{.35pt}
\renewcommand{\headrule}{\hbox to\headwidth{\color{quiet}\leaders\hrule height \headrulewidth\hfill}}
\numberwithin{equation}{section}
\newtheorem{theorem}{Theorem}[section]
\newtheorem*{mainthm}{Main theorem}
\newtheorem{prop}[theorem]{Proposition}
\newtheorem{lem}[theorem]{Lemma}\newtheorem*{gridlemma}{Lemma}
\newtheorem{cor}[theorem]{Corollary}
\theoremstyle{definition}
\newtheorem{hyp}[theorem]{Hypothesis}
\newtheorem{example}[theorem]{Example}

\newcommand{\A}{\mathbf A}\newcommand{\Z}{\mathbf Z}\newcommand{\Q}{\mathbf Q}
\newcommand{\C}{\mathbf C}
\newcommand{\bbP}{\mathbf P}\newcommand{\one}{\mathbf 1}
\newcommand{\g}{\mathfrak g}\newcommand{\dR}{\mathrm{dR}}
\newcommand{\et}{\mathrm{\acute et}}
\newcommand{\Gal}{\operatorname{Gal}}\newcommand{\Gr}{\operatorname{gr}}
\newcommand{\tr}{\operatorname{Tr}}\newcommand{\Lie}{\operatorname{Lie}}
\newcommand{\End}{\operatorname{End}}\newcommand{\Hom}{\operatorname{Hom}}
\newcommand{\im}{\operatorname{im}}\newcommand{\pr}{\operatorname{pr}}
\newcommand{\Fil}{\operatorname{Fil}}\newcommand{\rk}{\operatorname{rk}}
\newcommand{\cO}{\mathcal O}
\newcommand{\wt}[1]{\widetilde{#1}}\newcommand{\ord}{\operatorname{ord}}
\newcommand{\eps}{\varepsilon}\newcommand{\size}{\operatorname{size}}

\newcommand{\arref}[2]{\href{https://arxiv.org/abs/#1}{#2}}
\newcommand{\oa}[2]{\href{https://github.com/openai/math/blob/2c4c41bc28c6b9ea621a8ca587988cfff55c269c/preprints/#1-December-11-2026/build/main.tex}{#2}}
\newcommand{\linecite}[3]{\href{https://github.com/openai/math/blob/2c4c41bc28c6b9ea621a8ca587988cfff55c269c/preprints/#1-December-11-2026/build/main.tex\#L#2-L#3}{#2--#3}}
\newcommand{\acl}[2]{\linecite{Adelic-comparison-for-tensors-and-Hodge-filtrations}{#1}{#2}}
\newcommand{\mpl}[2]{\linecite{Monodromy-and-algebraic-relations-among-periods}{#1}{#2}}
\newcommand{\psl}[2]{\linecite{The-p-adic-Schanuel-conjecture}{#1}{#2}}
\newcommand{\ezl}[2]{\linecite{Effective-Zilber-Pink-for-mixed-Shimura-varieties}{#1}{#2}}
\begin{document}
\thispagestyle{plain}
\noindent{\sffamily\footnotesize\bfseries\color{sea} ARITHMETIC GEOMETRY\hfill AI-GENERATED MANUSCRIPT \quad 13 DECEMBER 2026}
\par\vspace{2pt}\noindent{\color{sea}\rule{\textwidth}{.8pt}}
\par\vspace{13pt}
\noindent{\LARGE\bfseries\color{ink}The \(p\)-curvature conjecture for\\[3pt]Gauss--Manin summands\par}
\vspace{9pt}
\noindent{\large A proposed proof using arithmetic tensor geometry\par}
\vspace{15pt}
\noindent\textbf{Abstract.}
Let \(E\) be a horizontal direct summand of the Gauss--Manin connection of a smooth projective family. We give an argument for finiteness of its monodromy assuming zero \(p\)-curvature almost everywhere on \(E\) alone. We use the centroid of the entire geometric monodromy Lie algebra to reduce a putative counterexample to the vanishing of a specified entry of the first crystalline Frobenius. A family of affine hypersurface complements expresses this entry as a value of a power series on compact cycles. The same compact supports provide a dyadic marking on a formal disc.

To exclude the zero we compare three distances to one point at a finite place. The two endpoints of a segment use different complex comparisons. Its midpoint uses only a restriction of the marking, which survives a possible jump in Betti rank. A separate test on a single arithmetic column identifies the required line under a change of complex embedding. We also give a criterion in terms of cycle lengths that uses only the classical reduction and applies, in particular, to a quadratic Betti centroid.
\par\vspace{10pt}
\noindent{\small\color{quiet}\textbf{Keywords}\quad \(p\)-curvature, Gauss--Manin connection, crystalline Frobenius, Hodge filtration}
\par\vspace{19pt}
\noindent{\color{sea}\rule{.18\textwidth}{.8pt}}
\par\vspace{5pt}
\noindent\textbf{Status and dependencies.}
This article was generated by AI. It presents a proposed proof for mathematical scrutiny. The argument uses results from the December 2026 preprints \cite{AC,MP,PS,EZ}, with the underlying tensor geometry of \cite{ATG}. The specific results used and their roles are identified in Section~\ref{same-family}. Source-line references link to a fixed edition. The soundness of the proof depends on those results. This manuscript has not undergone independent human peer review.
\clearpage
\begingroup
\setcounter{tocdepth}{1}
\small
\tableofcontents
\endgroup
\vspace{7pt}
\noindent\textbf{Guide to the argument.}
Sections~\ref{classical} and~\ref{arc} construct the obstruction and its two realizations. The numerical contradiction is Theorem~\ref{criterion}. It isolates two comparison statements for later proof. Proposition~\ref{relativeprop} and Section~\ref{transfercheck} establish the moving comparison, and Proposition~\ref{static-prop} gives the fixed one. The argument concludes in Section~\ref{conclusion}.

\smallskip
\noindent\textbf{Notation.}
The prime \(p\) is the place of the crystalline comparison. Two is the coefficient prime for the finite labels. The positive integer \(k\) controls the asymptotic estimates and is unrelated to either prime. The left and right complex charts have coordinates \(t=y\) and \(x=y-p\). The comparison uses one evaluation over \(p\), in the right chart, and two expansions of the unmarked terms. The term with the full mark is estimated directly in one direction.
\clearpage

\section{The problem for a single summand}\label{intro}
Let \(f:Y\to X\) be a smooth projective morphism with \(X\) a smooth connected complex algebraic variety. Put
\[
  H^j=R^jf_*\Omega^\bullet_{Y/X},\qquad
  (E,\nabla)=\im(e:H^i\to H^i),\qquad e^2=e,\quad \nabla e=0.
\]
We use the following convention. The family, the connection and the projector spread over an integral finitely generated \(\Z\)-algebra. On a dense open of this arithmetic base and at every closed point there, we assume
\begin{equation}\label{pc}
             \psi_E(D)=\nabla_D^p-\nabla_{D^{[p]}}=0
\end{equation}
for all local derivations \(D\) on the reduced base variety. We impose no restriction on the complementary summand.

\begin{mainthm}
For \(f\) and \(E\) as above, \eqref{pc} implies that the complex monodromy of \(E\) is finite. Equivalently, \(E\) admits a basis of algebraic horizontal sections on a finite \'etale cover of \(X\).
\end{mainthm}

The equivalence follows from regular singular comparison, since the Gauss--Manin connection is regular singular and this property passes to direct summands. The finiteness assertion is proved at the end of Section~\ref{static} using the results listed in Section~\ref{same-family}.

Katz's formula for Gauss--Manin connections relates \(p\)-curvature to the graded Hodge connection \cite{Katz}. For a single summand there is a difficulty already at the level of linear algebra. A horizontal projector need not preserve the Hodge filtration. Even if one isolates a complex factor on which the Hodge filtration is parallel, the factor need not carry a full invariant lattice. Andr\'e's use of the Lie algebra of the entire family and its centroid addresses both issues \cite[\S\S 11--16]{Andre}. Esnault and Groechenig obtain a result for constituents distinguished by boundary monodromies \cite[Theorem 8.2]{EG}. We impose no such uniqueness condition.

\subsection{A necessary condition for infinite monodromy}
Replace the base by a connected finite \'etale cover so that the Zariski closure \(G\) of the monodromy of \(\bigoplus_j H^j_B\) is connected. The geometric monodromy theorem and semisimplicity give a semisimple Lie algebra \(\g_B=\Lie G\) over \(\Q\). Its centroid is
\[
 F=\{a\in\End_{\Q}(\g_B):[a,\operatorname{ad}x]=0
                       \text{ for every } x\in\g_B\}.
\]
For \(\g_B\ne0\) it is a product of number fields. The set
\(\Omega=\Hom_{\Q\text{-alg}}(F,\overline{\Q})\)
indexes the absolutely simple ideals. Write \(\epsilon_\alpha\) for the corresponding primitive idempotents over \(\overline{\Q}\). At a chosen fibre, let \(A\) be the centroid motive recalled in Section~\ref{classical}, with comparison \(c_1:F_\C\to A_{\dR,\C}\). Put \(e_\alpha=c_1\epsilon_\alpha\). The two actions at issue are
\[
        \alpha\longmapsto g\alpha,\qquad
        \alpha\longmapsto\pi_v\alpha,\quad
        \Phi_{A,v}(e_\alpha)=e_{\pi_v\alpha}.
\]
The former acts on values of embeddings of \(F\). The latter comes from the \emph{first} semilinear crystalline Frobenius at \(v\).

\begin{theorem}[A marked obstruction]\label{obstruction}
Suppose that \eqref{pc} holds and that \(E\) has infinite monodromy. After specialization, finite extension and passage to a finite cover, there are a normal number field \(K\), a point \(s_0\in X(K)\), labels \(\chi,\chi_0\in\Omega\), and \(g\in\Gal(K/\Q)\) with the following properties.
\begin{enumerate}[label=\textup{(\roman*)}]
\item The ideal \(\g_{\chi_0}\) acts nontrivially on \(E\). The graded Hodge connection on \(\g_\chi\) is nonzero in characteristic zero.
\item We have \(g\chi=\chi_0\). For every sufficiently good unramified place \(v\mid p\) with arithmetic Frobenius \(g\),
\begin{equation}\label{bad}
               \pr_{\chi_0}\Phi_{A,v}(e_\chi)=0 .
\end{equation}
There are infinitely many such places.
\item For any one such \(v\) outside a fixed finite set, there is a scalar series \(H(y)\in K[[y]]\) converging at \(y=p\) in \(K_v\), obtained by the construction in Section~\ref{arc}, with \(H(p)=\pr_{\chi_0}\Phi_{A,v}(e_\chi)\).
\end{enumerate}
\end{theorem}

In a split finite \'etale algebra the entry in \eqref{bad} can only be zero or one. The distinction between its value and the cycle type of \(\pi_v\) is essential. Example~\ref{V4} gives two totally real \'etale algebras that become isomorphic at every completion and have different orbit decompositions.

\subsection{What the comparison must prove}
Theorem~\ref{obstruction} uses classical geometry. To rule out \eqref{bad} we use two comparisons. The first input identifies one algebraic de Rham line under change of complex embedding. The second compares three distances at a single finite place. The same finite-place point must occur in all three comparisons. A bound for the first distance in one direction suffices.

We give the finite-time inequality in Section~\ref{metric}, the Hodge data detecting a discrepancy in Sections~\ref{filters}--\ref{defect}, and the conditional conclusion in Theorem~\ref{criterion}. The method of \cite{ATG,AC,MP,PS,EZ} assigns a metric quantity to a filtration and a subgroup of a finite reduction of the underlying lattice. Its usefulness here depends on keeping the subgroup prescribed while the filtration changes.

We proceed in three stages.
\begin{enumerate}
\item Sections~\ref{unitgeometry} and~\ref{construction} give the geometric inputs. A fixed checkpoint and moving hyperplane sections serve different purposes. The former provides integral arithmetic columns. The latter detect scalar endomorphisms and allow the construction of the required filtrations.
\item Sections~\ref{rows} and~\ref{selection} treat the moving family. In the two subtracted volumes the full mark cancels, permitting re-expansion at the other centre. In the remaining volume only an upper estimate is available. The local inputs to this part are collected in Section~\ref{same-family}.
\item Section~\ref{static} applies the same construction to a constant family at two embeddings. One reading detects both failure of rationality and failure of incidence with an algebraic line. The last step is the proof of the main theorem in Section~\ref{conclusion}.
\end{enumerate}
The two statements called hypotheses in Section~\ref{defect} are intermediate assertions. Neither is imposed on the family or the projector.

\section{The predecessor of an effective ideal}\label{classical}
\subsection{Specialization and connected monodromy}
All data descend to a field of finite type over \(\Q\). Shrinking \(X\) to a smooth dense open preserves the monodromy image, since the induced map on fundamental groups is onto. Choose a smooth projective compactification of this open with simple normal crossings boundary. Spread the pair, its boundary strata, the family and the relative horizontal idempotent over a smooth parameter variety. Restrict to an open on which the compactification and the boundary strata are smooth over the parameter variety. Work on the complex component containing the point determined by the original field embedding.

The resulting family of pairs is locally topologically trivial. Indeed one can lift smooth vector fields from the parameter variety tangent to every boundary component, using relative normal crossing coordinates and a partition of unity. Properness allows local integration. The total Betti local system therefore identifies the representations on nearby open fibres with one representation \(\rho\). On a local section the idempotents give a continuous family \(e(t)\) in \(\End_\rho\). If \(e_0=e(t_0)\), then
\[
        a(t)=e(t)e_0+(1-e(t))(1-e_0),\qquad
        e(t)a(t)=a(t)e_0,\qquad a(t_0)=1 .
\]
Thus the image representations are locally isomorphic, even though the projector is only relatively horizontal. A point over \(\overline{\Q}\) on the component preserves infinite monodromy. After clearing finitely many denominators, its specialization has \eqref{pc} at almost every place, by base change of \(p\)-curvature. Passing to the finite-index kernel of \(\pi_1(X)\to\pi_0(G)\) for the original monodromy closure and enlarging the field of definition preserves both properties. Choose a rational point \(s_0\) after a further finite extension.

\subsection{The motivic projector}
We may take the relative dimension to be a single integer \(d\), multiplying open and closed components of smaller dimension by projective spaces if necessary. Pullback and a fixed section split the original cohomology off the enlarged one. Put
\[
 \mathcal D=\bigoplus_j\End(H^j)=N(d),\qquad
 N=H^{2d}_{\dR}(Y\times_XY/X).
\]
The identification is given by Poincar\'e duality and the K\"unneth decomposition. By \cite[14.1.1--14.3.4]{Andre}, the inclusion \(\iota:\g_{s_0}\hookrightarrow\mathcal D_{s_0}\) and its Lie bracket have motivated realizations over a finite extension. The centroid \(A\) is the kernel of the commutator map with the adjoint action. These constructions apply to the entire Lie algebra. They do not require a motivated realization of \(e\).

Use the sum of the ordinary trace pairings on the degree blocks. On each simple ideal its restriction is nondegenerate, as is seen on a compact real form by unitarizing the restricted representations. Distinct ideals are orthogonal by invariance. With \(B:\mathcal D\to\mathcal D^\vee\) the pairing, the projector
\[
            P=\iota(\iota^\vee B\iota)^{-1}\iota^\vee B
\]
at \(s_0\) is motivated. The degree projectors allow the use of ordinary traces even with a signed cohomological convention. The comparison \(c_1\) has algebraic entries since the isomorphism scheme of two finite \'etale algebras is finite \'etale. Enlarge \(K\) to contain a splitting field and all these entries.

The projectors \(P_\alpha=e_\alpha P\) commute with geometric monodromy. They extend horizontally by regular singular comparison. They descend to \(K\) on an affine open since extension of constants commutes with the kernel defining horizontal sections, and evaluation at \(s_0\) is injective. In each fibre the entire Lie algebra is a Hodge substructure. The connected Hodge torus preserves the bracket and acts trivially on the finite set of primitive central idempotents. Thus the \(P_\alpha\) preserve the filtration. Neither this observation nor the existence of \(P\) implies that each \(P_\alpha\) is motivated.

\subsection{A calculation on the integral lattice}
After shrinking, the fibres of the model of the base are geometrically integral. Spread the finitely many projectors, the filtered splittings and the Hodge bundles. Away from finitely many places the de Rham and crystalline lattices are free locally, formation of the Hodge bundles commutes with base change, and the Hodge spectral sequence degenerates. Fix an unramified place \(v\mid p\) there. Work at the section over \(\mathcal R=W(\kappa_v)[[T_1,\dots,T_l]]\), with Witt Frobenius on the coefficients and \(\varphi(T_j)=T_j^p\). This lift is induced by formal \'etaleness from coordinates vanishing on the section. Let \(\Phi:\varphi^*N\to N\) be the integral crystalline Frobenius.

Since the action of \(A\) and \(P\) at the section are motivated, the crystalline comparison there gives
\begin{equation}\label{intertwine}
                \Phi\,\varphi^*P_\alpha=P_{\pi_v\alpha}\Phi .
\end{equation}
The Tate factor cancels on the two sides. The difference is a horizontal homomorphism whose constant term vanishes. In \(K_v[[T_1,\ldots,T_l]]\) the connection equation forces it to vanish degree by degree. Injectivity of the map from the free integral lattice gives \eqref{intertwine} over \(\mathcal R\).

\begin{lem}\label{predecessor}
If the \(p\)-curvature on \(P_{\pi_v\alpha}\overline N\) is zero, then the Hodge filtration on \(P_\alpha\overline N\) is horizontal. Here a bar denotes reduction modulo \(p\).
\end{lem}
\begin{proof}
Write \(F_0\) for the absolute Frobenius on the reduced base. The Hodge side of the relative Mazur--Ogus comparison, as in \cite[Theorem 2.2 and the formula following it]{Levin}, gives
\begin{equation}\label{mazur}
     M^i=\Phi^{-1}(p^iN),\qquad
     \im(M^i\longrightarrow F_0^*\overline N)=F_0^*\Fil^i\overline N .
\end{equation}
Apply the formula over the displayed Witt power series ring. Local freeness of the cohomology and degeneration on the fibres hold by the spread chosen above. We have excluded the finitely many primes in the dimension bound of the comparison.

For \(u\in\Fil^i(P_\alpha\overline N)\), choose \(x\in M^i\) lifting \(F_0^*u\), and apply \(\varphi^*P_\alpha\). Equation~\eqref{intertwine} ensures that the result, again denoted \(x\), still belongs to \(M^i\). Set \(y=p^{-i}\Phi x\). Write \(D=\nabla_{\partial_{T_j}}\), and \(D'\) for the pullback connection in that direction. Modulo \(p\), the restricted \(p\)-th power of the coordinate derivation is zero. Thus \(D^py\in pN\). The pullback connection modulo \(p\) differentiates only the coefficients, so \((D')^p\equiv0\bmod p\). Horizontality gives
\[
 z=p^{-1}(D')^px\in\varphi^*N,\qquad \Phi z=p^{i-1}D^py\in p^i N .
\]
Write \(x=\varphi^*\tilde u+pw\) for any integral lift \(\tilde u\). The identity
\(D'(\varphi^*\tilde u)=pT_j^{p-1}\varphi^*(D\tilde u)\)
gives
\[
             \bar z=(p-1)!\,F_0^*(Du)=-F_0^*(Du).
\]
Indeed the remaining \(p-1\) derivatives act only on \(T_j^{p-1}\) modulo \(p\) after division. As \(z\in M^i\), \eqref{mazur} and faithful flatness of \(F_0\) put \(Du\) in \(\Fil^i\overline N\). The ideal is horizontal. This works in each direction, and faithful flatness of completion gives the assertion on a neighbourhood. The graded map then vanishes on the irreducible special fibre.
\end{proof}

\subsection{Selecting the prime}
Since \(G\) is connected, some absolutely simple ideal \(\g_{\chi_0}\) acts nontrivially on \(E\). Its map to \(\End E\) is injective by simplicity. Spread this injection with locally free cokernel on a dense open. Equation~\eqref{pc} and functoriality now imply zero \(p\)-curvature on this ideal for almost all places.

If the Hodge filtration were horizontal on every ideal in the Betti rational orbit of \(\chi_0\), the sum of those ideals would have parallel Hodge and conjugate filtrations. It is a rational subvariation of a polarizable variation of weight zero. The induced positive Hodge metric would be parallel. Its intersection with a monodromy-stable Betti lattice is a full lattice. A compact group preserving a lattice has finite image. This contradicts the nontrivial adjoint action of the connected group on that sum.

Choose \(\chi\) in this orbit with nonzero graded connection and fix a nonzero matrix entry at an algebraic point. Enlarge the normal field \(K\) so that this point, the fixed models of Section~\ref{arc} and their good compactifications are defined over it. Kill the finite arithmetic action on \(A_{\et,2}\), which preserves a finite \'etale algebra. Choose \(g\in\Gal(K/\Q)\) with \(g\chi=\chi_0\). Chebotarev gives infinitely many rational primes in its conjugacy class, and choosing a place above each gives precisely \(g\). The matrix entry remains nonzero away from finitely many primes. Lemma~\ref{predecessor} implies \(\pi_v\chi\ne\chi_0\), proving \eqref{bad}. This uses one \(p\)-power Frobenius, even at places of residue degree greater than one.

\subsection{A consequence using only cycle types}\label{cycletype}
Work on the number field model with connected geometric monodromy from Section~\ref{classical}. The following criterion uses only the classical part of the argument. Define
\[
 \mathcal U=\{\alpha\in\Omega:\theta_{\g_\alpha}=0\},\qquad
 \mathcal E=\{\alpha\in\Omega:\g_\alpha\text{ acts nontrivially on }E\}.
\]
Both sets are defined in characteristic zero, after passage to connected monodromy.

\begin{cor}\label{derangement}
If \(F\) is a field and \(|\mathcal U|\le1\), then \eqref{pc} implies that \(E\) has finite monodromy. More generally, if \(E\) has infinite monodromy, then \(\varnothing\ne\mathcal E\subset\mathcal U\). In the case \(\mathcal E=\mathcal U\), the cycle lengths of every element acting on the Betti labels admit a subcollection of sum \(|\mathcal U|\).
\end{cor}
\begin{proof}
For this argument we trivialize the finite arithmetic actions on the centroid for every coefficient prime simultaneously, as in \cite[proof of 13.2.1]{Andre}. Their orders are bounded by a fixed factorial. They are unramified off a fixed finite set, by good reduction away from the coefficient prime and the fact that a crystalline representation with finite image is unramified at that prime. Hermite--Minkowski permits a common finite extension. Enlarge to a normal field containing the label values. At a good \(v\) the local comparison identifies the split algebra, up to marking, with \(F\otimes K_v\) with Frobenius acting on \(K_v\). Thus \(\pi_v\) and the coefficient action of \(\sigma_v\) have the same cycle type.

Exclude the finitely many primes at which any nonzero graded connection becomes zero, using one matrix entry per label. By Lemma~\ref{predecessor}, \(\pi_v^{-1}\mathcal E\subset\mathcal U\). For a completely split prime this gives \(\mathcal E\subset\mathcal U\). In case of equality, \(\mathcal U\) is a union of cycles of \(\pi_v\), so Chebotarev gives the asserted condition. If \(F\) is a field with more than one label, its transitive permutation group contains an element with no fixed point. Indeed the mean number of fixed points is one, and the identity has more than one. This excludes a singleton \(\mathcal E=\mathcal U\). For a single label the rational orbit argument already excludes a horizontal effective ideal.
\end{proof}

For instance, if \(F\) is quadratic there are two labels. The whole rational orbit cannot have horizontal Hodge filtration, so the corollary applies. No comparison of tensor measurements enters this conclusion.

\begin{example}[Local isomorphisms and orbits]\label{V4}
Let \(K'=\Q(\sqrt{13},\sqrt{17})\). Take \(F_1\) to be the product of its three quadratic subfields and \(F_2=\Q\times\Q\times K'\). The Klein four group acts with orbits of sizes \(2,2,2\) on the first set of labels and \(1,1,4\) on the second. Every nonidentity element in either action has two fixed points and two transpositions. All decomposition groups are cyclic. Indeed, only \(13\) and \(17\) ramify, and each splits in the other quadratic field since \(17\equiv4\bmod13\) and \(13\equiv8^2\bmod17\). At infinity all four embeddings are real. Hence \(F_1\) and \(F_2\) become isomorphic at every completion, but the two global algebras are not isomorphic. A single fixed point of the second action can be marked as a compact label without containing any orbit of the first action. This is an obstruction to the group-theoretic inference. It does not construct a geometric counterexample.
\end{example}

\section{An affine family with two specializations}\label{arc}
The two comparisons we will need take place on a common family. A closed algebraic form gives the de Rham input. Compact cycles give a map in the opposite direction. This choice matters because the family need not be proper or topologically locally trivial at its two distinguished parameters.

\subsection{Embedding the centroid}
The inclusion into \(\End(\g_{s_0})\), extension by zero on \(\ker P\) and K\"unneth give motivated inclusions
\[
 A\hookrightarrow\End(\g_{s_0})\hookrightarrow\End(\mathcal D_{s_0})
             \hookrightarrow H^{4d}(Y_{s_0}^4)(2d).
\]
Set \(Z=Y_{s_0}^4,\ j=4d,\ u_0=2d\). We describe the construction for \(H^j(Z)(u_0)\).

\begin{lem}\label{affine}
There exist an integer \(c\ge1\), a polynomial \(G\) on \(\A^{n+c}\) and an affine linear inclusion \(j_0:\A^m\to\A^{n+c}\), where \(m=j+2c\), such that for \(W=\{G\ne0\}\), \(U=j_0^{-1}W\), and \(u_*=u_0+c+1\), we have
\[
             H^j(Z)(u_0)\simeq H^m(W)(u_*)\hookrightarrow H^m(U)(u_*).
\]
The maps respect Betti, de Rham and \'etale realizations, and the corresponding Frobenius structures at all sufficiently good places.
\end{lem}
\begin{proof}
Start with the affine bundle over \(Z\) of hyperplanes in a projective embedding missing the given point. Its total space \(Z'\) is affine. Take a complementary vector bundle for \(TZ'\). Its total space \(Z''\) has trivial tangent bundle, since the tangent sequence splits on an affine scheme. Both operations preserve cohomology. One may also multiply by an affine space so that \(\dim Z''\ge j\).

Embed \(Z''\) in affine space. Its conormal bundle is stably free. Adding zero coordinates makes it free. Lift a global basis to equations. By Nakayama's lemma these generate the ideal on a neighbourhood of \(Z''\), so \(Z''\) is open and closed in their zero scheme. Take a polynomial \(h\) restricting to one on \(Z''\) and zero on the complementary component. Adding the equation \(ht=1\) realizes \(Z''\) as a smooth complete intersection of codimension \(c\) in \(\A^n\), with equations \(F_i\). Set
\[
              G(x,z)=\sum_{i=1}^c z_i F_i(x)-1 .
\]
The divisor \(D=\{G=0\}\) is an affine space bundle of relative dimension \(c-1\) over \(\A^n\setminus Z''\). The two Gysin sequences give
\[
 H^m(W)\simeq H^{m-1}(D)(-1)
     \simeq H^{m-1}(\A^n\setminus Z'')(-1)
     \simeq H^j(Z)(-c-1).
\]
Affine weak Lefschetz gives the required injection on a general \(m\)-dimensional section.

All choices are made before fixing \(v\). Spread the diagrams, including smooth proper compactifications with normal crossings boundary for the fixed affine opens. One way to check the Frobenius factors is to use deformation to the normal bundle for each smooth pair. The comparison on the cones for cohomology with support follows from the natural weak-completion comparison on a finite affine cover and its intersections \cite[Theorem 1.4.4]{CDa}, together with functorial specialization \cite[\S3.2]{CD}. One may spread good compactifications of the finitely many affine opens in this calculation as well. Purity and homotopy invariance identify the two restrictions of the deformation. In the trivial normal bundle of codimension \(q\) the supporting class is the product of the boundary classes of \(dT_i/T_i\). Frobenius multiplies it by \(p^q\). Thus the two boundary identifications contribute \(p^{c+1}\), as required.
\end{proof}

Denote the resulting inclusion by \(J:A\hookrightarrow B=H^m(U)(u_*)\). We also use \(J_W\) for the map to \(H^m(W)(u_*)\). Fix \(v\mid p\) as in Theorem~\ref{obstruction}, with \(p\) odd, and use \(|p|_v=p^{-1}\).

\subsection{The series on compact cycles}
Let \(P_p\) be the coordinatewise \(p\)-power polynomial map and put
\begin{equation}\label{family}
 G_0=G\circ j_0,\quad h_v=\frac{G^g(P_pj_0)-G_0^p}{p},
 \quad \mathcal G(y)=G_0^p+y h_v,\quad U_y=\{\mathcal G(y)\ne0\}\subset\A^m .
\end{equation}
Here the superscript \(g\) on an algebraic object denotes conjugation of its coefficients. The polynomial \(h_v\) is \(v\)-integral. We have \(U_0=U\) and a morphism \(f_p=P_pj_0:U_p\to W^g\), reducing to the composite of \(j_0\) with relative Frobenius. On a punctured good open in the \(y\)-line write \(V_y=H^m(U_y)(u_*)\).

The input \(J_W^g(g(e_\chi))\) has a closed form representative \(\xi/(G^g)^a\) on the affine variety \(W^g\). Define
\[
 \omega(y)=\frac{(P_pj_0)^*\xi}{\mathcal G(y)^a},\qquad v(y)=[\omega(y)] .
\]
This is closed along \(U_y\) by its degree. In \(B_{\dR}[[y]]\) put
\begin{equation}\label{cycseries}
 C(y)=p^{-u_*}\sum_{l\ge0}(-1)^l\binom{a+l-1}{l}
       \left[\frac{h_v^l(P_pj_0)^*\xi}{G_0^{p(a+l)}}\right]y^l .
\end{equation}
All brackets on the right are taken on \(U\). In Betti coordinates use the same Tate convention in source and target.

\begin{prop}\label{twoends}
On a small complex punctured disc, \(C(y)\) reads \(v(y)\) on the compact cycles of \(U\), with the factor \(p^{-u_*}\). In \(K_v\) the series converges at \(p\) and
\begin{equation}\label{end}
                         C(p)=J_{\dR}\Phi_{A,v}(e_\chi).
\end{equation}
\end{prop}
\begin{proof}
A finite basis of compact singular cycles on \(U\) stays inside \(U_y\) for sufficiently small complex \(y\). On their supports the binomial expansion is uniformly convergent and may be integrated term by term.

For the second assertion use the weak completion of \(U\), adjoining \(z\) with \(zG_0=1\). On one sufficiently small strict neighbourhood of the unit polydisc the norm of \(p h_vz^p\) is less than one. The binomial expansion of \(\mathcal G(p)^{-a}=z^{pa}(1+p h_v z^p)^{-a}\) converges on this neighbourhood. It computes the pullback by a lift of relative Frobenius composed with \(j_0\).

For clarity, taking the top cohomology class is continuous on each fixed Banach stage used here. Write the dagger forms in degrees \(m-1,m\) as countable direct limits of Banach spaces \(E_i,V_i\) on shrinking strict neighbourhoods. The quotient \(V^\dagger/dE^\dagger\) is finite dimensional by comparison. Choose representatives \(s:K_v^b\to V^\dagger\) of a basis, defined at all stages after deleting an initial segment. For fixed \(i\) the closed subspaces
\[
 \{(\omega,c,\eta)\in V_i\times K_v^b\times E_j:
                 \omega|_j=s(c)|_j+d\eta\},\qquad j\ge i ,
\]
have projections covering \(V_i\). By Baire's theorem the closure of the projection of some bounded ball contains an open ball. Taking differences and lifting successive errors smaller by a factor \(|p|_v\) gives an actual bounded lift of a ball around zero at that stage. Uniqueness of \(c\) proves the asserted continuity. Thus the series can be evaluated before taking its class. By functoriality and Lemma~\ref{affine}, the normalization in \eqref{cycseries} gives \eqref{end}.
\end{proof}

Choose a \(K\)-linear functional \(\Lambda\) on \(B_{\dR}\) with \(\Lambda J_{\dR}=\pr_{\chi_0}\). Define \(d_1=J_{\dR}(1)\), so \(\Lambda(d_1)=1\). Then
\begin{equation}\label{zero}
                        H(y)=\Lambda C(y),\qquad H(p)=0 .
\end{equation}
This proves the last assertion of Theorem~\ref{obstruction}. The hyperplane defined by \(\Lambda\) will be used on the de Rham side only.

\subsection{A marked quotient of nearby cycles}\label{near}
Let \(\Psi_a\) be the nearby fibre of \(V\) at \(a=0,p\) in a fixed tangent coordinate. Compactly supported specialization followed by duality gives
\[
          r_a:\Psi_a\longrightarrow H^m(U_a)(u_*) .
\]
More precisely take the specialization
\[
 H^m(i_a^*Rf_!\Q(m))\longrightarrow H^m(\psi_{y-a}Rf_!\Q(m))
\]
in ordinary indexing, where \(i_a\) is inclusion of the point. Dualize by the degree-\(m\) trace pairing on the smooth fibres and apply the common twist \(u_*\). The specialization lands in the invariants, so the dual kills \(T-1\) for local monodromy \(T\). These are morphisms of limit mixed Hodge structures, using the specialization of \(Rf_!\) on the parameter line with ordinary cohomological indexing \cite[\S\S8--9,20--22]{Schnell}. Here \(f\) denotes the projection of the open family to the line. A compact cycle in \(U_a\) has a relatively compact neighbourhood \(D\) with \(D\times\Delta\subset\mathcal U\) for a small disc \(\Delta\) about \(a\). Extending its compactly supported dual by zero from this product realizes the specialization on the cycle. In particular \(r_a\) kills the monodromy logarithm. To see surjectivity, take dual compact cycles and algebraic top forms on \(U_a\). Extend the forms by replacing powers of \(\mathcal G(a)\) in their denominators by the corresponding powers of \(\mathcal G(y)\). Their period determinant on the same cycles is nonzero at \(a\) and stays nonzero nearby. This argument uses the top degree of a principal open.

There is also one compatible family of \(2\)-adic maps through the entire formal disc. Put \(\mathcal O=\widehat{\cO_{K,v}^{\rm sh}}\) and \(\mathcal S=\operatorname{Spec}\mathcal O[[y]]\). Use the open immersion \(j:\mathcal U\hookrightarrow\bbP^m_{\mathcal S}\) and projection \(\pi\). For every \(n\), the sheaf
\[
             R^m\pi_* j_!(\Z/2^n)(m)
\]
has the expected fibres by proper base change. On the strictly local base its global sections equal the closed stalk. Over the good open this gives homomorphisms from the constant closed fibre to the variable compactly supported cohomology. Take the inverse limit, divide out torsion and dualize. Use the good model of \(U_0\) to identify the closed and initial fibres. We get a map \(L:V_y\to B\) on the \(2\)-adic side with the indicated common twist. This construction takes no global trivialization of \(V_y\).

In the left tangent coordinate \(L\) is the realization of \(r_0\). On the right, set \(x=y-p\). The substitution is an isomorphism of the two complete local rings because \(p\) belongs to the maximal ideal. Restricting the same sections first at \(x=0\) and then at the punctured generic point gives \(L_{\rm gen}=L_p r_p\) on the right. The equality is relative to these choices of tangent fibres.

To identify \(L_p f_p^*\), lift any ordinary cohomology class on the special fibre of \(W^g\) to its good model. Such lifts exist by smooth proper base change and successive localization along the normal crossings boundary. Pull it back to \(U_p\) and pair it with one of the compactly supported sections. Extension by zero and the trace on \(\bbP^m\) give a constant pairing over the trait. Comparing its fibres gives \(L_pf_p^*=j_0^*F_{\rm rel}^*\) on untwisted cohomology. In particular \(f_p^*\) is injective on the required subspace. This avoids any good-compactification requirement for \(U_p\).

Write \(F_g=A^g_B\) and let \(u_g:F\otimes\Q_2\to F_g\otimes\Q_2\) be the comparison induced by a lift of the arithmetic Frobenius. Its restriction to this finite algebra is independent of the lift by the choice of \(K\). Define the rational Betti subspaces
\[
        I_p=\ker r_p,\qquad
        D_A=r_p^{-1}(f_p^*J_W^g A^g_B),\qquad
        D_A/I_p\simeq F_g .
\]
Use their saturated lattices before reduction to any finite level. The action of arithmetic Frobenius on the Tate twist contributes \(p^{u_*}\), whereas relative Frobenius pulls back untwisted classes by inverse arithmetic transport. Thus, writing \(q_p:D_A\to F_g\) for the displayed quotient,
\begin{equation}\label{quotient}
          \widehat L=p^{-u_*}L,\qquad
          \widehat L|_{D_A}=J_2u_g^{-1}q_p .
\end{equation}
The identity is in the \(2\)-adic realization. Integrality at two is a statement about the composite. For the quotient itself use the image lattice \(q_p(D_{A,\Z_2})\) in \(F_g\otimes\Q_2\). The spaces \(D_A,I_p\) are defined using specialization and pullback independently of the full mark \(L\). The restriction in \eqref{quotient} is fixed by the tangential Galois group after a fixed extension. We make no such assertion for the full right-hand mark.

\begin{example}[A rank jump and the sign of Frobenius]\label{punctures}
Let \(G(X)\in\Z[X]\) be monic, with unit discriminant and unit roots at \(p\), and take \(j_0=1_{\A^1}\) and \(u_*=1\). The initial complement has one puncture per root. The final polynomial is \(G(X^p)\). For a root \(\alpha\), use \(d\log(X-g\alpha)\) on the conjugate complement. At the final point its pullback is \(d\log(X^p-g\alpha)\).
Hensel factorization over the splitting ring gives factors \(D_\xi(y,X)\) specializing to \((X-\xi)^p\) at zero. Their pairwise resultants are units. The sum of residues in one cluster is the leading numerator coefficient of its proper partial fraction with denominator \(D_\xi\). This gives an analytic function of \(y\) throughout the open unit disc. At \(p\), the roots of the factor are precisely the solutions of \(X^p=g\xi\). Hence the normalized cluster sum is \(\mathbf 1_{\xi=\alpha}\). For \(G=X^2-2\) at \(p=3\), the two geometric punctures are exchanged while the two labels of the split rational function algebra on the punctures are fixed. This illustrates the need to distinguish the two actions.
\end{example}

\section{A comparison at finite time}\label{metric}
We isolate the metric argument before specifying the Hodge filtrations. This makes the logical strength of the required comparison explicit.

\subsection{Conventions for measurements}
We use the finite abelian groups and normalized limits in \cite[\S D]{AC} and \cite[\S5]{MP}. For a fixed lattice, a band of digits with endpoints tending to \(a_-,a_+\) consists on the label side of the group
\(2^{l_-}\Z/2^{l_+}\Z\), with \(l_\pm\log2/\log k\to a_\pm\). Each complex coordinate has two real copies. The wire group is the dual of the label group. A subgroup \(H\) of a wire group \(W_0\) gives a quotient of its labels by restriction \(W_0^\vee\to H^\vee\). A reading heats this quotient, leaving its complement at the lower temperature. We normalize the width \(T_0=1/2\) of the original temperature interval \([1/4,3/4]\) to one. The lower anchor is denoted \(o\).

Here are the measurement rules used below, stated as inputs from the cited framework. A capped object \(X\) has a size \(|X|\) relative to the lower anchor. Sizes add under direct sums, and are conserved by taking a subgroup and its quotient. For a subgroup \(H\) write \(X|_H\) for the restriction and set
\[
              m_X(H)=\size(X|_H),\qquad |X|=\size(X).
\]
The objects on one group form a lattice with strictly increasing valuation \(\size\). An arrow \(f:X\to Y\) is a homomorphism with \(f_!X\le Y\), where \(f_!\) denotes the induced image. For a surjective homomorphism this is the quotient object. We use the rules for inverse images, direct sums and graphs in \cite[\S7]{PS}. All statements about sizes and distances refer to the normalized limiting quantities.

A reading of \(H\) gives a ray with velocity \(v_H\) and squared speed \(\lim\log|H|/\log k\). In the associated nonpositively curved space write
\[
 B_X(v)=\lim_{\tau\to\infty}
 \frac{d(X,o+\tau v)^2-\tau^2\|v\|^2}{2\tau},
 \qquad B_X(v_H)=-m_X(H).
\]
The quotients and the origin for readings are taken in the same temperature coordinates. For \(d(X,o)^2\le L\), the expression at any finite \(\tau>0\) lies in
\begin{equation}\label{bus}
                [B_X(v),\, B_X(v)+L/(2\tau)] .
\end{equation}
This follows from the squared-distance comparison along a ray, also used in \cite[\S7]{PS}. For a capped object one can take \(L\) to be an upper bound for the normalized log order of the full group, by \cite[(D7)]{AC}.

\begin{lem}[Nested readings]\label{nest}
For \(I\subset J\) one has \(B_X(v_I+v_J)=B_X(v_I)+B_X(v_J)\) for a capped object \(X\) with the grading and separation rules of \cite[\S10]{MP}.
\end{lem}
\begin{proof}
Convexity and positive homogeneity give the inequality from above. Flow along \(v_J\) for a fixed time \(s\) at least the cap width and call the result \(X_s\). On the flat the flow is translation. Nonexpansion applied to \(X\) and \(o+\tau v\), with \(v=v_I+v_J\), gives
\[
 d(X_s,o+\tau v+s v_J)^2\le d(X,o+\tau v)^2.
\]
Subtract \(\tau^2\|v\|^2\), divide by \(2\tau\) and let \(\tau\) grow. The finite-time error in \eqref{bus} is uniform in the velocity. The limit function on the flat is continuous by the same bound. We obtain
\[
                 B_X(v)\ge B_{X_s}(v)+s\langle v,v_J\rangle.
\]
By finite-time separation, \(X_s\) is the product of the \(J^\vee\) grade translated by \(s\) and its complementary grade. On the first factor \(v_J\) is the full anchor velocity, so the anchor splitting and transitivity of grading give
\[
 B_{X_s}(v)=B_X(v_I)+B_X(v_J)-s(\|v_I\|^2+\|v_J\|^2).
\]
The last parenthesis equals \(\langle v,v_J\rangle\).
\end{proof}

\subsection{The two subgroups}
Let \(U,V\) be objects with subgroups \(S,R\) of their respective wire groups, and put \(T=\rho_!(V|_R)\) on a target group \(B_0\). For a homomorphism \(f:S\to B_0\) and a subgroup \(S'\subset S\), set
\begin{equation}\label{groups}
\begin{aligned}
 J_0&=S\oplus R, & A'&=S'\oplus R,\\
 Z_f&=\{(u,w)\in J_0:f(u)=\rho w\},&
 I&=Z_f\cap A',\qquad K_0=R\cap\ker\rho.
\end{aligned}
\end{equation}
Write \(X=U\oplus V\). Grading by the kernel of the row \((f,-\rho)\) gives
\begin{equation}\label{gap}
      m_U(S)+m_V(K_0)-m_X(Z_f)
        =|f_!(U|_S)\vee T|-|T|\ \ge 0 .
\end{equation}
Indeed the row image is the join, and \(|T|=m_V(R)-m_V(K_0)\). The right side measures the failure of the arrow condition. It can only decrease if the source is replaced by an object mapping into it. Replacing the source by its image under a projection through which \(f\) factors does not change the right side.

Use left and right complex objects \(X_L,X_R\) with corresponding data. In the left fibre write \(e_L\) for \eqref{gap}. In the right fibre write \(e_R\) for the same expression with \(S'\) and \(I\) replacing \(S\) and \(Z_f\). The full map in the right fibre need not be available. Only \(f|_{S'}\) is used there. We write \(D_Q(w)=d(X_Q,o+w)^2\) for a squared reading distance, using the flat at the indicated place \(Q\).

\begin{prop}[Three readings]\label{three}
Suppose that \(J_0=Z_f+A'\) at a third place, that \(I=Z_f\cap A'\) there, and that the corresponding speeds agree with those of the complex tests. Assume the three comparisons
\begin{equation}\label{threeineq}
\begin{aligned}
 D_p(2b v_{Z_f})&\le D_L(2b v_{Z_f})+\eps_2,\\
 D_p(2b v_{A'})&\le D_R(2b v_{A'})+\eps_2,\\
 D_p(b(v_I+v_{J_0}))&\ge D_R(b(v_I+v_{J_0}))-\eps_2
\end{aligned}
\end{equation}
use one point \(X_p\) and the exact reference flat at that place. If the two complex objects satisfy \(d(X_Q,o)^2\le L\), then
\begin{equation}\label{finiteineq}
 e_R\le e_L+\Delta m_U(S)+\Delta m_V(K_0)
                       +\frac{L}{2b}+\frac{\eps_2}{b},
 \qquad \Delta m=m_R-m_L .
\end{equation}
The conclusion also holds for common weighted averages of squared distances over branches, provided the subgroup identities and common point hold on each branch and the lengths in \eqref{finiteineq} are read with the same weights.
\end{prop}
\begin{proof}
Dualizing the subgroup diagram gives \(J_0^\vee=Z_f^\vee\times_{I^\vee}(A')^\vee\). Choose set sections. Over a value of \(I^\vee\) the two extensions may be chosen independently. Add a complementary label for the restriction to \(J_0\). In the resulting four uniform coordinates the velocities are
\[
       v_Z=(1,1,0,0),\quad v_{A'}=(1,0,1,0),\quad
       v_I+v_{J_0}=(2,1,1,0),
\]
where \(v_Z=v_{Z_f}\). Changes of sections are permutations of the colder labels controlled by hotter ones and preserve the exact templates \cite[\S6]{PS}. The last reference in \eqref{threeineq} is the midpoint of the first two. The \(\mathrm{CAT}(0)\) midpoint inequality at \(p\) gives
\[
 D_p(b(v_I+v_{J_0}))\le
 \tfrac12 D_p(2b v_Z)+\tfrac12D_p(2b v_{A'})
                      -b^2\|v_Z-v_{A'}\|^2.
\]
Insert \eqref{threeineq}. Subtract the squared displacement from the origin on each side. The flat parallelogram identity cancels the velocity terms. After division by \(2b\), the three errors contribute \(\eps_2/b\). Apply the lower bound in \eqref{bus} on the left, the two upper bounds on the right, and Lemma~\ref{nest}. Thus
\[
 m_R(I)+m_R(J_0)\ge m_L(Z_f)+m_R(A')-\frac L{2b}-\frac{\eps_2}{b}.
\]
Use \(m_R(J_0)-m_R(A')=m_{U_R}(S)-m_{U_R}(S')\) and \eqref{gap}. The midpoint inequality can be applied on each branch before averaging.
\end{proof}

The proposition makes no grading assumption on \(X_p\). It is important that \eqref{threeineq} uses one point. Even on the real line, two distances to the end points of a segment can both be zero if the test point is allowed to vary. This gives no upper bound on the distance of a third point to the midpoint.

\section{A scalar test at two complex ends}\label{filters}
We construct the geometric and scalar data that enter the two sides of Proposition~\ref{three}. The estimates on analytic functions in this section are independent of the existence of the arithmetic measurements.

\subsection{A polynomial that fixes the terminal value}
After a fixed root change at each end, the regular singular connection admits a frame in which the residue is nilpotent and the connection has constant logarithmic matrix. One obtains this frame from the Deligne lattice by solving the gauge equation coefficient by coefficient. At order \(l>0\) the inverse operator has the form \((l+\operatorname{ad}N)^{-1}\), a finite polynomial in \(1/l\) without constant term. This gives convergence by a majorant series and algebraic Taylor coefficients in the de Rham frame.

Put \(\partial=y(y-p)\partial_y/p\). For a common root degree \(e_0\) take
\[
          z_p^{e_0}=(y-p)/y,\qquad z_0^{e_0}=y/(y-p).
\]
Then \(e_0\nabla_\partial=\pm(z_a\partial_{z_a}+N_a)\), with the plus sign at \(p\). Let \(h_{\rm pole}\) bound the order of every negative power in the two expansions of \(v(y)\), and choose \(r_{\rm nil}\) with \(N_a^{r_{\rm nil}}=0\). The polynomial
\[
          Q(Z)=\prod_{l=1}^{h_{\rm pole}}(1-Z^2/l^2)^{r_{\rm nil}}
\]
kills all negative powers at both ends when applied to \(e_0\nabla_\partial\). It does not change the constant term after \(r_a\), since \(r_aN_a=0\). Write \(v^\circ=Q(e_0\nabla_\partial)v\) and \(H^\circ=Q(e_0\partial)H=\sum h_i y^i\). The left compact-cycle map is flat on the punctured disc. At \(p\), the derivation vanishes on values of regular germs, so \(H^\circ(p)=0\).

For positive integers \(M,N\) define
\begin{equation}\label{polys}
\begin{aligned}
 P_N(y)&=\sum_{i<N}h_i y^i-\frac{y^N}{p^N}\sum_{i<N}h_i p^i,
 &Q_M(Z)&=\prod_{l=1}^{e_0M}(1-Z^2/l^2)^{r_{\rm nil}},\\
 v_M&=Q_M(e_0\nabla_\partial)v^\circ,
 &b_{M,N}&=d_1\,Q_M(e_0\partial)P_N .
\end{aligned}
\end{equation}
Here \(N\) now denotes an interpolation order. The coefficient of \(y^N\) is exactly \(\sum_{j\ge0}p^j h_{N+j}\) at the distinguished place. This identity is the arithmetic benefit of using the known zero in \eqref{zero}.

\subsection{Denominators}
We record the required bounds. For a place \(\lambda_0\) of the fixed coefficient field, use the local degree weight \(n_{\lambda_0}\) divided by the field degree. At a good place over a rational prime \(q\) there are fixed constants \(C_1,C_2\) such that
\begin{equation}\label{den}
 \log^+|h_i|_{\lambda_0}
      \le C_1\lfloor\log_q(C_2(i+1))\rfloor\log q .
\end{equation}
At \(v\) a fixed additional constant is allowed. At the finitely many other exceptional places a bound \(O_{\lambda_0}(i+1)\) suffices. The constants may depend on the single chosen \(p\).

To verify \eqref{den}, use a good compactification of \(U\). The \(i\)-th form in \eqref{cycseries} has poles of order at most \(C(i+1)\) along the boundary. In the logarithmic de Rham complex, allow an extra pole of order \(L\) on one component with coordinate \(x\). On the quotient by the original complex, the terms of order \(x^{-j}\), \(1\le j\le L\), admit contraction by \(x\partial_x\). The Cartan formula on that order is multiplication by \(-j\). In formal \'etale coordinates the complex of principal parts splits by these powers, so the cohomology sheaves of the quotient are killed by \(\operatorname{lcm}(1,\ldots,L)\). The hypercohomology spectral sequence costs a bounded power of this integer. Adding the finitely many components one at a time proves the claim upon comparison with a fixed integral basis. Fixed denominators at \(v\) can be cleared once because \(h_v,G_0\) are integral there and the powers of \(G_0^{-1}\) have only boundary poles. The fixed differential operator preserves this estimate up to fixed constants.

At complex places use the uniform expansion on compact cycles. At a remaining finite place a scalar Picard--Fuchs equation for the period coordinates gives a recurrence with polynomial coefficients. For a nonzero leading polynomial \(P\), the sum of the positive valuations of its nonzero values at the first \(l\) positive integers is \(O(l)\). Factor its integral norm polynomial over a local splitting field. For each root the integers with valuation of the difference at least \(r\) lie in a single residue class modulo \(q^{\lceil r\rceil}\), and the largest valuation is \(O(\log(l+2))\) by the size of the nonzero integral norm values. Summing the geometric counts proves the bound. The finitely many exceptional indices are harmless.

Consequently the maximum of the positive logarithmic heights of the individual coefficients divided by their respective positive degrees, taken locally \emph{before} summing over places, satisfies
\[
 \sum_{\lambda_0}n_{\lambda_0}
       \max_{1\le j\le N}\frac{\log^+|[y^j]P_N|_{\lambda_0}}j
                           =O(1+\log N).
\]
Indeed \eqref{den} gives \(O(\log q/(q-1))\) for each large \(q\le C(N+1)\). At \(v\) the tail identity gives \(\log^+|[y^N]P_N|_v=O(\log(N+2))\). The global logarithmic height of the coefficient list is \(O(N)\) by the elementary bound on the logarithm of the least common multiple.

\subsection{Suppressing the remaining jets}
We work with exponents in a small open box of radius \(0.005\) about
\[
        (a,\beta,\mu,\gamma)=(0.40,0.80,0.31,0.97),\qquad 0<c<\log p,
\]
where \(c\) is now a real constant. Put
\[
 N=\lceil k^{1-a}\log k\rceil,\quad M=\lceil k^\mu\rceil,\quad
          |t|=e^{-ck^a},\qquad |x|=e^{-k^\beta}.
\]
The left circle is \(y=t\), the right circle \(y=p+x\). Write \(c_y,c_B\) for the complex comparisons on \(V_y,B\), respectively. In the following left-hand expression \(\widehat L_B=p^{-u_*}r_0\) is the rational Betti row on the left sector, whose \(2\)-adic realization is the initial germ of the marked map in Section~\ref{near}. In a bounded sector we have, for every fixed \(C>0\),
\begin{align}
 \Lambda\big(c_B\widehat L_B c_y^{-1}v_M(y)-b_{M,N}(y)\big)
                        &=o(e^{-Ck})\quad (y=t),\label{leftsmall}\\
 b_{M,N}(p+x)&=o(e^{-Ck}).\label{rightsmall}
\end{align}
On the left the error has order \(N\) at zero. Cauchy bounds on a fixed smaller disc and the \(O(M)\) differentiations cost \(\exp(O(N+M\log(N+M)))\), dominated by \(|t|^N\). On the right the scalar expression is divisible by \(x^{M+1}\), since the first \(M\) positive powers in \(z_p^{e_0}\) are killed and \(P_N(p)=0\). Its coefficient heights after translation have the same bound. Here \(\mu+\beta>1\).

For the geometric expression, in the regular frame at \(p\) the first possible positive power is \(z_p^{e_0M+1}\). The coefficient of degree \(l\) is bounded by
\(\exp(O(1+l+M\log(l+M+2)))\)
by applying \eqref{polys} to the fixed convergent germ. The tail therefore has the same smallness on the right circle. In flat coordinates the leading vector has the form
\[
            \exp(\pm N_p\log z_p)Q_M(N_p)v_{p,0}^\circ
\]
up to the fixed comparison of the limiting frames. It has polynomial norm in \(k\), since only a bounded jet of \(Q_M\) at zero occurs and \(\sum_{l\ge1}l^{-2}\) converges. It belongs to \(D_A\) and its image under \(q_p\) is \(c_g^{-1}g(e_\chi)\), where \(c_g\) is the comparison on the conjugate centroid. In fact the specialization of the compact-cycle pairing at \(p\) is the pullback of the original form by \(f_p\). All changes of tangent scale and all logarithmic terms disappear after \(r_p\). The leading vector itself may depend on the angle.

\section{How the Hodge filtrations detect one entry}\label{defect}
\subsection{The two cuts}
We specify the flag calculus used in the conditional argument. Choose a common Hodge grid in the sense of \cite[Theorem G.9]{AC} for a fixed range of indices. Choose \(a,\gamma\) at continuity points of the scalar contraction lengths, as in \cite[\S9]{PS}. On one complex coordinate let \(A_0,B_0\) denote the extremal grid nodes. These symbols are local to the grid calculation. Put
\[
 I_b=A_0\vee e^{-k^b}B_0,\qquad
 K_b=B_0\wedge e^{k^b}A_0\qquad (b=a,\gamma).
\]
Splitting at the two nested cuts gives three factors with upper endpoints \(I_\gamma,\ I_a\wedge K_\gamma,\ K_a\). In either complex orientation their length increments per step are
\begin{equation}\label{eta}
        \eta_\gamma,\qquad\eta_a-\eta_\gamma,\qquad 1-\eta_a,
      \qquad \eta_\gamma\ge 1-\gamma\ge\delta:=1/40 .
\end{equation}
We use the active length estimate of \cite[lines \ezl{7304}{7311}]{EZ} with its rank parameter equal to one. A different grid at the other complex end need not have the same increments.

For a lattice of rank \(n\) with real Euclidean norm, three decreasing flags \(F_1,F_2,F_3\) on its complexification and a sufficiently wide band with upper endpoint \(J_1\), the size rule we use is
\begin{equation}\label{size}
  2\left(nJ_1-\frac{\log\operatorname{covol}(\Lambda_0)}{\log k}
  +\eta_\gamma h(F_1)+(\eta_a-\eta_\gamma)h(F_2)+(1-\eta_a)h(F_3)\right)
\end{equation}
in the limit, where \(h(F)=\sum_j j\dim\Gr^j_F\). Here \(\Lambda_0\) denotes the lattice. One first uses an orthonormal frame, projects each orientation of each flag to its factor, takes their join and transports back. The determinant of the real frame accounts for the covolume. The interval resolution of \cite[lines \ezl{7794}{7889}]{EZ} applies provided the frame and inverse have polynomial bounds in \(k\).

The common frame bounds for intersections, sums and residues are
\[
           e^{O(k^\gamma)},\qquad e^{O(k^a(\log k)^3)},\qquad k^{O(1)}
\]
for the three flags, allowing subpower changes of scale at continuity points. For the middle factor first use the active calculation at \(a\), then intersect with \(K_\gamma\). For the last factor use the full-activity assertion of \cite[lines \ezl{7575}{7585}, \ezl{7684}{7753}]{EZ} before projecting to \(K_a\). This last step is necessary when the frame is polynomially bounded rather than subpower. In applying a residue rule we require simultaneous frames for the flag and the subspace in each of the three bounds and a compatible lattice basis. Grading a subspace uses an upper triangular orthonormal frame with that subspace first. The diagonal blocks give the induced norms. The band interchange in \cite[lines \ezl{7974}{8028}]{EZ} only needs the cold and hot tails of the two grades.
Perturbations of orders \(e^{-Ck},e^{-c'k^\gamma},e^{-c'k^a}\), respectively, preserve the three assignments for sufficiently large fixed \(C\) and fixed \(c'>0\). An integral map respecting all three flags and having norm at most \(k^{o(1)}\) gives an arrow by applying the shear rule in orthonormal coordinates. The bound for a map is stronger than the bound for a frame.

\begin{gridlemma}[Three flags in a moving norm]
Assume the grid, activation, equivariance and grading results of
\cite{AC,MP,EZ} cited above. In fixed rank the three factors just described obey \eqref{size}, the common-frame rules, stability and the residue and arrow rules above. They are invariant under a norm change by \(k^{o(1)}\) factors in both directions and obey the dyadic shift rule. For the residue rule the rational coordinate changes come from a fixed finite list. A single band can be fixed for any finite list of the calculations, using the norm exponents and the index range alone.
\end{gridlemma}
\begin{proof}
Here is how to combine the nested projections of \cite[lines \psl{8093}{8201}]{PS} with the moving norms of \cite[lines \ezl{7794}{7889}]{EZ}. In orthonormal coordinates and before restriction to a digit band, consider each orientation separately. The two orientation intervals form a product sublattice. Each of its projections and each of the two active or dormant projections is a meet with a fixed element. They commute. In particular restricting the split at \(\gamma\) to the active interval at \(a\) gives precisely the first and second factors. The increment of the second is the difference in \eqref{eta} by additivity. This also shows that two equal adjacent flags recombine to the original assignment on the unsplit interval.

In the first factor, apply the common-frame formula on the active interval at \(\gamma\). In the second, use that formula on the active interval at \(a\) and project the result to the dormant interval at \(\gamma\). In the third, the action used to compute in a polynomially bounded frame on the full orientation interval exists by full activity for \(k^{-1}\) and its fixed powers \cite[lines \ezl{7575}{7585}, \ezl{7684}{7753}]{EZ}. Project that computation to the dormant interval at \(a\). This proves the claimed rules for meets and joins. For stability, the full grid orbit estimate applies in the first factor. The second and third factors are projections of dormant intervals at \(\gamma\) and \(a\), respectively. A polynomial loss in changing to orthonormal coordinates is absorbed by decreasing the positive exponent constant in the dormant estimates or increasing the required constant in the first estimate. A map as in the arrow rule gives a shear with norm and inverse norm \(k^{o(1)}\) preserving each of the flags. It therefore preserves the product assignment and, by integral equivariance, its restriction. Inclusion and projection give the arrow.

Let \(D\) be the matrix of a gauge-orthonormal frame in lattice coordinates. The transported assignment lies between \(DA_0\) and \(DB_0\) on the product of coordinates. The band-resolution argument of \cite[lines \ezl{7830}{7889}]{EZ} brackets this interval by scalar dyadic shifts of the two endpoints using only the polynomial bounds on \(D,D^{-1}\). All assignments in the interval have the same cold and hot tails. Thus restriction retains lengths of intervals and their meets and joins. Relative to the constant assignment of index zero, each orientation contributes the weighted index sum, and the determinant of the returning frame contributes \(2\log|\det D|/\log k\). Since \(|\det D|\operatorname{covol}(\Lambda_0)=1\), this is \eqref{size}.

For a coordinate subspace choose \(D\) block upper triangular with that subspace first. Its diagonal blocks give the subspace and quotient frames. In orthonormal coordinates use the test flag with top index on the first block and bottom index on the second, repeated in all three slots. Meeting with its assignment computes the subgroup grade because that grade of the test is maximal. Joining computes the quotient grade because that grade of the test is minimal. The common-frame calculation just proved gives the respective restricted and quotient flags. Equivariance under the block upper triangular matrix returns this calculation to the original coordinates. To interchange the grades and the restriction, move the cold left tail of the quotient before the middle and right pieces of the subgroup, then the hot right tail of the subgroup after the middle of the quotient. At each adjacent interchange one of the two comparison inequalities is an equality by extremality, and total length is conserved. This is the argument of \cite[lines \ezl{7974}{8028}]{EZ}. For a fixed rational subspace use a lattice basis adapted to its saturation. A fixed finite index discrepancy contributes \(O(1/\log k)\) to size. All bounds persist in any of the finitely many coordinate systems.
Changing the norm by \(k^{o(1)}\) factors replaces \(D\) by \(DR\) with both \(R,R^{-1}\) tempered. The equivariance on each orientation interval cancels the change. Multiplying the norm by \(2^j\) replaces \(D\) by \(2^{-j}D\), keeping the flag subspaces in orthonormal coordinates unchanged. Hence one reads the old band shifted left by \(j\) digits \cite[lines \ezl{7818}{7826}]{EZ}. A power of \(k\) may be rounded to a dyadic power by the bounded change rule. On the resulting finite bands equality in the limiting order gives zero signal distance \cite[lines \ezl{6698}{6710}]{EZ}.
\end{proof}

In particular the external input here concerns the underlying grid and the two-factor calculus. In later applications the three-factor rule always uses the same grid at both exponents.

\subsection{Encoding the input}
Choose an algebraic frame \(\iota_y\) for the logarithmic lattice at both ends. One can descend the unipotent lattice on a root cover by invariants and choose a basis over a localization of \(K[y]\) away from the two points. In this frame
\[
           v_M=\iota_y F_M/d_M,\qquad b_{M,N}=\iota_B G_{M,N},
                 \qquad d_M(0)d_M(p)\ne0 ,
\]
with \(\iota_B\) fixed. The coefficients \(F_M,d_M\) can be taken polynomial of degree \(O(M+1)\) and logarithmic height \(O((M+1)\log(M+2))\). Indeed \(\nabla_\partial\) preserves the two lattices. A fixed common denominator for its matrix is a unit at both points. Clear a power of this denominator linear in the number of differentiations and use \(((e_0M)!)^{2r_{\rm nil}}\) for the filter.

Use an independent small parameter \(u\), \(|u|=e^{-k^\gamma}\). For every scalar polynomial \(P_0\) occurring in the equations below, take
\begin{equation}\label{kumpoly}
       Z_{P_0}(y,u)=\sum_{j=0}^{\lceil k^{1-\gamma}\log k\rceil}
                                  \binom{P_0(y)}j u^j .
\end{equation}
On either complex circle \(\log^+ |P_0|=O(M\log(N+M)+1)\). For the translated \(G_{M,N}\) this uses its large order of vanishing. The binomial series on \(|u|\le(4\max(1,|P_0|))^{-1}\) gives
\[
     \frac{\log Z_{P_0}}{\log(1+u)}
             =P_0+O\big(\exp(-k\log k+o(k\log k))\big).
\]
Use the branch of the logarithm at one. Scalar input coordinates have Tate degree zero and norm \(k^{E_0}\), the scalar outputs Tate degree one and norm \(k^{-200}\), with \(E_0\) a large fixed positive integer. The graph from inputs to outputs uses entries \(\pm\log Z_{P_0}/(2\pi\mathrm i)\). It is a one-step flag with graph in degree zero, full space in degree \(-1\). It is permissible in computing the finest flag to replace the entries by \(\pm P_0\log(1+u)/(2\pi\mathrm i)\), and in the two coarser flags to replace them by zero. In the arithmetic matrices the entire expression \eqref{kumpoly} must remain.

Write \(r=\dim V_y,\ d_B=\dim B\). Use the two fixed de Rham basis graphs of \(\iota_y,\iota_B\) on \(\one^r\oplus V_y,\one^{d_B}\oplus B\). Each graph is the degree-zero step of a two-step flag. Its two coarser flags are the ordinary Hodge filtration of the underlying direct sum. Take their product with the scalar graph just described, and call the object \(U\). In the subgroup \(S\), match the two trivial inputs with the scalar inputs \(z,w\) and set the scalar outputs equal to zero. The scalar graph in degree zero imposes
\[
                   d_M z=F_M a_0,\qquad w=G_{M,N}a_0.
\]
The geometric output coordinates \(v,b_{\rm ref}\) are free in the underlying subgroup. Only its finest zero step is the line
\begin{equation}\label{source}
         \C\big(1,F_M/d_M,G_{M,N},c_y^{-1}v_M,c_B^{-1}b_{M,N}\big).
\end{equation}
The leading minor for the scalar elimination is a nonzero fixed constant times the determinant of
\(\log(1+u)\operatorname{diag}(d_M 1_r,1_{d_B})\).
Its inverse costs at most \(\exp(O(k^\gamma))\). The two geometric frames cost at most \(\exp(O(k^\beta))\) by regular singularity, with \(\beta<\gamma\).

\subsection{Raising precisely the middle filtration}
Let \(G_B^\bullet\) be the ordinary Hodge filtration of \(B\). The target must have finest filtration \(F^{-1}=B_\C,\ F^0=\ker(\Lambda c_B),\ F^1=0\). We want its middle flag to receive the entire source, and its last flag to remain \(G_B^\bullet\).

Choose \(h>0\) so that \(G_B^{n-h}=B_\C\) at every index \(n\) occurring in the middle source. Take \(d_2\) with \(d_2-h>\max\{j:G_B^j\ne0\}\). On the blocks
\[
            \bigoplus_{q=0}^{h}\bigoplus_{t'=0}^{d_2}
                  B(q-h+t')
\]
take the ordinary filtration, with step \(n\) in a block equal to \(G_B^{n+q-h+t'}\). In each copy of index \(i,j\) apply the two symmetric powers of \(T_\ell(e_0)=e_0+\ell e_1,\ T_\ell(e_1)=e_1\), of degrees \(h,d_2\), with parameters
\[
       -i\frac{\log(1+r_*)}{2\pi\mathrm i},\quad
       -j\frac{\log(1+u)}{2\pi\mathrm i},\qquad
       |r_*|=e^{-k^a(\log k)^3},
\]
where \(0\le i\le h,\ 0\le j\le d_2\). Use common split coordinates at \(r_*=u=0\). On the block of twist \(\nu=q-h+t'\) use the natural split norm \(k^{-\nu}\) times the same norm on \(B\). Use these split coordinates to write the moving mixed Hodge flags. The norm comparison with the moving gauge is up to bounded factors. No separate change of lattice is made on the components of an already sheared flag.

For each \(i\), intersect over \(j\) and project to \(t'=0\). In the first factor, the last coordinate after each inverse shear is a polynomial of degree at most \(d_2\) in the parameter of that shear. Its values must lie in the last filtration step of the block. Vandermonde inversion forces every coefficient to lie there. The converse follows by the decreasing filtration. In the middle and last factors the \(u\)-shear disappears by stability. Now sum over \(i\) and restrict to \(q=h\). The images of \(e_0^h\) give an invertible Vandermonde matrix, up to nonzero binomial factors, in the first two factors. In the last factor the \(r_*\)-shear disappears. The three resulting filtrations are
\[
               G_B^{n+d_2-h},\qquad G_B^{n-h},\qquad G_B^n .
\]
The first operation can be computed after removing the common \(i\)-shear. In the second the \(j\)-parameter is absent. Thus the inverse costs are fixed powers of \(|u|^{-1}\) and \(|r_*|^{-1}\) in the corresponding factors. There is no assertion about cancellation between two unrelated small quantities.

Add the object with flags \((F,G_B,G_B)\). At \(n\ge0\) the first displayed step vanishes and at \(n<0\) the flag \(F\) is full. The result has the required flags \((F,G_B^{\bullet-h},G_B)\). The retained output has twist zero. Direct-sum and quotient norms introduce only fixed factors. Apply a common additional factor \(k^{-C'}\) to all target norms, with \(C'\) large enough below. Write this target as \(T=\rho_!(V|_R)\), with \(V\) the product of the indicated inputs and \(R\) their internal linear conditions. All its data are independent of \(y\).

\subsection{The defect at the two ends}
Put
\begin{equation}\label{equation}
 f=\widehat L v-b_{\rm ref},\qquad S'=S\cap\{v\in D_A\}
\end{equation}
and use \eqref{groups}. Since \(b_{\rm ref}\) is free, \(Z_f+A'=J_0\). In fact given an element of \(S\), reset \(b_{\rm ref}=\widehat L v\) and set the target variables to zero. The difference from any original element of \(J_0\) belongs to \(A'\). At the right end only \(f|_{S'}\) from \eqref{quotient} is used.

\begin{hyp}[Comparison of the fixed fibre]\label{fix}
For the chosen \(g\), \(u_g\) is defined over \(\Q\), and
\begin{equation}\label{static-id}
                   c_g u_g b=g(c_1 b)\qquad (b\in F).
\end{equation}
\end{hyp}
In particular \(g(e_\chi)=c_g u_g(\epsilon_{g\chi})\). To deduce this identity one must apply \(g\) to the coefficients of \(\epsilon_\chi\) in a rational basis.

\begin{prop}\label{two-gaps}
Grant Hypothesis~\ref{fix} and the stated measurement rules. For the three flags above, measured with the same grid at the two complex ends, one has
\begin{equation}\label{gaps}
        \Delta m_U(S)=\Delta m_V(K_0)=0,\qquad
                           e_L=0,\qquad e_R\ge2\delta .
\end{equation}
\end{prop}
\begin{proof}
The rank \(n_0=1+2r+2d_B\) subgroup \(S\) has finest index sum \(1-n_0\). The two coarser index sums are \(h(V_y)+h(B)\). In the norm of a weight \(w\) piece the factor \(k^{w/2}\) contributes \(w/2\) per coordinate to the normalized log covolume. The determinant of the polarized Hodge metric on each graded piece is constant in a flat lattice and the splitting is triangular with determinant one. By Hodge symmetry this contribution totals \(h(V_y)+h(B)\). Matching two inputs uses the square root of the sum of the squared norms. The diagonal and the first coordinate therefore contribute \((1+r+d_B)E_0\). Formula~\eqref{size} becomes
\[
 m_U(S)=2\{n_0J_1-(1+r+d_B)E_0-
                    \eta_\gamma(n_0-1+h(V_y)+h(B))\}.
\]
The Hodge numbers are constant on the connected good open. The target kernel uses the same fixed inputs and angles at the two ends.

On the left, change \(b_{\rm ref}\) in \eqref{source} by \(c_B^{-1}d_1\) times the scalar error in \eqref{leftsmall}. The first coordinate is one, so the perturbation is admissible. The image of this line now belongs to \(\ker(\Lambda c_B)\). The middle target was chosen full at all necessary indices. For the last flag, replace the source filtration by its nilpotent orbit. The holomorphic untwisted flag has error \(O(|z_0|)\). Restoring the unipotent exponential costs at most a polynomial in \(|\log z_0|\), giving \(O(e^{-c'k^a})\) for some \(c'>0\). The limit morphism \(r_0\) kills the logarithm and preserves the Hodge filtration. Choosing \(C'\) large makes the norm of the row bounded. The three flag rules give the left arrow.

The polynomial norm bounds here and below follow from the sector estimate of \cite[lines \ezl{5886}{5905}]{EZ}. The logarithmic depth at either end is \(O(1+k^\beta)=o(k)\). Both the weight-scaled norm and its inverse are polynomially bounded in a fixed Betti lattice. Choose all norm exponents before fixing the band. At the right end first project \(S\) to the retained coordinates \((a_0,v,b_{\rm ref})\). The restriction \(S'\) is a full inverse image for this projection, so it commutes with this elimination \cite[lines \psl{5660}{5676}]{PS}. The leading coordinate \(a_0=1\) of \eqref{source} gives a simultaneous frame with the discarded kernel. Complete the kernel basis by the line and the other retained coordinate vectors. The elementary column operation and its inverse cost at most \(\exp(O(k^\gamma))\). Both coarser flags split off the discarded trivial inputs. On \(\one\oplus D_A\oplus J_BF\) take a smaller source \(P\) with the limiting finest line of Section~\ref{filters}, \(b_{\rm ref}=0\), both coarser flags at a sufficiently low index and norm enlarged by \(k^C\) to make the inclusion bounded. The discarded errors are admissible by \eqref{rightsmall} and the bound on the positive tail following it. The resulting inclusion is an arrow into the projection of \(S\) and factors through its subgroup with \(v\in D_A\) by the subgroup rule. Choose the two low indices also below the first full steps of the corresponding target flags. This step requires no assertion that \(D_A\) is a Hodge subspace of the ordinary nearby fibre.

Under Hypothesis~\ref{fix} the Betti row on \(D_A\) is \(J_Bu_g^{-1}q_p\). By \eqref{quotient} and \eqref{static-id}, \(f\) sends the generator of the finest line to \(J_B\epsilon_{\chi_0}\). Its \(\Lambda c_B\)-coordinate is one. Both rational rows used at the complex ends are integral at two. Clear their fixed odd denominators by enlarging the target lattice and all its copies by the same odd factor. This leaves the \(2\)-adic lattice unchanged. It avoids interpreting arbitrary lifts of residues of \(p^{-u_*}\) as bounded real matrices.

For the shear \(S_f(x,y)=(x,y+f(x))\) the addition and diagonal rules give
\[
 (P\oplus T)\vee (S_f)_!(P\oplus T)=P\oplus(T\vee f_!P).
\]
For the reverse containment subtract \((x,0)\) from \((x,f(x))\), then add the two coordinate images. The shear and inverse are bounded in the common norm. The source first coordinate and the target quotient coordinate give a nonzero constant two-by-two minor. The remaining entries have polynomial growth, so a common adapted frame and its inverse have polynomial bounds. The join raises the dimension of the finest zero step by exactly one, retaining the two coarser flags. Its size increases by \(2\eta_\gamma\) from the two real directions. By monotonicity the original right defect is at least as large.
\end{proof}

\begin{hyp}[Common realization]\label{mix}
For the data of \eqref{equation}, the two ends admit the preceding flag measurements and \eqref{threeineq} on a common finite-place point, possibly branch by branch with the same weights. The times and tolerances may be chosen with \(b\ge2L/\delta\) and \(\eps_2\le b\delta/2\). The bound \(L\) is fixed on the original groups before the precision of the arithmetic approximation is chosen.
\end{hyp}

\begin{theorem}[Conditional criterion for the designated summand]\label{criterion}
If the flag rules and Hypotheses~\ref{fix} and~\ref{mix} hold for the data extracted from every putative counterexample in Theorem~\ref{obstruction}, then \(E\) has finite monodromy.
\end{theorem}
\begin{proof}
Proposition~\ref{three} and \eqref{gaps} give \(2\delta\le e_R\le3\delta/4\). Even allowing a total error \(\delta/2\) in the first three terms on the right of \eqref{finiteineq} would leave the upper bound \(5\delta/4\). For \(\delta=1/40\) the two incompatible bounds are \(1/20\) and \(1/32\).
\end{proof}

The time \(b\) in this criterion is fixed. The tensor powers, the auxiliary dimensions and \(k\) still tend to infinity. The contradiction does not follow from checking finitely many numerical examples.

\section{Geometric presentations at the prescribed embeddings}\label{unitgeometry}

Two features of the geometry will matter in the arithmetic construction. One needs a family with a \emph{fixed} smooth fibre to which the moving systems can be compared. Also, the defining maps must remain maps of realizations at two possibly different embeddings of the field of definition. We verify these features for the constant-coefficient case here. We use the geometric ideas of \cite[\S8]{MP} and \cite[lines \ezl{4459}{4784}]{EZ}. The argument below uses classical projective duality for both the moving sections and the construction of the fixed fibre.

Work over the algebraic closure of the geometric function field, which for a constant system is just \(\overline{\Q}\). All schemes and morphisms used at a time descend to a finite extension. On a parameter curve use its normalization and then a smaller nonempty open. For ordinary systems we use compatible Betti, de Rham and dyadic cohomology. Subquotients are taken by chains of rational flat sub-mixed Hodge structures with corresponding algebraic de Rham and arithmetic dyadic subobjects at the prescribed embeddings. The auxiliary tangential seed presentation will only be used on the Betti side, including its limit mixed Hodge structures, and on the arithmetic dyadic side. The full dyadic mark and the testing de Rham hyperplanes need no three-realization interpretation. For Betti fibres the maps preserve mixed Hodge structures. On the de Rham side they are horizontal maps of algebraic bundles and on the dyadic side they are maps of lisse systems after the indicated spread. We will only use constructions on the entire centroid motive, hence on a direct summand of projective cohomology with compatible maps under every embedding. The vector used as an arithmetic test need not itself be such a map.

\subsection{A hyperplane calculation}\label{radon}
Let \(Z\subset\bbP^n\) be irreducible of dimension \(d\), and let \(Z^o\) be smooth with complement at most one point. Take \(n>d\). Denote the dual projective space by \(P\), the two maps from the incidence correspondence by \(p_1,p_2\), and its restriction over \(Z\) by \(\mathcal I_Z\). Consider
\[
   \mathcal R=R(p_2)_*p_1^*IC_Z[n-1]
\]
with \(IC_Z\) perverse, extended by zero to \(\bbP^n\). Write \(M\) for the affine chart of hyperplanes avoiding the exceptional point. In the smooth projective case we can instead work on all of \(P\), or use the hyperplanes avoiding a chosen point outside \(Z\). Put \(r=d-1\). Let \(M^o\) denote the nonempty open of smooth transverse sections \(Y\) inside the chosen chart.

\begin{lem}\label{incidence}
In degree \(r\), the orthogonal complement of the ambient cohomology in the cohomology of a smooth section is either zero or absolutely irreducible as a monodromy representation. Here the ambient part is the image of \(H^r(Z^o)\). If this complement is nonzero, the relative local system \(H^d(Z^o,Y)\) on \(M^o\) has no nonzero invariant vector, provided \(M\) is the affine chart. For smooth projective \(Z\), specialization from \(H^r(Y_0)\) to \(H^r(Y_t)\) is injective for any arc of hyperplanes with smooth transverse general section.
\end{lem}

\begin{proof}
Work over \(\C\) with complex coefficients. The decomposition theorem and projective Radon inversion modulo constant sheaves \cite{BBD,Bry,Bei} express \(\mathcal R\) as shifted constants and at most one nonconstant simple perverse summand, the latter in perverse degree zero. To recall the shifts, on the complement of incidence the projections are affine and smooth of relative dimension \(n\). The triangle for that complement identifies the transform modulo constants with the compactly supported transform there shifted by \(n\). Affine vanishing gives the lower perverse bound and duality gives the upper bound. Composition with the reverse incidence correspondence has kernel given by the hyperplanes through two points. The fibre dimension increases from \(n-2\) to \(n-1\) on the diagonal. Removing the constant summands given by the first \(n-1\) powers starting with the zeroth power of the hyperplane class leaves exactly the diagonal summand, in degree \(2(n-1)\) before the shifts. This accounts for inversion and preservation of simplicity in the quotient.

On our chart this computes \(Rf_*\C_{\mathcal I}[n+r]\) for the incidence family \(f:\mathcal I\to M\), since its points lie in the smooth part of \(Z\). The invariants over \(M^o\) are ambient by the global invariant cycle theorem \cite{DelII}. Indeed over the affine chart \(\mathcal I\to Z^o\) is an affine space bundle. The values of classes from a smooth compactification factor through its cohomology. Over the entire dual space for smooth projective \(Z\), use the projective bundle formula instead, since positive powers pulled back from \(P\) vanish on a fibre of \(f\). The invariant subspace is nondegenerate by semisimplicity and duality. If the complement is nonzero the single nonconstant summand must have full support, and it restricts to that simple local system shifted by \(n\). One can shrink \(M^o\) here since this preserves the image of monodromy.

For the assertion about relative invariants use the affine chart. Form
\[
 \mathcal K=\operatorname{Cone}
 \left(R\Gamma(Z^o,\C)\otimes\C_M\longrightarrow Rf_*\C_{\mathcal I}\right)[n-1].
\]
The perverse cohomology sheaves of the two terms, after any shift, have only constituents with full support by the preceding paragraph. The perverse exact sequence gives the same property for \(\mathcal K\), so its perverse cohomology sheaves are middle extensions of their restrictions to \(M^o\). There the \(j\)-th one is \(H^j(Z^o,Y)[n]\). These groups vanish for \(j<d\). In fact, writing \(j_0:Z^o\to Z\) for inclusion, the relative group is
\[
 H_c^{j-d}\big(Z\setminus Y,(R(j_0)_*\C[d])|_{Z\setminus Y}\big).
\]
The complex in parentheses has nonnegative perverse degrees by adjunction and the open complement is affine. On the other hand \(R\Gamma(M,\mathcal K)=0\), since restriction from \(Z^o\times M\) to \(\mathcal I\) is a cohomology isomorphism. In the perverse spectral sequence the term in bidegree \((-n,d)\) can neither receive nor support a differential from page two onwards, by the two lower bounds. It therefore vanishes. By the middle extension property this term is the invariant space of the relative system.

Finally let \(Z\) be smooth projective. The sheaf in degree \(-n\) of \(\mathcal R\) has stalk \(H^r(Y_0)\) by proper base change. A perverse summand with smaller support contributes zero there. A full support simple summand contributes the ordinary direct image of its local system from the smooth open, in that lowest degree. Shifted constants can contribute only constant sheaves. A section of this direct image near a point is determined by its value at any nearby point of the smooth open in a sufficiently small ball, because the complement of a proper complex analytic subset of the ball is connected. Restriction to a punctured arc thus gives the asserted injection. This argument concerns the specialization map, with no assumption on multiplicities in \(Y_0\).
\end{proof}

\subsection{The sources used in detection}
We record precisely which choices are algebraic. We need direct sums, tensor products and subquotients of cohomology of smooth quasi-projective varieties and smooth divisor pairs, with twists. Each has a presentation as a subquotient of \(H^m(A)(i)\) for a smooth connected affine \(m\)-fold, \(m>0\) even, and \(i\) arbitrarily large. Here and below a choice among finitely many fixed embeddings means that the same algebraic data work at all of them. We give the details of the reduction in \cite[lines \mpl{3495}{3584}]{MP}.

For a smooth divisor \(D=(b=0)\) on \(Z_1\), take the smooth hypersurface \(uv=b\) in the bundle \(\cO\oplus\cO(D)\). Use the pair consisting of this hypersurface and its divisor \(v=0\). Removing \(u=0\) gives the pair \((Z_1,D)\times\mathbf G_m\) without changing relative cohomology. Indeed purity for the transverse divisors identifies the two support terms under restriction along the zero section of a line bundle on \(D\). In passing from relative to absolute cohomology the kernel comes from \(v=0\), where \(u\) is an affine coordinate over \(D\). It has only the degree-zero component in the \(\mathbf G_m\) direction. Thus the exterior product with the logarithmic class embeds the original relative group with a twist into the absolute group one degree higher.

Use products and the K\"unneth maps, then an affine bundle with affine total space as in Lemma~\ref{affine} on a projective compactification, removing the inverse image of a Cartier boundary. A general affine section down to the cohomological degree preserves injectivity by weak Lefschetz \cite{HL}. Groups above the dimension have already vanished by affine vanishing. Split components and twists. The factors \(\mathbf G_m\) and \((\bbP^1\times\bbP^1)\setminus\mathrm{diag}\) permit increments \((1,1),(2,1)\) in dimension and twist. Thus every pair \((m_j,i_j)\) reaches \((6q,4q)\) for the same large \(q\), using respectively \(2(4q-i_j)-(6q-m_j)\) and \((6q-m_j)-(4q-i_j)\) factors. The positive-degree summands from separate factors in a product are independent. Cut that product once again to the common dimension. This gives the desired connected source.

\begin{lem}[Detection with zero loss]\label{detecthere}
For such a system \(X\) one can choose, on an open in an affine space, exact sequences
\[
                 0\to H\to E_*\to V\to0
\]
with \(V\) constant in these parameters and containing \(X\) as a subquotient. The system \(E_*\) is relative cohomology with a twist \(i\) as large as required. Over a small ball in flat coordinates, \(F^{-i}E_*=E_{*,\C}\) and the intersection of all steps \(F^{1-i}E_*\) is zero. A constant endomorphism preserving \(H\) and all the moving filtrations induces a scalar on \(F^{1-i}V\).
\end{lem}

\begin{proof}
For the affine source above write \(d=m\ge4\). Compactify \(A\) smoothly with normal crossings boundary \(B\) supporting a very ample divisor \(L\), increasing \(L\) so that \(L+B\) is very ample. Such a compactification is obtained from a projective closure by resolving the boundary, taking high multiples of the polarizations and subtracting the exceptional divisors at successive blowups. In \(\operatorname{Tot}(\cO(L))\) use the equation \(ub=T\), where \(b\) cuts out \(B\) and \(T\) is a general section of \(\cO(L+B)\). Its solution \(S\) contains \(A\) as a graph. It is smooth because \(T\) is transverse to every boundary stratum. In the projective cone for \(L\) the only possible missing point of its closure is the vertex. Use Lemma~\ref{incidence} on this closure in a high Veronese embedding with the affine chart missing the vertex.

Take \(E_*=H^d(S,Y)(i)\), \(V=\ker(H^d(S)(i)\to H^d(Y)(i))\) and \(H\) the cokernel of restriction in degree \(d-1\) with the same twist. The kernel is constant in the section parameter by flatness. The restriction \(V\to H^d(A)(i)\) is onto. Indeed \(S\setminus A\) is the full line bundle over \(B\cap(T=0)\). Restriction in compact supports in degree \(d-1\) to this bundle is onto already from the ambient line bundle. By Thom isomorphism it suffices that
\[
 H^{d-3}(\overline A)\longrightarrow H^{d-3}(B)
             \longrightarrow H^{d-3}(B\cap(T=0))
\]
be onto. The first follows from affine vanishing by duality. For the second apply weak Lefschetz to each multiple intersection of the boundary. In diagram degree \(j\) the map is an isomorphism below degree \(d-2-j\) and injective at that degree, so the cone has zero cohomology through total degree \(d-3\). The compact support sequence and duality now lift any class from \(A\) to \(S\). Hard Lefschetz on \(Y\) and the weak Lefschetz calculation for \((S,Y)\) in Lemma~\ref{incidence} allow one to kill its restriction to \(Y\) by subtracting a hyperplane multiple. That multiple vanishes on \(A\).

Before twisting the bottom Hodge index is nonnegative. For sufficiently high degree the cokernel in degree \(d-1\) has nonzero type \((0,d-1)\). Indeed on a resolution of the closure the section misses the exceptional locus. Adjunction gives a lower bound on its geometric genus by the number of sections of the canonical bundle times the high hyperplane power, less the fixed number of canonical sections. This grows by the Hilbert polynomial of the pushed-forward canonical bundle of generic rank one. The ambient contribution stays bounded. Thus \(H\ne0\), and \(F^{1-i}H\) is proper.

Over \(\C\) write \(G'\) for the Zariski closure of monodromy of \(E_*\). By Lemma~\ref{incidence} the module \(H\) is irreducible and \(E_*\) has no invariants. The intersection of all the indicated steps is stable by analytic continuation, meets \(H\) trivially and therefore embeds in the trivial module \(V\). It is zero. The kernel of \(G'\to\mathrm{GL}(H)\) is a vector subgroup of \(\Hom(V,H)\), of the form \(H\otimes L'\) for \(L'\subset V^\vee\) by irreducibility. If proper, a nonzero vector of \(V\) annihilating \(L'\) has inverse-image extension factoring through the irreducibly acting, hence reductive, image on \(H\). Splitting that extension would give an invariant lift. Thus all translations \(1+B'\) occur.

By continuation the linear space of endomorphisms satisfying the preservation conditions is stable under conjugation by \(G'\). For an element \(D\) of this space the commutator with each \(B'\) belongs to it and factors through \(V\to H\). It kills \(F^{1-i}V\) by strictness and the zero intersection just proved. For \(u\) in this step one gets \(B'D_Vu=D_H B'u\). Taking every \(B'\) killing a fixed nonzero \(u\) gives \(D_Vu\in\C u\). Linearity proves scalarity. These arguments concern monodromy on the original parameter open. After any finite cover needed for the auxiliary presentations, use a ball mapping biholomorphically to a smaller open there. Preservation on this ball continues on the universal cover of the original open. No assertion about invariants for a subgroup of finite index is needed.
\end{proof}

\subsection{A fixed checkpoint for each input}
In the rest of this paper a seed is a polarized pure variation of weight zero with a fixed smooth checkpoint, a dyadic realization and a list of integral Hodge vectors at the checkpoint, defined also on the arithmetic side. Their translates along loops on finitely many punctured lines through the checkpoint must span the rational fibre. A bridge is a family of punctured lines, specializing at \(1\) to that checkpoint and having a unipotent degeneration at \(0\).

\begin{lem}[Constant-coefficient presentations]\label{fixed-geometry}
For the ordinary systems in Lemma~\ref{detecthere}, their fibres, the Kummer pairs and the ordinary cohomology systems \(V_y,B,A\) of Sections~\ref{classical}--\ref{arc}, there are seed presentations after passing to a finite cover of a good open. The output is an inertia-trivial subquotient of the tangential fibre. It has the given mixed Hodge structure and arithmetic dyadic realization, compatibly with the indicated maps. For the constant systems used on two complex charts the presentations may be chosen by one set of algebraic constructions valid at both embeddings.
\end{lem}

\begin{proof}
Use the preceding affine source construction. For a smooth affine \(m\)-fold \(A\) as there, the proof of Lemma~\ref{affine} starting with the complementary bundle to \(TA\) embeds \(H^m(A)\), with a compensating twist, in \(H^{m+2c}(U)\) for a principal open of \(\A^{m+2c}\). The initial affine bundle over a projective variety is unnecessary here. For families make the choices over the geometric function field and spread out. Thus it suffices to realize \(H^d(U)(l)\) with \(d=2l>0\) and the Tate lines needed to adjust the twist. The Kummer path system is also covered. Indeed \(M_z=H^1(\mathbf G_m,\{1,z\})\) with ordered endpoints is an extension of \(\Q(-1)\) by \(\one\), so its determinant is \(\Q(-1)\) and the alternating pairing gives \(M_z^\vee=M_z(1)\) in all three realizations.

On \(Z=\bbP^d\times\bbP^1\) take a complete system of sections of \(\cO(a,a)\) with \(a\) large. Over the smooth locus of this system take the orthogonal complement of the ambient part in middle cohomology, twisted by \(l\). Restriction of ambient classes has nondegenerate pairing by hard Lefschetz on \(Z\), so this complement and its projector exist in the arithmetic realization as well. It is primitive by weak Lefschetz and is polarized by the signed middle pairing. Use its saturated lattice.

At the checkpoint require the smooth member to contain two copies of one linear \(\bbP^l\) in the first factor, at two distinct points of the second factor. For sufficiently large \(a\) the twisted ideal of their union is globally generated. Bertini gives smoothness outside the union. Along it the normal derivative of a section has \(l+1\) independent values at each point, so the incidence of zero derivatives is proper in the linear system by dimension. The difference of the two cycle classes is orthogonal to ambient restrictions, since their pushforwards to \(Z\) agree. The classes are disjoint and on either copy with hyperplane class \(h\) the normal bundle in the smooth member has total Chern class
\[
                       (1+h)^l/(1+a h).
\]
Its degree-\(l\) coefficient has leading term \((-a)^l\). Hence the difference has nonzero square and gives a nonzero integral Hodge vector, arithmetic by the cycle map. Lemma~\ref{incidence} gives irreducibility, so its translates span. For the loops one general line through this member suffices. In the blowup at the checkpoint project to the directions of lines. Over a nonempty open with the bad values marked locally this is a bundle of punctured lines with a section mapping to the checkpoint. Its total space surjects on the fundamental group of the smooth locus since it contains a dense open there off the checkpoint. The section has trivial image, so the fibre surjects.

Extend the equation of the complement of \(U\) to a section on \(\bbP^d\) of degree \(a\), taking \(a\) larger than its affine degree to include infinity. Multiply by a product of \(a\) distinct linear factors on \(\bbP^1\). This member at zero has support
\[
      D\ \cup\ \bigcup_{j=1}^a X_j,\qquad
      D=(\bbP^d\setminus U)\times\bbP^1,\quad X_j=\bbP^d\times\{z_j\}.
\]
Join it by a line to the fixed checkpoint at one. At points of \(U\times\{z_j\}\) the total family is smooth over the line, since the factor at \(z_j\) is simple. On the limiting cohomology take the difference of the restrictions at the first two such opens. It kills ambient classes and surjects onto \(H^d(U)\). In fact localization on the central member sends \(H^{d-1}(D)\) into the diagonal of \(H_c^d(U)^{\oplus a}\), since restriction to the different slices of \(D\) gives the same map. Thus a tuple \((v,-v,0,\ldots)\) embeds by extension by zero into middle cohomology of the central member. By Lemma~\ref{incidence} it stays injective in nearby cohomology. Pairing with this specialization computes the difference of restrictions by the trace formula, or by displacing representatives on relatively compact supports as in Section~\ref{near}. The perfect pairing on a smooth nearby member proves surjectivity. Since the ambient part maps to zero, the seed alone suffices.

On the dual side the maps just used are maps of compact supports followed by proper specialization. They respect the dyadic realizations and, after a power substitution for unipotence, the limit mixed Hodge structures, by the same specialization triangle as in Section~\ref{near}. The map on ordinary cohomology is the dual with the corresponding twists. The target has trivial inertia. In a family use a good compactification of \(U\) over the shrunken base, so the compactly supported classes can be transported locally on a common compact set. On the dyadic side take coefficients modulo \(2^j\) before removing torsion. On the punctured line, after an auxiliary power in the line coordinate killing this finite inertia, the smooth middle direct image extends over zero by tameness and purity. The adjunction from the proper direct image sheaf to the direct image of its restriction to the punctured line gives specialization at zero by proper base change. This map is compatible with further power substitutions and fixed by the rotations. Passing to inverse limits and then tensoring with \(\Q_2\) gives the arithmetic map used here. The sector description agrees by Betti comparison. These auxiliary powers for describing the map do not replace the fixed geometry by a tower of new seed inputs. Shrinking makes the cohomology sheaves lisse and the distinct punctures of the lines can be separated by a finite cover. The power substitution fixes the point one. Delete extra marked sections, including infinity, as necessary to make all lines hyperbolic. Specialization of the original central classes is unchanged by this substitution.

For \(U=\mathbf G_m^2\), the output \(H^2(U)(1)\) is \(\Q(-1)\). The arithmetic perfect rational pairing of its seed identifies the limit with its dual. Taking annihilators in reverse order realizes \(\Q(1)\), as in \cite[lines \ezl{4778}{4784}]{EZ}. A constant unit may be used directly. Products, twists and subquotients are obtained by tensoring the seed presentations and pulling back the defining chains. In a tensor product of two presentations use
\[
   A_0\otimes B_1+A_1\otimes B_0\ \subset\ A_1\otimes B_1
\]
for the chains \(A_0\subset A_1\), \(B_0\subset B_1\). The limit filtration is the tensor filtration by untwisting the two logarithms. The weight filtration is the convolution since the diagonal \(\mathfrak{sl}_2\) on the two primitive string decompositions gives the monodromy filtration for \(N_1\otimes1+1\otimes N_2\). To combine different bridges, projective changes fixing \(0,1\) can separate the remaining punctures after shrinking. The common puncture \(0\) is kept. A change of tangent scales acts through the logarithm, which is zero on the indicated quotient. On the dyadic side choices of roots differ by inertia and have the same effect on this quotient. Shuttles in separate factors give spanning translates for the tensor product.

All choices of general sections, compactifications, smooth opens and algebraic correspondences above can be made at once. Open algebraic conditions at finitely many embeddings are compatible by intersection after conjugating back. For the choices of a general affine section, one may also use invariance of the rank of restriction by algebraic de Rham base change. The nonzero cycle and irreducibility argument at the checkpoint apply individually to every conjugate. The maps in the relative sequence, compact-support maps, Poincar\'e pairings and motivated inclusion of \(A\) are compatible with the diagrams at each embedding. No compatibility of the individual Betti entries of the centroid under change of embedding has been used.
\end{proof}

\section{Direct realization on the punctured parameter disc}\label{construction}
For the moving comparison we only need flags with a single intermediate subspace. We give a direct construction over a Laurent series field. Its purpose is to avoid recovering the value of a disc at its centre by Fourier operations. This changes the class of arcs used in the proof of \cite[\S8]{MP}. We must justify both the geometric replacement of analytic arcs by polynomial arcs and the arithmetic cost of those replacements.

\subsection{Linear detection over the Laurent field}\label{laurent}
Let \(X\) be one of the geometric systems that carries a basis graph or the target hyperplane. The letter \(X\) in this subsection denotes a system. Work at the generic point of a fixed finite cover \(C'\) of the good \(y\)-line, over a field \(K_1=\overline{\Q}(C')\), allowing a further fixed finite cover as needed. Initially take the algebraic closure of the embedded function field in the category of \cite[lines \mpl{3355}{3363}]{MP}. Once the finite construction is chosen, its centres, equations, directions and central maps descend to one finite extension. The power series below are determined over this field by their defining recursions. Replace the cover by the corresponding normalization and shrink it once. Write \(L=K_1((s))\) for the resulting Laurent field. An ideal analytic arc will mean a convergent germ with algebraic Taylor coefficients obtained by the operations specified below. Only polynomial truncations of the scalar arcs enter the arithmetic matrices.

\begin{lem}[Generation without specialization]\label{nosp}
Use Lemmas~\ref{detecthere} and~\ref{fixed-geometry}. For any fixed algebraic de Rham subspace \(W\subset X_{\dR}\), the flag
\[
          F^1=0,\qquad F^0=W_L,\qquad F^{-1}=X_L
\]
is obtained by a finite diagram of direct sums and induced filtrations on compatible subobjects and quotients over \(L\), using ideal scalar arcs. The same diagram on the ordinary central mixed Hodge structures gives the ordinary Hodge filtration of \(X\).
\end{lem}
\begin{proof}
For \(X\oplus\one\), take the system of Lemma~\ref{detecthere} in the moving hyperplane parameter, as in \cite[\S8.2]{MP}. At a central point \(t_0\) write its sequence as
\[
             H_*\hookrightarrow E_*\xrightarrow{\pi}V .
\]
Choose \(P_1\subset V\) with \(\rho:P_1\twoheadrightarrow X\oplus\one\) and record the compatible subobject
\[
 R=\{(u,\rho\pi u):\pi u\in P_1\}\subset E_*\oplus X\oplus\one.
\]
Choose the twist \(i\) so \(F^{1-i}(X\oplus\one)\) is full. For rational direction vectors \(b\) use the Hodge flags \(F_b\) transported along the lifts of \(t=t_0+bs\) to the centre in the \(s\)-direction.

Consider \(L\)-linear endomorphisms \(T_E,T_X,T_1\) preserving \(H_*,R\) and all the flags \(F_b\). They act on \(X,\one\) by the same scalar. To verify this, first clear a common power of \(s\), and at a chosen embedding express preservation of the moving steps by holomorphic linear equations \(B(t-t_0)T_E=0\) in flat coordinates. Let \(B_j\) be the homogeneous term of degree \(j\). At order \(l\) one has
\[
                  \sum_{j+n=l}B_j(b)T_{E,n}=0.
\]
The distinct homogeneous degrees in \(b\) separate, since the rational tuples are Zariski dense. Each coefficient \(T_{E,n}\) therefore preserves the Hodge flag throughout a ball and preserves \(H_*\). By the detection lemma with loss zero it acts by a scalar on \(F^{1-i}V\). Strictness lifts \(X\oplus\one\) into this step through \(P_1\), and preservation of \(R\) transfers the scalar. This is the linear case of \cite[lines \mpl{4590}{4634}]{MP}. Finite dimensionality of the space of triples of matrices over \(L\) selects finitely many directions. The single-jump flags needed below are supplied by the finite-intersection argument of \cite[lines \mpl{4538}{4575}]{MP}.

For an entry \(a(s)\) of a transported basis column, or a scalar in the fixed de Rham data, form
\begin{equation}\label{exactarc}
       u_a(s)=(1+s)^{a(s)}-1=\exp(a(s)\log(1+s))-1 .
\end{equation}
At a root of unity \(\zeta\ne1\) of order prime to \(2p\) in the good open of the Kummer family, take the two path systems with endpoints \(\zeta(1+u_a)\) and \(\zeta(1+s)\). The central retraction is given by the power map for the order of \(\zeta\), divided by that order. Identify the two Tate outputs and project to the two scalar inputs. In step zero the equality is
\[
             \log(1+u_a)x=\log(1+s)z,
                    \qquad\text{hence}\qquad z=a(s)x.
\]
The denominator is nonzero in \(L\). This works even when \(a=0\). Tensoring with a single-jump flag on a system gives the corresponding scalar graph on two copies of that system. The integer shifts of steps are available from the same Kummer construction.

Use the columns of \(T_E,T_X,T_1\) in fixed algebraic de Rham bases as vector variables. To test that a basis column of \(H_*\) or \(R\) has image in the same subobject, compute the image using the scalar graphs and test vanishing in the compatible quotient. For each basis column of \(F_b^j\), test that its image lies in the step \(F_b^j\), shifted to step zero. For a given \(v\in W\), impose \(x_{\rm out}=T_Xv\) with another copy of \(X\). All additions, equalities and quotient maps in these tests are compatible central maps. In particular the de Rham basis vectors do not act as arithmetic columns.

Give the sum of the variables the flag with its single jump at zero. Restrict to the joint graph of the compatible tests, then fill step \(-1\) and all lower steps by adding a flag with its jump at \(-1\). Project to \(x_{\rm out}\), adding a separate copy of \(X\) with its single jump at \(-1\) on the output if necessary. Thus the underlying projection is surjective even for the zero subspace. Scalarity and the existence of all scalar solutions give precisely \(Lv\) at zero. Sum over a basis of \(W\). The witnesses may have poles at zero, since all projections are taken over \(L\). Tensoring commutes with the induced filtrations by an adapted-basis calculation. Thus tensor products can be expanded until they occur only among the original seed inputs. At the centre all operations are on mixed Hodge structures. Strictness gives the ordinary filtration of the output.
\end{proof}

\subsection{Bounds for the actual polynomial arcs}\label{arcprice}
The analytic germs in Lemma~\ref{nosp} are restricted to the columns of ordinary transport equations and fixed central data. General convergent germs with algebraic coefficients would not suffice. For example the series with coefficients \(2^{-n^3}y^{-n^2}\) has no linear bound for the pole order at \(y=0\).

On a fixed affine cover choose algebraic frames for the connections, Hodge steps and central maps. Shrink the good curve once to invert the finitely many required minors. There is a finite list \(\mathcal B\) of regular functions on this cover such that a coefficient \(a_n\) of any \(a(s)\) in \eqref{exactarc} has a representation
\begin{equation}\label{factcoef}
 a_n=\sum_\alpha c_{\alpha,n}\mathcal B^\alpha,\qquad
 |\alpha|\le C(n+1),\quad n!c_{\alpha,n}\in\Z,\quad
              \sum_\alpha |c_{\alpha,n}|\le C^{n+1}.
\end{equation}
Include constant algebraic scalars in \(\mathcal B\). To see the bound for algebraic charts, translate the chosen section and multiply the equations by the inverse Jacobian there. Every remaining nonlinear term in the recursion either consumes a positive degree in \(s\) or has at least two factors of positive degree. A tree contributing to order \(n\) therefore has \(O(n)\) vertices. There are at most exponentially many labelled plane trees of that size for a fixed system. In the horizontal recursion
\[
                 nY_n=\sum_{j<n}A_jY_{n-1-j}
\]
the divisor indices in a word form a strictly decreasing chain. Their product divides \(n!\) and the sum of the consumed orders is \(n\). Products of the resulting series obey \eqref{factcoef} by the multinomial formula. Frames of actual Hodge subbundles can be taken before transport, so no variable-order choice of a basis is needed.

For a term of degree \(n\) in \(\binom{a(s)}{l}s^l\), the denominator \(l!\prod i_j!\) divides \(n!\), since \(\sum i_j=n-l\). The product of the successive factors \(1+j\), \(0\le j<l\), absorbs the numerator constants from the binomial expansion against \(l!\). The coefficient bound is again exponential with word length \(O(n)\). Truncate only the map to the Kummer parameter at
\[
                   J=\lceil k^{1-\gamma}(\log k)^2\rceil .
\]
Use the exact \'etale lift on the resulting polynomial arc. Even at orders \(n>J\) every factorial in a word of the lifted algebraic coordinates is a factorial of an index at most \(J\), and the sum of those indices is at most \(n\). For a rational prime \(\ell\) the additional local logarithmic cost is at most
\[
           C n\,\mathbf 1_{\ell\le J}\frac{\log\ell}{\ell-1}.
\]
The sum of the slopes is \(O(1+\log J)\), since
\(\sum_{\ell\le J}\log\ell/(\ell-1)\le4\log(J!)/J\).
For each fixed prime the slope is bounded independently of \(J\). The pole divisor of each coefficient is bounded by \(C n\) times a fixed divisor. There is no multiplier \(J\) on \(n\).

Choose the seeds first on the fixed families with independent moving-section and Kummer parameters. For this step we use Lemma~\ref{fixed-geometry}, the unit-coefficient case of \cite[lines \ezl{4483}{4515}]{EZ}. Indeed \cite[lines \mpl{3495}{3503}]{MP} puts the compatible systems in the class of path-geometric systems of \cite[lines \ezl{1731}{1754}]{EZ}, using the unit anchor. Choose the moving-section centre and the Kummer root of unity in the respective good opens. Take tensor products by the product construction of \cite{EZ}, separating the nonzero punctures by projective coordinate changes fixing zero and one at the central section. The corresponding open conditions persist in a product neighbourhood. Only after this step substitute the chosen arcs. Relative to a boundary parameter \(q\), the substitution \(s=q^{b_0}s'\) with a sufficiently large fixed \(b_0\) makes every parameter increment divisible by an arbitrarily prescribed fixed positive power of the boundary uniformizer times \(s'\). This follows from the linear pole bound just proved. In particular the nonvanishing conditions at the central section still define boundary monomials times units in a fixed chart.

Let the base depth be \(D_y=O(1+k^\beta)\) and \(|s|=\exp(-k^\gamma)\). Each ideal arc is defined on a disc of radius at least \(e^{-C D_y}\). The difference from its truncation on the evaluation circle is at most
\[
        \exp\big(-(J+1)k^\gamma+O((J+1)D_y+D_y)\big).
\]
On a smaller product neighbourhood the algebraic frames, the lifted sections and their derivatives have bounds \(e^{O(D_y)}\). The same holds for the transports by shrinking once more before solving the ordinary differential equations. The truncation error in the flags is thus \(o(e^{-C_1k})\) for every fixed \(C_1\).

For the \emph{ideal} diagrams compute frames successively by linear elimination over \(L\). Express entries, including those of inverse frames, as ratios of polynomial expressions in the original analytic entries. Collect every nonzero denominator as well as the minors used to select the simultaneous frames and to identify the resulting step with \(W\), after clearing all earlier denominators as in \cite[lines \ezl{6035}{6067}]{EZ}. A nonzero minor has a fixed first coefficient invertible on the shrunken cover. Divide by its fixed power of \(s\) and use Cauchy's estimate on the preceding discs. The remaining unit and its inverse have bounds \(e^{O(D_y)}\) at the sample. Identically vanishing minors remain zero by convergence. Consequently the necessary inverse frame bounds are \(e^{O(D_y)}|s|^{-O(1)}\). For comparisons of the sector markings, the whole path from the centre to the sample stays in the fixed product polydisc of radius \(e^{-C D_y}\) used above. Replace it by the straight segment with the same endpoints in the independent coordinates. The lifts agree by homotopy, and these straight segments belong to a fixed semialgebraic family regardless of the degree \(J\). The two dormant steps can be restored to their central values at cost \(e^{-k^\gamma+O(D_y)}\). The sector bounds of \cite[lines \ezl{5886}{5906}]{EZ} compare the gauges up to bounded factors and give polynomial bounds for the central subobjects. Use the extraction on the actual algebraic pullbacks of the fixed seeds as in \cite[lines \ezl{8568}{8610}]{EZ}. Apply stability with the central gauge to these individual inputs \emph{before} taking any of the rank-sensitive subquotients. This uses the ideal diagram for the dimension calculations, with the actual polynomial inputs realizing the same limiting objects. Rank need not be preserved by truncation as an identity of ordinary matrices.

\subsection{Preparing the output coordinates}\label{prepared}
The new construction permits the following simplification. Perform the geometric subquotients \emph{before} reading a subgroup. We explain why this does not use the unknown mark. There are three collections of output wires.
\begin{enumerate}
\item The two basis graphs are the outputs of Lemma~\ref{nosp}. The graph on the varying system uses \(y,s\). The constant graph uses only its fixed data and \(s\). Neither uses the map \(\widehat L\).
\item For the hyperplane use the same lemma on the constant \(B\), with Laurent parameter \(u\). Its perturbation is therefore at depth \(k^\gamma\), and this part of the target requires no dependence on \(y\). For the other summand of the target use genuine ordinary Kummer systems with arguments \(\zeta(1+r_*)^i,\zeta(1+u)^j\) through one good root of unity of order prime to \(2p\). Prepare the tensor families on independent parameter charts before pulling back. In the split coordinates the two logarithmic parameters of Section~\ref{defect} are exact. On the ordinary inputs one can use the natural Tate norms \(k^{-\nu}\) relative to \(B\). Their convergence to the split norms up to bounded factors follows from the smallness of the two parameters and the fixed ranks. Intermediate operations identify only identical twists. The diagonal over \(j\) multiplies the squared split norm by \(d_2+1\), the projection to \(t'=0\) forgets orthogonal factors, and addition over \(i\) divides that squared norm by \(h+1\). The surviving \(q=h\) block has twist zero. Match this block and the hyperplane summand with the same gauge on \(B\) before taking their sum and applying the common shift. Thus the same output is obtained without any additional logarithmic transport on these blocks. Apply the common target shift \(k^{-C'}\) on a larger band and reindex onto the final band. Carry out the addition producing the target before the readings. In \eqref{groups} we may now take \(V=T\), \(R\) the whole target group and \(\rho=1\). In particular \(K_0=0\).
\item Prepare the split scalar inputs \(\Q(0)\) and the outputs \(\Q(1)\) of the remaining logarithmic equations. Use constant seeds and their arithmetic grading chains, with the prescribed digit shifts already made. For the Tate line take the fixed-checkpoint seed of \cite[lines \ezl{4778}{4784}]{EZ}. The example \(H^2(\mathbf G_m^2)(1)=\Q(-1)\) and its dual annihilator chain give \(\Q(1)\) with its arithmetic marking. This uses the same pointwise calibration as the other seeds. An angular mean estimate would not suffice for the common phase selection used here. The normalized output coordinate carries the actual cyclotomic character. The integer indexing of the final band is common to all copies. Only the scalar logarithmic steps of \eqref{kumpoly} will act on these wires.
\end{enumerate}
All three prescriptions are finite. The target and the scalar preparation need no frame depending on \(y\). The parameters \(u,r_*\) in the target must not be included in the variation of the frame of the source.

Take each ordinary seed at the cusp \(w\), \(|w|=\exp(-C_0 k)\). Separate cusp variables are permitted for different products. All original ordinary parameters are in fixed charts at depth \(O(1+k^\beta)=o(k)\), by Section~\ref{arcprice}. The moving cusp extraction of \cite[lines \ezl{8206}{8252}]{EZ} gives the sample Hodge objects with the arithmetic chain and the corresponding gauges. Inertia preserves the chain and acts trivially on its final quotient. For a repeated operand use a fresh copy and combine the chains by taking inverse images of subgroups. For the rational subspaces take saturated intersections with the lattices before reduction, and use the resulting quotient lattices. Reducing a cleared equation first can introduce an extra kernel, as multiplication by two already shows. In each rational lattice identification clear one fixed denominator. The change of size from a bounded index is \(O(1/\log k)\) by \cite[lines \ezl{6432}{6458}]{EZ}. A fixed-index integral change \(f\) is implemented by the surjection \([f,1]\) on the old subgroup times an extra cold target. Every operation can therefore be represented as a single subquotient of a finite product, by transitivity of grading, as in \cite[lines \ezl{8622}{8640}]{EZ}. Finite-level surjectivity does not require a filtered integral section.

Here the geometric calculation and the arithmetic approximation have distinct roles. In the geometric calculation take the indicated subquotient in the order of operations. At the arithmetic level use the preparation of a residue in \cite[Proposition 10.4]{MP} and \cite[lines \ezl{8920}{9000}]{EZ}. We recall the steps since the physical location of the terminal gate matters. For the division of labels into quotient and kernel, the flow to time \(T_0\) separates the product of the quotient grade shifted by \(T_0\) and the complementary grade. Approximate that flow by the fraction \(T_0/A'\) of the segment to the reading at time \(A'\), with error \(O(1/A')\). A cyclic section changes each subtraction by at most one borrow per cyclic factor. After recentering, the resulting error for fixed rank and temperature interval is \(O(1/\sqrt{\log k})\). In the separated product move the unwanted factor among \(M'\) auxiliary slots, filling the other positions with common anchors. Their successive geodesic mean has error \(O(1/\sqrt{M'})\). Undo the translation of the retained factor by a segment to the opposite anchor. Repeat at most twice for a subquotient. The constants are bounded for each prescribed list. Thus a fixed positive tolerance can be met by choosing \(A'\) and \(M'\) first, followed by a common enlarged recentering interval. All omitted factors are carried with identical reference templates. There is no arithmetic operation on an object at \(s=0\), nor any Fourier recovery of a central value.

The finite subgroup instructions in this procedure involve only the original systems, the central horizontal maps and the kernels and images specified before inserting \(\widehat L\). They may be written down before an embedding is selected. On a geometrically connected auxiliary cover their orders and the lengths of the lists of cyclic coordinates are fixed. On each physical output the integral identifications are made before applying the final logarithmic shear. It would not suffice to have an abstract identification of a quotient only after the latter shear had been performed.

\subsection{Geometric operator and its arithmetic frame}\label{frame}
Write \(B_{\rm cl}\) for the cloud index, \(n_*\) for the dyadic replica number, \(\lambda=(n_* B_{\rm cl})^{-1/2}\), \(R_*=k\sqrt{\log k}\). Use the same placement plane at the two places, with functional parameters \(\lambda\) at infinity and \(A_*\lambda\) at \(p\), \(A_*=k^a\). For a raw temperature \(\tau_{\rm raw}\) the vertical position is \(\lambda\tau_{\rm raw}\) at both places. Temperatures such as \(J_0'\), \(T_0\) and their translates are expressed in units of \(k\), so a displayed top \(J\) means \(\tau_{\rm raw}=kJ\). In particular reading time \(b\) adds \(\lambda k T_0 b\) in vertical position even at the finite place. To check the normalization, on labels \(H^\vee\) the register has dimension \(|H|^{n_*B_{\rm cl}}\). In squared distance units \(2/(T_0^2R_*^2)\) the squared speed is
\[
 \frac{2}{T_0^2R_*^2}\frac{\log |H|}{2}(kT_0)^2
                =\frac{\log |H|}{\log k}
\]
by \cite[lines \psl{5032}{5045}, \psl{6033}{6040}]{PS}. This is the speed convention in Section~\ref{metric}. The main jet length \(D\) is a power of two satisfying
\[
                 \eta\sqrt{\log k}\le\lambda D<2\eta\sqrt{\log k}.
\]
The amplitude \(\eta\) will decrease sufficiently slowly. Retain dyadic amplitudes with \(k^{-7}\le\eta\le1\). This leaves every fixed positive dyadic amplitude available for all sufficiently large \(k\), and ensures \(D_*/D=O(k^{-1})\) for the terminal modes below, uniformly over the retained choices.

For each product with the same bridge parameters use the fixed-checkpoint construction of \cite[lines \ezl{4460}{4515}]{EZ}. The lines of a bridge meet the same checkpoint at \(1\). On the varying part the base is a smooth affine surface \'etale over the good curve times the \(s\)-line, after pulling the fixed chart back by the actual polynomial arcs. On the ordinary target it is a surface over the \(r_*,u\)-parameters independent of \(y\). The pullback must be made before choosing the frame. In both cases the punctured line has ring \(R_0[z,1/\Delta_0]\) with \(\Delta_0(1)\) a unit. Over algebraically closed constants every vector bundle associated to an irreducible representation of the finite frame group has trivial restriction to the checkpoint section. Pullback
\[
             K_0(R_0)\longrightarrow K_0(R_0[z,1/\Delta_0])
\]
is surjective by homotopy invariance and localization for \(G_0=K_0\) on regular rings. The section gives an inverse. Thus these bundles are stably free and are free by \cite[Theorem 5.4]{Fasel}, applied on a smooth affine threefold. In lower dimension one may adjoin affine factors and restrict back. The matrix factors of the split group algebra now give a regular equivariant unit \(F_*\) and a regular inverse. Normalize the trivial factor to one and descend the finitely many coefficients to a finite level field. There is no shrinking here by additional divisors chosen to trivialize this particular frame.

Apply \(F_*\) to the permutation representation on each complete string of labels and take products of simultaneous factors before taking jets. Group elements have norm one, so bounds are independent of the representation multiplicities. In the coordinate \(z_{\rm old}=w+(1-w)z\) write \(J_i P=[FP]_{i,D}\) for the jet maps at \(i=0,1\). Their inverses use \(F^{-1}\) in the same truncated rings. Thus \(M=J_1J_0^{-1}\) and \(M^{-1}=J_0J_1^{-1}\) are exact. At the fixed checkpoint, short paths with a fixed disc margin first use \(C_1D\) coefficients before translation back to \(D\). The doubled determinant-one operator \(U_c\) of \cite[lines \ezl{9156}{9213}]{EZ} gives
\[
                   U=(M\oplus M)^{-1}U_c(M\oplus M).
\]
The short-step error \(O_k(1)e^{-cD}\) is used at the checkpoint before conjugation. The two-hole meromorphic section is
\((z-i)^{-D}F[F^{-1}V]_{i,D}\).
Its principal part is exactly the one prescribed. Other poles are bounded by the divisor of the frame, fixed at the chosen level. The term of order \(l\) at the input from \(f_\nu(y,s)z_{\rm old}^\nu\) is
\[
                 f_\nu(y,s)\binom{\nu}{l}(1-w)^l w^{\nu-l}.
\]
This formula and the corresponding formula for the inverse link the energy calculation to the coefficients in Section~\ref{rows}.

For fixed ordinary parameters the required geometric estimate can be read at a single phase. The depths imply separation from the other punctures by \(e^{-O(k)}\). The number of factors, their polarizations, the short loops and the ranks of their generating columns at the checkpoints are fixed. The normalized transport energy for the holes in each factor is \(o(k\log k)\) in raw units by \cite[lines \ezl{9654}{9697}]{EZ}. Pulling to a common finite cover and dividing by its degree adds the individual estimates, including when punctures in different factors collide. By \cite[Theorem C.29]{AC}, the normalized gap costs \(o(1)/\eta+O(\eta)\) in signal units. For the external template \(E_{\rm ext}\), let \(E_{\rm ext}(Z_*)\) denote extension of its ray by \(Z_*\ge2\). The checkpoint tangent estimate, the two-sided gap estimate and the quadratic tail argument in \cite[lines \ezl{9584}{9903}]{EZ} give
\begin{equation}\label{prepare}
 d\left([UE_{\rm ext},E_{\rm ext}(Z_*)]_{1/Z_*},
                   P_{\rm true}\right)
             \le d(o,E_{\rm ext})/Z_*+o(1).
\end{equation}
Here \(P_{\rm true}\) includes the same external template and the true seed product. The only application of the varying-parameter estimate is at the actual complex point of a fixed family. The use of a polynomial arc of high degree to specify that point has no effect on the Hodge area of the bridge line. Its effect on arithmetic coefficients must be accounted for separately. Given the background, one can take a worst choice of phase or sheet in the uniform bounds for that fixed list of geometric families. At fixed \(k\) the number of lifts affects the required replica threshold.

\subsection{The remaining scalar transport}
Only the growing coefficients in \eqref{kumpoly} require a terminal operator. At level \(m_2=2^m\) let \(P_{\rm mon}\) be the permutation of the labels dual to the integral translation of one logarithmic coordinate. Its order divides \(m_2\). With a common primitive root \(\zeta\), put
\[
  \Pi_j=m_2^{-1}\sum_{l=0}^{m_2-1}\zeta^{-jl}P_{\rm mon}^l,\qquad
  U_Z V=\left[\sum_{j=0}^{m_2-1}Z^{j/m_2}(1+\xi)^{j/m_2}
                   \Pi_j V(Z(1+\xi))\right]_{\xi<D_*}.
\]
Use the branch with constant term one for \(Z^{1/m_2}\). The symbol \(V\) here is a polynomial in the algebraic frame. The actual transport and its inverse are
\begin{equation}\label{jet}
                          G_Z=U_ZU_1^{-1},\qquad G_Z^{-1}=U_1U_Z^{-1}.
\end{equation}
Thus the transport is the identity at \(Z=1\), although the polynomial-to-jet matrix \(U_1\) need not be. For endpoints too close to separate, insert an intermediate unit point away from both and use the same lifts and mode number in both steps. The intermediate matrices cancel. Changes of cyclotomic generator act on the input and output Tate coordinates by \(1,\chi_{\rm cyc}\), respectively. Conjugating the shear by these changes has exactly the effect of changing the root in the character projections. Indeed a change of generator by \(\chi\) has wire matrix \((1,\chi)\) and label matrix \(S_\chi=(1,\chi^{-1})\). Then \(S_\chi P_{\rm mon} S_\chi^{-1}=P_{\rm mon}^\chi\) and \(S_\chi\Pi_{\chi j}(P_{\rm mon})S_\chi^{-1}=\Pi_j(P_{\rm mon})\), relabeling the summation variable by \(\chi\). The projectors are formed on the complete repeated strings. The same Tate dictionary is used at every occurrence.

Take \(\lambda D_*\asymp R_* k^{-9}\). The energy estimate here only needs the degree-one polynomial case of \cite[lines \psl{8967}{9195}]{PS}. The inputs have index zero and the outputs index \(-1\). Along a logarithm coordinate the derivative is a holomorphic descent by one, of norm \(O(k^{-200-E_0})\) in the rescaled frame. The operators from separate variables have pairwise zero products on a scalar block. The cylindrical cutoff gives \(O(k^{-50}+k^{-400-2E_0}(k^3+k^{50}))\) in base energy. The two terms in the normalized Taylor bound of \cite[lines \psl{9220}{9395}]{PS} are \(O(k^{-11})\) and \(O(k^{-5})\), after requiring realized energy error at most \(k^{-20}\) in squared signal units. Use the signed-swap tail tests of that paper at the endpoints. This step uses the actual energy representatives, and compares other representatives separately in distance.

Let \(\mathcal A\) be the common geometric operand obtained from \eqref{prepare} and the residue construction, and let \(G_*\) be the product of these last scalar gates. Reserve fresh origin modes by identity amplification after clipping the template expressions. On the ideal geometric product the successive scalar endpoints \(Y_i\) may be realized on one register with common passive factors. For the other factors \(P_*\), isometry gives
\[
 d(G_*\mathcal A,P_*\otimes Y_m)\le d(\mathcal A,P_*\otimes Y_0)
                              +\sum_i d(G_iY_{i-1},Y_i).
\]
Thus no splitting of the actual clipped \(\mathcal A\) is assumed. No subgroup reading needs to be invariant under the scalar monodromy.

\section{Comparison of marked rows}\label{rows}
We need an extension of the row calculation of \cite[\S8]{PS}, since the geometric operand here still depends on the arc parameter after removal of its final gate. The key replacement is a two-centre calculation on the unmarked rows. The calculations below apply to a fixed finite prescription, with constants allowed to depend on its precision and the reading time.

\subsection{The three volume terms}
Prepare the three references from the same list of finite labels. At the complex places use the fixed-rank cyclic sections for recentering. A single conditional carry costs at most \(\log 2\) of entropy per cyclic factor. After this comparison a different ordering of the fibres merely amounts to a permutation of colder labels controlled by hotter ones. At the finite place use the exact common flat of Proposition~\ref{three}. For the nested template on the right complex chart recenter the two readings of \(I,J_0\) at time \(2b\), then take their midpoint. This requires no full right-hand mark.

Use \(X=G_*\mathcal A\) and \(Y=g_j\mathcal E_j\), where \(\mathcal E_j\) is the standard reference and \(g_j\) permutes the labels according to the subgroup or nested pair. The three trials use the same \(\mathcal A,G_*\). Carry along the same external templates in both operands. Convert all the preliminary operands to one common product of ordinary wires as in \cite[lines \psl{7025}{7089}]{PS}. The construction uses midpoints on pairs of wires, with unrelated temperature lists in extra slots. Taking the successive geodesic mean of \(m_0\) placements reduces the extra distance from the origin by a factor \(1/\sqrt{m_0}\). Clip and approximate geodesics by a finite mesh of joins of translated meets \emph{before} applying \(G_*,g_j\). Apply this simultaneously to the finite list.

To distinguish the two origins, before recentering let \(o\) be the cold anchor of the original width-\(T_0\) interval, as in Section~\ref{metric}. In the recentered space it is the common baseline of top \(J_0'\). In the calculation of \eqref{prepare} the origin is the \emph{enlarged} bottom \(c_-\), with top zero, on both registers. The point \(E_{\rm ext}\) changes only the external register and \(P_{\rm true}\) additionally places the seed on the main register \cite[lines \ezl{9546}{9582}]{EZ}. In a reading, time \(t'\) in the units of Section~\ref{metric} adds \(T_0t'\) to the baseline. Recentering preserves the relevant distances. The midpoint comparison uses the three readings at that common baseline.

For a presentation of \(X\) denote the equation rows by \(E_X\) and the output by \(S_X\). Use \(\wt Y=Y[-\sigma]\), with a common column score shift. Write \(E=E_X\oplus E_{\wt Y}\), \(S_\vee=(S_X,S_{\wt Y})\) for addition of the two outputs, \(d\) for the output dimension and \(f\) for total raw log volume. The positive-part increment of the relative law satisfies
\begin{equation}\label{switch}
 F_{XY}(\sigma)=\lim_{B_{\rm cl}}\frac1d
       \left(f(E,S_\vee)-f(E_{\wt Y})-f(E_X,S_X)\right).
\end{equation}
This is the switch formula of \cite[lines \psl{6296}{6317}]{PS}. We use \eqref{switch} also in the reverse order. It is an identity after the inner limit, at fixed \(k,n_*\). For a presentation with \(q\) output row blocks the normalized volume in Section~\ref{selection} divides by \(qd\), so that its contribution here carries a factor \(q\). An empty equation matrix contributes zero. All the nonempty block counts are bounded at fixed precision.

Distribute the final gate over every leaf of its operand. With scores removed, each row matrix is a fixed scalar matrix of full row rank times a block diagonal of invertible matrices \(V_i\). For a join, one operand can be set to zero. For a meet the difference of the outputs is onto and any common value can still be prescribed. Induction proves the rank assertion for the equations and for the equations stacked with the output. Choose a nonsingular full-size minor in the scalar matrix before evaluation. Row operations on that scalar matrix followed by the inverse of the unscored pivot of each row give identity pivots. Each nonpivot entry is a fixed scalar times \(V_i^{-1}V_j\). In a row involving only one operand,
\[
 (G_*V_i)^{-1}G_*V_j=V_i^{-1}V_j,\qquad
 (g_j V_i)^{-1}g_j V_l=V_i^{-1}V_l .
\]
Thus \emph{both} subtracted volumes have unmarked representatives in both orders. The gate determinants cause a normalized error \(o(R_*)\). The doubled operator has determinant one and the permutations have determinant of absolute value one. In \eqref{jet} the determinant per coordinate comes from the fractional powers and a triangular Taylor translation. Its log absolute value per dimension is \(O_k(1)+O(D_*+\log(2+D_*))\) at infinity, and zero at the designated place for these near-one units. This proves the determinant assertion by the mode bound. Each positive stacked row retains the full marked operation when that operation is present.

\begin{table}[ht]
\centering\small
\begin{tabularx}{\linewidth}{@{}p{.26\linewidth}p{.22\linewidth}X@{}}
\toprule
Trial & Complex centre & Required comparison at \(p\)\\
\midrule
\(Z_f\), positive row & \(0\) & Upper bound along the specified disc\\
\(Z_f\), negative rows & \(0\) and \(p\) & Matched bounds after unmarked re-expansion\\
\(A'\), all rows & \(p\) & Two-sided matched estimates\\
\(I\subset J_0\), all rows & \(p\) & Two-sided matched estimates\\
\bottomrule
\end{tabularx}
\caption{Each entry is used in both orientations of \eqref{switch}. The allowed row error is \(o(R_*)\).}\label{directions}
\end{table}

\subsection{Synchronizing the sheets}
\begin{lem}[The finite labels of the three readings]\label{labels-descent}
Use the compatible central presentations of Section~\ref{prepared},
including the preparation of the target before the readings. Assume
the specialization identities of Section~\ref{near}. At each level
one can prescribe the unmarked operand and all three reference
permutations before choosing the embeddings. For every extension of
the fixed finite-place embedding, at a common right evaluation in
the domains of convergence, each auxiliary sheet gives one operand
for the three references. On that sheet \(I=Z_f\cap A'\) and
\(J_0=Z_f+A'\) hold exactly. The sheet multiplicities agree for all
three trials and both orientations.
\end{lem}

\begin{proof}
\emph{Centres and lattices.}
Fix a number field \(K'\) supporting the geometric diagrams and their
compatible maps, containing \(K,\mathrm i\), and fix the embedding at
the chosen place over \(v\). Take a geometrically connected auxiliary
curve \(C'\) finite \'etale over
\(Y=\operatorname{Spec}K'[y,1/\Delta]\) after the fixed shrinkings.
Include \(0,p\) among the zeros of \(\Delta\). Use the same lift to
\(C'\) for the entire diagram. The maps between the systems at the
ordinary centres are horizontal arithmetic maps. The de Rham columns
defining the flags enter the arcs, never the finite wire maps.

Use free cohomology lattices, saturated intersections and their
quotient lattices \cite[lines \mpl{3376}{3423}]{MP}. Locally over
\(\Z_2\) each saturated inclusion splits as a module inclusion, so
these inclusions and quotient sequences survive reduction. For a
rational identification of lattices multiply the entire map by a
fixed integer and implement the resulting \(a\) by \([a,1]\) with
a cold target, as in Section~\ref{prepared}. This quotient is onto
even if \(a\) acquires a kernel modulo two. Use one maximum dyadic
level for the finitely many bands at \(k\), taking smaller bands by
the prescribed subquotients. Use two real copies of each module and
the contragredient action on labels.

\emph{A common choice at the cusp.}
For simultaneous bridges use one \(w\), a single root
\(W=w^{1/e_k}\), and at infinity one determination of \(\log w\).
With separate variables for disjoint products apply this rule to
each shared variable. For the projective change of bridge coordinate
\(\phi(w)=a w/(1+(a-1)w)\) fixing zero and one take
\[
 \phi(w)^{1/e_k}=a^{1/e_k}W(1+(a-1)w)^{-1/e_k}
\]
with unit factor through one. One can take \(a\) constant, avoiding
the finitely many forbidden values at the generic centre. Conjugating
the choice of the root of \(a\) changes the comparison by inertia.
Each factor's presenting chain is preserved and inertia is trivial on
its output, hence also on the tensor quotient. Subsequent chains
pulled back from this quotient are preserved
\cite[lines \ezl{4483}{4516}, \ezl{8603}{8610}]{EZ}.

Take \(e_k\) divisible by the finite inertia orders, for example a
common multiple of the fixed initial orders and the orders of the
finitely many frame groups at the maximum level. Bounded ranks and
\(O(\log k)\) digits permit \(\log e_k=O(1+\log k)\). The relevant
divisorial valuations have residue characteristic zero. After this
root change the normalization of a frame torsor is \'etale at the
generic point of the cusp divisor by tameness, and along the whole
section by purity on the smooth chart away from the other punctures
\cite[lines \mpl{7313}{7323}]{MP}. Restrict to \(W=0\) and then
to zero ordinary increments. This gives the tangential frame torsor
over \(C'\). On the completed ordinary and root chart finite \'etale
lifting identifies it with its pullback from the centre. At a complex
evaluation this is continuation along the ordinary path inside the
product polydisc and the chosen sector in \(w\). Any two ordinary
paths inside that polydisc with the same endpoints are homotopic.
Two different deformations use only their common central map in these
coordinates \cite[lines \mpl{4964}{4985}]{MP}. No path joining the
two distant \(y\)-centres is needed.

\emph{The two algebras.}
Enlarge constants to \(K_k\) for the finite frame functions, the
constant vertex and label choices, and compatible roots, including
the primitive root in \eqref{jet}. Neither the frame ranks nor these
constants depend on the number of replicas or modes. Both embeddings
are restricted only on \(K'\). Put \(R_k=K_k[y,1/\Delta]\).
Over \(C'_{K_k}\) take the fibre product of the tangential frame
torsors just constructed and the frame torsors of the central
systems, including the physical output systems. Reuse a frame for
every occurrence of the same coordinates, reducing it for smaller
levels. Where two systems are identified by a map use its matrix in
the chosen frames. For a constant system one may instead fix its
frame over \(K_k\). The composite finite \'etale cover of \(Y_{K_k}\)
has algebra \(\mathcal B_0\), free over the principal ideal domain
\(R_k\). Take the whole product above each geometric choice,
irrespective of the mark.

For the final band write \(N=2^m\), \(\Lambda_N=\Z/N\Z\). Let
\(\mathcal V_N,\mathcal B_N\) be the reductions of the free lattices
of \(V_y,B\) on \(Y\), the latter pulled back from the ground field.
The finite locally constant sheaf
\[
       \underline{\Hom}_{\Lambda_N}(\mathcal V_N,\mathcal B_N)
\]
is represented by a finite \'etale scheme with algebra \(A_L\) over
\(R_k\) after extension of constants. Denote the universal map by
\(\mathfrak L\) and write \(h=p^{-u_*}\mathfrak L\), using that \(p\)
is odd. This includes every homomorphism in each fibre.

Over \(K_k((y))\) take the section \(r_0\bmod N\). Over
\(K_k((x))\), \(x=y-p\), take the submodule \(D\) obtained by
reducing the saturated lattice of \(D_A\), and the map
\[
               h_D=(J_2u_g^{-1}q_p)|_{D_{A,\Z_2}}\bmod N .
\]
Reduce the integral composite, using the image lattice for \(q_p\).
Indeed \(r_p\) kills \(T-1\), so inertia preserves \(D_A\) and acts
trivially on its quotient by \(I_p\). Specialization, pullback and
\(J_2\) are arithmetic. Both centroid actions over the fixed field
are trivial, hence \(u_g^{-1}\) intertwines them. This proves descent
under both inertia and the constant-field action. Descent of a
submodule means stability under these actions. Its individual vectors
can move. The same specialization argument gives descent of \(r_0\).

For each \(\tau:K_k\hookrightarrow\C_p\) above the fixed embedding,
the section from compact supports on the good characteristic-zero
part of \(\operatorname{Spec}\mathcal O_\tau[[y]]\) has left germ
\(r_0\). Here \(\mathcal O_\tau\) is the integer ring of
\(\operatorname{Frac}(\mathcal O)\tau(K_k)\). Substituting \(y=p+x\)
carries it to the section with right germ \(L_pr_p\) by restriction
of the same sections in Section~\ref{near}. Thus \(h|_D=h_D\) for
this determination by \eqref{quotient}. Changing the extension
transports the frames and submodule together, and the restricted
identity still holds. There is no demand that the full right germ
descend to a fixed number field. The passage from germs to convergent
coefficient evaluations is detailed in Lemma~\ref{common-germs}.

\emph{Three tables.}
Suppress the two real copies. In \(S\) collect the matched trivial
inputs into \(M_0\) and use \(v,b\) for the free geometric outputs.
Choose a complement \(C_0'\) of the diagonal and zero conditions
in the full wire group \(H\), so that
\[
 H=J_0\oplus C_0',\qquad
 J_0=M_0\oplus\mathcal V_N\oplus\mathcal B_N\oplus\mathcal B_N .
\]
Here \(t\) denotes the prepared target coordinate and the two copies
of \(\mathcal B_N\) are identified arithmetically. In coordinates
\((a,v,b,t)\) of \(J_0\) the tests are
\[
\begin{array}{c|l|l}
 \text{reading}&\text{equations in }J_0&\text{coefficient algebra}\\ \hline
 Z_f & t=h(v)-b & \mathcal B_0\otimes_{R_k} A_L\\
 A'  & v\in D & \mathcal B_0\otimes_{R_k} K_k((x))\\
 I\subset J_0 & v\in D,\quad t=h_D(v)-b
       & \mathcal B_0\otimes_{R_k} K_k((x)).
\end{array}
\]
Each displayed flag consists of free direct summands, by saturation
and the free target coordinate. In the framed module choose the first
ordered basis in a fixed enumeration adapted to the indicated flag,
using only its own row of the table. For a column basis matrix \(P\)
the map on labels to the adapted coordinates is \(P^{\mathsf t}\).
Its inverse is the permutation \(g_j\) sending the standard reference
to the physical labels. All these choices are functions of finite
matrices or submodules in actual frames, hence constant on open and
closed pieces of the displayed schemes. Their permutation entries
are sums of the corresponding idempotents. For residue preparation
use fixed rules to choose cyclic generators and their lifts, retaining
the least nonnegative representatives in the sections themselves
\cite[lines \psl{7663}{7698}]{PS}. This construction needs no
equivariant choice of basis in an unframed module.

At the common right evaluation choose any complement \(E\) of \(D\)
in \(\mathcal V_N\). Put \(E_h=\{(0,e,0,h(e)):e\in E\}\) and let
\(B_t\) be the last summand of \(J_0\). Then
\[
 J_0=I\oplus E_h\oplus B_t,\qquad Z_f=I\oplus E_h,\qquad
 A'=I\oplus B_t .
\]
In fact subtract the indicated \(E_h\) part, leaving \(v\in D\),
then subtract \(t+b-h_D(v)\) in the last coordinate. The resulting
element lies in \(I\), uniquely. This joint basis is used only for
the metric identity. In dual coordinates it gives the four factors
of Proposition~\ref{three}. Separate adapted bases give the same
exact readings, since they change coordinates within equal
temperatures and permute colder labels conditional on hotter labels \cite[lines \psl{4768}{4774}, \psl{5155}{5167}]{PS}. For the coldest label in a three-step reading copy both hotter coordinates at each colder tap, as in \cite[lines \psl{5012}{5016}]{PS}.
In particular the right tables never use \(h(e)\) for \(e\in E\).
The clipped approximations are made in standard coordinates before
applying \(g_j\). Isometry gives the same error against the exact
reference for each adapted basis, even if the approximations differ.

\emph{Changes of frame and splitting.}
Write \(P_i\) for the label permutation induced by a change of wire
coordinates at a vertex \(i\). Equivariance of the frame function
changes a jet step \(T_{ij}\) into \(P_jT_{ij}P_i^{-1}\), since
constant permutations commute with truncation. Consecutive changes
cancel, including at each checkpoint where the marked vector is
expressed in the new coordinates. The doubled formula uses the same
change on both copies. This applies also to lifts on different
components by the full frame group action
\cite[lines \mpl{7304}{7310}]{MP}, \cite[lines \ezl{9149}{9153}]{EZ}.
At a Tate output the change of primitive root acts by the label
permutation \(S_\chi\) of \eqref{jet}. Its conjugation of
\(\Pi_{\chi j}\) gives \(\Pi_j\), with the unit root through one
unchanged. Make the norm and entropy calculations in integral Betti
frames and then transport the whole experiment
\cite[lines \acl{13900}{13908}, \acl{15351}{15359}]{AC}.
Indeed, modulo \(2^{2l}\), multiplication by \(1+2^l\) replaces
the upper \(l\) digits by the sum of the upper and lower halves
modulo \(2^l\). For uniform input the conditional entropy of the
new upper half given the old one is \(l\log 2\). Thus a general
finite basis change alone need not have small cost.

Use tensor products over \(\mathcal B_0\) for simultaneous factors,
extending scalars in the marked row as indicated. Only after this
operation represent coefficients by multiplication on \(\mathcal B_0\),
keeping \(A_L\) in the scalars. For an \(R_k\)-basis \(b_i\)
and trace dual \(b_i^\vee\) the evaluation matrix and its inverse are
\[
                 (\omega(b_i))_{\omega,i},\qquad
                 (\omega(b_i^\vee))_{i,\omega}.
\]
They split the multiplication matrices into the complete expressions
on the sheets \(\omega\). Evaluation of the mark is a single scalar
homomorphism even in subsequent ordinary tensor powers. Taking the
regular representation also in the mark would average over
unrelated homomorphisms.

The two evaluation matrices have norms bounded at fixed \(k\)
independently of the mode and replica counts. Indeed every basis
and dual basis element satisfies a monic polynomial over \(R_k\).
At \(p+x\) the absolute value of \(\Delta\) on the sufficiently small
right circle is a fixed nonzero constant times \(|x|^{\ord_{y=p}\Delta}\).
The same bounds hold along the generic unit lists. Always use
\(w^{1/e_k}=(x^{1/e_k})^{b_0}(w')^{1/e_k}\) after the right
rescaling, including in the evaluation of the left row. Order the
sheets at each evaluation once for all trials and pass to the
common iterated limit. The finite permutation data stabilize there
\cite[lines \psl{6742}{6762}]{PS}. The changes act only on
the origin index and the matching row index. The single-leg estimate
of \cite[lines \psl{4145}{4154}]{PS} makes their normalized volume
cost vanish in the cloud limit. Copying the tag as below then gives
equal dimension weights \(1/\rk\mathcal B_0\). On each sheet keep
the very same clipped operand with the same final scalar operation
for all three readings. Restore only the references in the common
flat. The midpoint inequality is applied on each sheet and then
averaged. This is a common point in the product with squared metric
the weighted sum of the squared metrics. The point can depend on
\(\tau\). A volume comparison for this average gives no selection of
a particular sheet or uniform discrepancy estimate in \(\tau\).
\end{proof}

\subsection{The coefficient target}
An extra step in the sheet calculation is needed before using direct sums. The evaluation basis tags the origin coordinate and its output, but does not itself copy the tag to every other cloud position. For each sheet project to its basis vector and insert the same tag at each of the finitely many other positions. Sum these tensor restrictions over the sheets. Erasing the copies uses local summation. Both operations commute with subsequent changes at the hub. By \cite[lines \acl{2123}{2141}]{AC} and \cite[lines \psl{4543}{4565}]{PS} their costs, including the entropy correction in the direct sum rule, tend to zero at fixed \(k,n_*\). In fact the number \(d_{\rm br}=\rk\mathcal B_0\) is then fixed, and the cost is \(O_{k,n_*}(\lambda\log(2d_{\rm br}))\). This argument is applied to evaluated row volumes only. One must not insert additional sheet tags into every coefficient prior to forming its deterministic target.

For \(\alpha=0,p\) let \(S_\alpha=ck^a,k^\beta\), respectively. Put
\[
 S_s=S_u=k^\gamma,\qquad S_w=C_0 k,\qquad S_{r_*}=k^a(\log k)^3 .
\]
At the finite place divide the depths of the matched variables by \(A_*=k^a\). The left variable \(t\) will instead be specialized to \(p+x\). In an unscored row with identity pivots, group the words in the \(\ell\)-th tensor power by their column counts \(\nu\). Write \(s_\nu\) for the sum of their scores and \(C_{j,I,\nu}^{\alpha}\) for the corresponding coefficient of \((y-\alpha)^j\) and the remaining monomial of multi-index \(I\). For the common geometric functional \(\mathcal H_z\) at hub position \(z\), define
\begin{equation}\label{geomtarget}
 E_z^\alpha=\limsup_{\ell\to\infty}\max_{j,I,\nu}
 \left\{\frac{\mathcal H_z(C_{j,I,\nu}^\alpha)+s_\nu-
         \lambda(S_\alpha j+\mathbf S\cdot I)}{\ell}
                       -z\log d_*\right\},\qquad
 E^\alpha=\lim_{z\to\infty}E_z^\alpha ,
\end{equation}
where \(d_*\) denotes the hub dimension. The number of scored groups and points is bounded for a fixed prescription. The modes and auxiliary sheets have a common origin position. The right-hand sides are deterministic, preceding the sampling of embeddings and local functionals.

The following bounds are the required input for applying the matched-radius estimates. In the original \(s,w,u,r_*\) coordinates, the common degree bound for the polar divisor in \(y\) is
\begin{equation}\label{pole}
        L_I=\left\lceil C\{\ell(D+C_k)+i_s+\textstyle\sum |i_w|\}\right\rceil .
\end{equation}
Use all poles, including infinity, for the negative rows. For the positive marked row count only the finite poles. Pole orders on a ramified sheet are expressed in units of the base parameter. Neither \(i_{r_*}\) nor \(i_u\) occurs in \eqref{pole}. The target containing \(r_*,u\) is prepared independently of \(y\), and at each fixed \(u\)-degree the growing scalar operator has only polynomial dependence on \(y\). It has disappeared entirely from the negative rows.

\subsection{Scalar gates and the order of truncation}\label{scalarest}
We separate the growth coming from the final gates from the cost of the geometric frames. All heights in this subsection are weighted sums of local bounds. At each fixed place over \(p\) the estimates on individual coefficients concern the given embedding of the fixed data field, with all its extensions. Denote the order of the binomial truncation in \eqref{kumpoly} by \(J_*\). The order \(J\) of Section~\ref{arcprice} pertains to different arcs.

\begin{lem}\label{scalargerm}
In the \(t\)- and \(x\)-expansions of a scalar gate \eqref{jet} and its inverse, all exponents are nonnegative. The local log bounds on the coefficient of \(q^j u^i\), \(q=t\) or \(x\), can be taken of the form
\[
       b_v+j h_{q,v}+ i h_{u,v}.
\]
With \(L_k=1+\log k\) they satisfy
\begin{align*}
 \sum_v n_v b_v &\ll C_k+ D_* L_k+\log(2+D_*),\\
 \sum_v n_v h_{t,v}&\ll L_k,\qquad
 \sum_v n_v h_{x,v}\ll L_k+N/M,\qquad
 \sum_v n_v h_{u,v}\ll (1+M)L_k .
\end{align*}
The term \(C_k\) is independent of both inner indices. In the original \(y\)-coordinate every fixed \(u\)-coefficient is a polynomial in \(y\). For \(0<h_*<\log p-c\), the log Gauss norm of that polynomial at radius \(e^{-h_*}\) at the designated place is at most \(C(1+M)L_k i\), including for the inverse.
\end{lem}
\begin{proof}
For a scalar entry \(P_0(y)\) before the binomial substitution write
\[
 \log^+ |[q^j]P_0|_v\le a_v+j h_{q,v},\qquad
                  \sum_v n_v a_v\ll(1+M)L_k.
\]
For \(F_M,d_M\) this follows by charging the entire coefficient list to \(a_v\), including the translation by \(p\). For the interpolation entry at the left use the slope bound following \eqref{den}. Applying \(\partial\) to \(y^n\) gives \(n(y^{n+1}/p-y^n)\), so no contributing original exponent exceeds the resulting exponent. A word of length \(O(M)\) costs \(O(M\log(N+M))\) in total log height, including the denominators from the fixed root degree and \(((e_0 M)!)^{2r_{\rm nil}}\). At infinity the number of paths through the two terms of each derivative and the coefficient sum of the filter are covered by the same bound. At finite places one uses the maximum. This proves the assertion at the left. At the right the translated polynomial has global log height \(O(N+M\log(N+M))\). Its constant term is zero and the first possible nonzero degree is \(M+1\), giving the stated \(x\)-slope.

On the left at the designated \(v\), one obtains a stronger Gauss bound without using the sum over places. The coefficients \(h_i\) of \(H^\circ\) have \(v\)-adic norms at most \(C(i+1)^C\). The identity at the end of \eqref{polys} gives the same bound at \(i=N\) for the correction term. Thus the norm of \(P_N\) at any fixed radius strictly less than one is bounded independently of \(N\). The filter adds at most \(C(1+M)L_k\) in log norm. For the fixed geometric entries use the total height bound above.

The coefficient of \(u^l\) in \(Z_{P_0}-1\) involves at most \(l\) copies of \(P_0\) and the denominator \(l!\), with \(1\le l\le J_*\). At a place above the rational prime \(q_0\) charge
\[
                   \mathbf1_{q_0\le J_*}\frac{\log q_0}{q_0-1}
\]
to the \(u\)-slope. The sum is \(O(1+\log J_*)\) by the same factorial count as in Section~\ref{arcprice}. At infinity use the product of \(P_0-j'\), \(0\le j'<l\), divided by \(l!\). The factors \(1+j'\) cancel the factorial, and the number of ordered decompositions of a \(q\)-degree \(j\) into \(l\) parts is bounded by \(2^{j+l}\). These costs increase the two slopes by constants. Every use of \(a_v\) is accompanied by at least one \(u\)-degree. In particular there is no contribution \(D_* a_v\) to the offset.

In \eqref{jet}, each character block and its inverse use translations of polynomials, truncated multiplication by \((1+\xi)^{\pm j'/m_2}\), and powers of \(Z\) with exponents in \(m_2^{-1}\Z\) of magnitude \(O(1+D_*)\). No denominator \(Z-1\) occurs. For an exponent \(b\) of this kind and \(l\ge0\), \(\binom{b}{l}\) is integral away from two, and its positive log norm at two is at most \(l(\log m_2+\log 2)\). At infinity Cauchy's estimate on a circle of radius \(1/2\) gives log norm \(O(l+1+D_*)\). In powers of \(Z-1\), \(l\le i\) for the \(u^i\)-coefficient. The inner factors in \(\xi\) use \(l<D_*\). At infinity matrix products introduce at most \(O(\log(2+D_*))\) in additional log cost per multiplication. The finitely many character projectors are controlled by the group algebra on the whole repeated string. Their number and their field depend on \(k\) only. This proves the bounds. At the chosen odd prime every projector and every binomial change of mode coordinates has norm at most one. Applying the ultrametric inequality at the Gauss point gives the last assertion without a mode offset.
\end{proof}

\subsection{Common algebraic data on the punctured charts}
Fix \(0<h_*<\log p-c\). We denote by \(C_{I,\nu}(y)\) the coefficient before expanding in the base variable, using the original variables for \(I\). In local radius bounds we will rescale the other variables by powers of a base parameter \(q\). In the two comparisons \(q=y-\alpha\).

\begin{lem}[Common coefficient rings and radii]\label{common-germs}
Use the actual polynomial pullbacks of Section~\ref{arcprice} and the
regular frames of Section~\ref{frame}. Take $\Delta$ fixed, with $0,p$
among its zeros, and round $L_I$ in \eqref{pole} up to an integer.
The unmarked coefficients in the original variables belong to $R_k$.
The positive coefficients with the full mark belong to the finite
\'etale $R_k$-algebra $A_L$ prior to restriction to a germ. They satisfy
\eqref{pole} with the respective conventions there. On a cover this
means domination by the pullback of a divisor of degree $L_I$ on the
base. The right restricted
tests have expansions over $K_k((x))$ at fixed other exponents.
These statements hold with the same basis of $\mathcal B_0$ for all
the tests.

After the rescalings below, a coefficient of any one geometric matrix
or its inverse, of index $(j,I)$ in the base and other variables, satisfies
\begin{equation}\label{common-radius}
 \log^+\|C_{j,I}\|_v
 \le b_{k,v}+a_{k,v}\bigl(D+j^++\textstyle\sum_i I_i^+\bigr),
 \qquad \sum_v n_v a_{k,v}=O(1+\log k).
\end{equation}
Here $j$ and the cusp exponents are at least $-C_k-CD$, the ordinary
exponents are nonnegative, and $\sum_v n_v b_{k,v}=O_k(1)$.
The offsets are independent of the cloud and replica numbers.
At every place above a given rational prime the slopes are individually
$O(1+\log k)$. The marked positive coefficients satisfy \eqref{gauss}
for every extension of the prescribed embedding.
\end{lem}

\begin{proof}
\emph{The two base changes.}
For each bridge choose the affine chart with the ordinary increments
independent. Include its finitely many nonvanishing conditions at the
central section in the choice of the good curve. Use the inverse image of
this chart under the polynomial maps at level $k$. The section over the
good curve survives because the increments vanish at $s=0$. On this
pullback choose the equivariant unit and inverse by Section~\ref{frame}.
They are regular throughout the prescribed open. An extra denominator
arising from a choice of a rational trivialization could invalidate the
argument.

At a cusp write $w=W^{e_k}$ with $e_k$ divisible by the orders of the
finite groups in the bounded list of covers, including the fixed initial
orders. One may take $\log e_k=O(1+\log k)$. By tameness in characteristic
zero and purity the normalized cover is \'etale along $W=0$ over the
good chart. This normalization can be made before the polynomial
substitution. Its pullback near the centre is finite \'etale over a
smooth scheme, hence normal, and agrees with the prescribed cover off
$W=0$. Uniqueness of normalization identifies it with the normalization
after substitution. At an ordinary point one can use the Taylor variable
directly. In the completion along all the centres, a finite \'etale algebra
is the unique lift of its reduction. Hence after recording the central
choices in $\mathcal B_0$, the selected sections lift uniquely in the
ordinary and root variables. The frame entries and the entries of the
inverse have expansions over $\mathcal B_0$, with only bounded negative
cusp exponents at each fixed $k$. Indeed after multiplication by powers
of the cusp coordinates they are regular on the normalization near the
centre. One can check this in codimension one, using a finite affine cover.
Repeated occurrences use the same lifted section.

Let $(b_i)$ be the chosen $R_k$-basis of $\mathcal B_0$ and $(b_i^\vee)$
its trace dual, which exists over $R_k$ by \'etaleness. For any coefficient
$a$, the matrix of multiplication has entries
\[
             m(a)_{ij}=\tr_{\mathcal B_0/R_k}(b_i^\vee a b_j).
\]
The same formula holds after extending the scalars to $A_L$, taking
the trace in the $\mathcal B_0$ direction only. All finite label
instructions can be prescribed by a table in the chosen frames, using
one choice for each possible finite datum. Their entries on a cover
trivializing the labels are locally constant. In particular the table
for the full mark uses just the universal finite homomorphism over
$A_L$. For the restricted tests the table is defined over the right
Laurent field, by specialization and \eqref{quotient}. Galois equivariance
here concerns the data in the selected frames, including the Tate
coordinates. A section of a finite quotient need not be natural in an
unframed group. On a splitting field of the central frames these
permutation entries are zeros and ones, so the restricted tables
require no new analytic radius estimate.

Compute a whole geometric expression over this algebra, using tensor
products over it for the wires. The trace formula then gives its matrix
over the indicated scalar ring. On a splitting field this is the direct
sum over the sheets of the complete expression. Apply ordinary tensor
powers to that matrix. Thus in a product of $\ell$ entries there are
$\ell$ independent sheet indices and one value of the full mark.
Evaluation of that mark is a ring map and commutes with the tensor powers
and coefficient extraction. On the left it is the Laurent-field point
given by the arithmetic specialization $r_0$, which is defined over the
fixed field since specialization of compact supports is functorial over
that field. All changes of basis and table entries just described can
therefore be formed before sampling any extension of constants.

\emph{Fixed charts at the boundary.}
At a removed point take $q=y-a$, or $q=1/y$ at infinity. On each fixed
auxiliary curve write $q=\tau^e$ in a fixed \'etale neighbourhood.
Initially write each ordinary increment as $\delta_i=q^B v_i$ with
independent $v_i$, and rescale the local line coordinate at the point
under consideration by $q^B$ as well. To see that this gives a fixed
chart, translate an \'etale equation by its central solution and apply
the inverse central Jacobian. Write the unknown increment as $\tau^H T$
and divide by $\tau^H$. First choose $H$ so large that all terms of degree
at least two in $T$ at zero increments are divisible by $\tau$. Then
choose $B$ so large that all terms involving an increment are divisible
by $\tau$. The resulting equations reduce to $T=0$ modulo $\tau$.
The same choices, increased finitely many times, make each required open
condition divided by its central value a unit. This includes the differences
from the other punctures. The only boundary divisors in this chart are
the base coordinate and, in a cusp chart, the rescaled cusp coordinate.

Normalize the fixed level-two covers here after taking fixed roots of
these divisors. The normalization is \'etale near the centre by the
same purity argument. The finite simple-root presentations give radii
with bounded total logarithmic loss by
\cite[lines \acl{15450}{15493}]{AC}. For several variables the same
contraction uses their maximum norm. Now substitute $s=q^{b_0}s'$
and the actual $\delta_i$, and use $q^{b_0}$ also to rescale the local
line coordinate. The exponent $b_0$ can be chosen once. In fact the
$s^n$-coefficient of an increment has pole at most $Cn$, by
Section~\ref{arcprice}, and $n\ge1$. Taking $b_0>B+C+1$ absorbs this
pole even after division by $q^B$.

More explicitly, clear the fixed poles of the finitely many generators
in \eqref{factcoef} by powers of $\tau$. The resulting algebraic germs
have order-$j$ coefficients of positive logarithmic norm at most
$(1+j)d_v$ for a fixed summable list $d_v$ of finite support including
infinity. This follows from simple-root recursion, enlarging $d_v$ at
the finitely many exceptional places. In products of $O(n)$ generators
the bound becomes $C(n+j)d_v$, including the number of terms at infinity.
At a finite place over $l$ add at most
\[
                 Cn\,\mathbf1_{l\le J}\frac{\log l}{l-1}.
\]
Indeed the factorial indices have sum at most $n$ and each is at most
$J$ before the exact \'etale lifting. This also bounds products in
orders greater than $J$. Decreasing the radii by these slopes puts
the substituted increments inside the fixed charts. The additional
total loss is $O(1+\log J)$ and the loss at any fixed prime is bounded.

\emph{Higher covers and Laurent estimates.}
After the fixed initial level the product of the remaining frame groups
is a $2$-group of logarithmic order $O(1+\log k)$. The central frame
choices used for the trace formula come from the same towers restricted
to the centres. Include them among these finitely many covers, allowing
also the roots of the change of cusp scale. In particular the relation
$w^{1/e_k}=q^{b_0/e_k}(w')^{1/e_k}$ is implemented with common roots.
Algebraic normalization after
further roots gives a Laurent expansion on each branch by purity.
Its lower bounds at fixed $k$ also cover the finitely many functions
$b_i,b_i^\vee$ on the central sheets.

To bound the radius at a finite place, restrict the rescaled coordinates
to $(q,s',w')=(\xi,\eta_1\xi,\eta_2\xi)$, or the same formula with the
ordinary line coordinate. Work in a complete algebraically closed
extension with the residues of the $\eta_i$ algebraically independent
over the residue field of the algebraic constants. Take a fixed initial
root of $\xi$ to split the initial covers. On this punctured disc the
higher torsor is marked near zero by the algebraic root chart. By
\cite[Lemma H.13]{AC} each order-two step multiplies the radius in this
same coordinate by $|4|_v$. Conversion back to $\xi$ uses only the
fixed initial degree. At a fixed total degree $d$, the norm of the sum
\[
           \sum_{j+i+h=d} c_{j,i,h}\eta_1^i\eta_2^h
\]
equals the maximum norm of its coefficients. The sum is finite by the
Laurent lower bounds. After scaling and reduction, its distinct monomials
in compatible roots of the $\eta_i$ are linearly independent, including
at the dyadic places. This proves the multivariate radius bound.
At infinity the usual covering argument on a product of punctured
discs gives the same assertion without loss at higher levels.
The target chart independent of $y$ uses the same argument in its own
variables, taking the cusp or an ordinary coordinate as the first one.

For each fixed $k$ the Laurent series after removal of poles are integral
outside finitely many places by the simple-root recursion on the final
normalization. On the remaining discs shrink slightly with bounded total
additional loss. The supremum bounds there enter $b_{k,v}$. This proves
\eqref{common-radius} before taking jets, with $D=0$. The change from
the group algebra to any repeated permutation representation costs
at most the sum of the absolute coefficients at infinity and their
maximum at finite places. In particular the offsets work at all replica
numbers.

At an ordinary point the extraction of $l=O(D)$ Taylor coefficients
costs at most $b_0 l$ in the lower base exponent. In the cusp formula
of Section~\ref{frame}, the term indexed by $\nu$ at jet order $l$ has
factor $\binom{\nu}{l}(1-w)^l w^{\nu-l}$. For a fixed output exponent
$h$ one has $h\le\nu\le h+l$. At finite places the extra logarithmic
cost is at most $2l\log|e_k|_v^{-1}$, by integrality away from divisors of
$e_k$ and the factorial estimate elsewhere. At infinity it is
$O(1+|\nu|+l)$ by Cauchy's inequality. Translation and multiplication
in the truncated rings have at most exponential cost in $O(D)$ at
infinity. In a bounded product the number of exponent decompositions
at a fixed index is polynomial in the shifted indices for fixed mesh,
with degree independent of the mesh. Its logarithm is absorbed in
\eqref{common-radius}. The inverse formulas use the same operations.

Undoing the rescalings gives a pole bound
$C(D+C_k+i_s+\sum |i_w|)$ for one entry. Taking a trace adds only the
pole bounds of the basis and dual basis at fixed $k$, since on a splitting
field a trace is a sum. The target contributes only a fixed-level basis
cost in $y$, and the scalar gate has polynomial coefficients in $y$ at
each fixed $u$-degree, also for its inverse since $Z_{P_0}(y,0)=1$.
In the unmarked rows this gate cancels. For each cusp the sum of the
absolute exponents in $\ell$ factors is at most the absolute total plus
$2\ell(C_k+CD)$. Summing over the fixed deleted points proves \eqref{pole}.

\emph{The designated determination.}
Let $\tau:K_k\hookrightarrow\C_p$ extend the fixed embedding, and let
$\mathcal O_\tau$ be the integer ring of
$\operatorname{Frac}(\mathcal O)\tau(K_k)$. Restrict the universal mark
by the compact-support section of Section~\ref{near}. For any entry
$f$ of $\Delta^{L_I}C_{I,\nu}$ the polar bound at every finite point
gives integrality over $K_k[y]$, by normalization. The restriction lies in
$\operatorname{Frac}(\mathcal O_\tau[[y]])$. Multiplying by a sufficiently
large power of $p$ makes it integral over $\mathcal O_\tau[[y]]$ by a
monic equation. Normality puts the scaled element in that ring. This
step proves convergence on the open unit disc without using the size
of the scaling power in any estimate.

The germ at zero is the base change of the arithmetic specialization
already used on the left. Under $x=y-p$ the isomorphism of the two
complete local rings takes this same section to the right one, whose
restriction is \eqref{quotient}. The change commutes with taking the
trace and with all the finite coefficient operations. Thus evaluating
at $y=p+x$ in the convergent right chart gives the same value for every
coefficient, with the same unmarked operand. This holds separately for
each $\tau$, allowing all the higher frame constants to be conjugated.

Finally evaluate at the Gauss norm of radius $\rho=e^{-h_*}$,
$0<h_*<\log p-c$. The scaled series converge in the completion of the
rational function field for this norm. The restriction to the chosen
section gives a point of $A_L$ there. Over an algebraic closure the
trace can be bounded by the maximum over the central sheets, since the
norm is nonarchimedean. Each fixed nonzero open condition at this
generic point has finite nonzero norm on every fixed auxiliary branch.
The initial-chart argument therefore works directly in the other
variables, with a uniform radius by the fixed-prime estimate above.
The higher steps lose no radius because $|4|_p=1$. The trace basis,
its dual and the frame bounds at this radius give an offset $C'_k$
independent of the modes, uniformly over the finitely many embeddings.
In the scalar gates $\Pi_j$ is integral at $p$ and all exponents in the
binomial changes of jets, also for the inverse, lie in $\Z_p$.
There is consequently no loss proportional to $D_*$ here. The
$u$-slope of the scalar entries follows from \eqref{den}, the tail
identity in \eqref{polys} and the cost of the filter. Including the
fixed Gauss norm of $\Delta$ gives
\begin{equation}\label{gauss}
\begin{split}
 \log\|[y^j]\Delta^{L_I} C_{I,\nu}\|_v
 \le h_*j+\ell C'_k&+C(1+\log k)(L_I+i_u+i_{r_*})\\
                    &+CM\log(N+M)i_u .
\end{split}
\end{equation}
Indeed the norm of the convergent series dominates the norm of each
coefficient times $\rho^j$. No simultaneous splitting of the frame
torsor on the open $y$-disc is required.
\end{proof}

\subsection{Two-centre recovery of the unmarked terms}\label{unmarked}
The pivot lower bound and the placement upper bound in \cite[lines \psl{6431}{6466}]{PS} give \(E^\alpha=O(R_*)\) and
\begin{equation}\label{cutoff}
       \frac{\lambda}{\ell}\big(S_\alpha |j|+\textstyle\sum S_i|I_i|\big)
                        =O(R_*)
\end{equation}
on a maximizing subsequence. Use the rescaled coordinates first and then undo the fixed change. This is permissible since \(S_\alpha=o(S_s)\).

For a negative row, the coefficient at fixed \(I,\nu\) lies in one space of rational functions in \(y\), after the common multiplication representation. A divisor of degree \(L_I\) bounds all poles including infinity. The Laurent coefficients of orders \(-L_I,\dots,L_I\) at either end determine this space injectively, since a nonzero function cannot have a zero of larger order than its polar degree. Any coefficient at the other end is a linear combination of at most \(2L_I+1\) such coefficients with the same scalars in every entry. The geometric functional ignores nonzero scalars and pays only \(O_z(\log(2L_I+1))\) for the sum. By \eqref{cutoff}, \(L_I=O_{k,n_*,B_{\rm cl},z}(\ell)\), so this term vanishes per copy. The radial loss per copy is bounded by \(\lambda(S_0+S_p)L_I/\ell\). Exchanging the ends gives
\begin{equation}\label{unmark}
       |E^0-E^p|/R_*
          \ll k^{\beta-1}+k^{\beta-\gamma}+o_{B_{\rm cl}}(1).
\end{equation}
This replaces the independence of the arc variable in the single-operand terms of \cite[lines \psl{7244}{7254}]{PS}.

\subsection{The designated positive row}\label{designated}

We use \eqref{gauss} after the multiplication representation and the tensor power, at each extension of the fixed embedding. The equality of the two determinations in Lemma~\ref{common-germs} applies coefficient by coefficient. The right chart converges at the matched radii for the geometric frames, with the table of the actual full mark on each sheet. This table acts by permutations regardless of the chosen embedding. The restricted tests use only \eqref{quotient}.

In the sum for the coefficient of degree \(j\) after clearing the poles, the original powers have degree \(j'\le j\). The finite-sum loss in the geometric functional is \(O_z(\log(1+L_I\deg\Delta))\). At \(y=p+x\) one has \(|y|_v=p^{-1}\). The radial term after restoring the left matched cost is at most
\[
       -A_*\lambda(\log p-h_*)j+\lambda ck^a j'
                    \le -A_*\lambda(\log p-h_*-c)j .
\]
Dividing back by \(\Delta^{L_I}\) costs
\(O(A_*\lambda(1+k^{\beta-a})L_I)\). Indeed \(x\ne0\) and
all other deleted points are fixed. We give the summation argument
because the number of coefficients used to clear the base poles
is unbounded as \(I\) varies. Write
\[
 \rho_k=(k^{\beta-1}+k^{a-1}+k^{\beta-\gamma}
        +k^{a+\mu-\gamma})\log^2 k+(\log k)^{-2}.
\]
Let \(M_{z,\ell}(\mathbf S)\) be the maximum in \eqref{geomtarget}
at zero before division by \(\ell\), including subtraction of
\(\ell z\log d_*\). The base depth \(S_0\) stays fixed in this notation.
For a nonzero original term denote the expression being maximized by
\(A_{j',I,\nu}(\mathbf S)\). Write \(I=I^+-I^-\) coordinatewise.
Only cusp powers can contribute to \(I^-\), and
\(\lambda\mathbf S\cdot I^-=O(\ell R_*)\) in the inner limit.
The upper bound on the hub functional from moving the cloud, as in
\cite[lines \psl{6431}{6466}]{PS}, gives
\[
 M_{z,\ell}(\mathbf S/2)\le O(\ell R_*)+o_{B_{\rm cl}}(\ell R_*)
 \qquad (z\ge 2R_*).
\]
For this, undo the rescaling with depths \(S_s/2-b_0 S_0\) and
\(S_w/2-b_0 S_0\), which remain positive. Equivalently the base
gain from a negative \(j'\) is at most \(\lambda S_0 L_I\);
the terms in \(i_s,\sum i_w^+\) are absorbed by half their original
depths. The other terms are bounded by \eqref{pole}.

Consider one cleared coefficient, including evaluation of its
monomial, column score and subtraction of \(\ell z\log d_*\).
Apply the local upper bound to the cleared coefficient itself,
using \eqref{gauss} for its norm. Apply the sum inequality only
to the geometric functional of this coefficient, using the
original coefficients at zero. They belong to the arithmetic
field because the initial mark is defined there. The resulting
local value is bounded above by
\begin{align*}
 &\max_{j'} A_{j',I,\nu}(\mathbf S)-c_1 A_*\lambda j
       +O_z(\log(2+L_I))\\
 &\hspace{12mm}{}+ C\rho_k(\ell R_*+\lambda\mathbf S\cdot I^+)
          +o_{B_{\rm cl}}(\ell R_*),\qquad c_1=\log p-h_*-c>0.
\end{align*}
Here \(j'\) runs only over contributing indices. In fact, after
removing \(h_*j\), the cost from the norm and the restored
denominator is bounded by a constant times
\[
 \lambda\left((k^\beta+k^a\log k)L_I+
 k^a\log k\big((1+M)i_u+i_{r_*}\big)+k^a\ell C'_k\right).
\]
The ratios to the respective depths of \(s,w,u,r_*\), and the
bound \(\lambda D/R_*=O(1/k)\), give exactly the asserted control.
The fixed-level offsets vanish after normalization at fixed \(k,n_*\).
The same bound covers the common rounding errors.

Take \(\epsilon=C\rho_k+k^{-2}<1/2\), increasing \(C\) if needed.
For \(A=A_{j',I,\nu}\) the affine identity
\[
 A(\mathbf S)+\epsilon\lambda\mathbf S\cdot I^+
   =(1-2\epsilon)A(\mathbf S)+2\epsilon A(\mathbf S/2)
      +\epsilon\lambda\mathbf S\cdot I^-
\]
reserves the decay \(k^{-2}\lambda\mathbf S\cdot I^+\) in the
bound above. We can now replace the first two terms on the right
by their maxima. At fixed \(\ell\) the same Gauss bound, denominator estimate and depth margins give convergence in coefficient norm. Thus continuity extends the bound for partial sums to the entire series. To sum use the exponential sum inequality
of \cite[lines \psl{6513}{6534}]{PS} at fixed hub. Its denominator
depends only on the placed points and the parameter, independently
of \(\ell\). The logarithmic loss in \(L_I\) becomes a polynomial
weight in \(\ell+\sum I_i^+\), by \eqref{pole}. The negative indices
and the column counts have polynomially many choices in \(\ell\)
on the fixed mesh. Geometric decay in \(j,I^+\) sums the polynomial
weight at cost \(O_{k,n_*,B_{\rm cl},z}(\log(2+\ell))\) in log units.
After division by \(\ell\) take the power limit, using also the
pivot lower bound for the full-depth maximum, and then the hub limit.
For the normalized log volume this gives
\begin{equation}\label{upper}
             V_p\le E^0+O(\rho_k R_*)+o_{B_{\rm cl}}(R_*).
\end{equation}
The bound is pointwise in the matched right-hand units. No lower
bound at a prescribed conjugate of the full right-hand mark is used.

\begin{example}[Why the right-hand return is restricted]
Take the Kummer family with endpoint \(\zeta(1+y)\), where the order of \(\zeta\ne1\) is prime to \(2p\). The unit \(1+y\) has a canonical \(2^m\)-th root through one on the open \(p\)-adic unit disc. At \(p\) this gives a distinguished root \(z_m\) of \(1+p\). Over any fixed number field \(E\), take a place \(\mathfrak q\) at which \(h=\ord_{\mathfrak q}(1+p)>0\). The ramification degree \(e\) of any extension of this place to \(E(z_m)\) satisfies \(2^m\mid eh\), whence
\[
                     [E(z_m):E]\ge 2^{m-\ord_2 h}.
\]
Prescribing this root in the global embedding would therefore cost a fraction tending to zero, even though its local power series is canonical. This is exactly the restriction avoided by using \eqref{quotient} in the two right-hand readings.
\end{example}

\section{Joint selection and transfer to the reference flat}\label{selection}
We describe the last estimates needed for \eqref{threeineq}. We evaluate a single sample in each chart. Consequently the allowed normalized error is \(o(1)\) and the full sum of the shallow slopes can be used directly.

\subsection{Matched radii and the size of the presentations}

We give a row estimate without any hypothesis on the origin of the
matrices in geometry. In particular, the exponent range in
\cite[lines \psl{6047}{6052}]{PS} will play no role. Write
\(\iota_v=\one_{v\mid\infty}\) and use the local degree weights \(n_v\).
Use the common geometric functional and the joint laws of
\cite[lines \psl{4276}{4338}]{PS}, with the same placements at both
places. Put \(A=1\) at infinity and \(A=1\) or \(k^a\) at the finite
place. The local functional has parameter \(\theta=A\lambda\).

\begin{prop}[Row estimate at arbitrary matched depths]\label{matched-row}
Use a bounded number of columns on one product of identity wires of
dimension \(d\), a bounded number \(q\ge1\) of row blocks and identity
pivots before scoring. Put \(d_*=qd\). The column flags are copied at
every cloud point. Assume the number of points is bounded, their
heights are \(O(\lambda k)\), the scores are \(O(R_*)\), and
\(\lambda^2\log d=O(\log k)\). Let \(S_i>0\) be depths in a bounded
number of variables. At fixed \(k\) take a number field and a Puiseux
mesh fixed through the replica and cloud limits. Assume for the
unscored coefficient matrices \(C_J\) that
\begin{equation}\label{rc-data}
\begin{split}
 J_i&\ge-m_i,\qquad \lambda\sum_i S_i m_i=O(R_*),\\
 \log^+\|C_J\|_v&\le b_v+\sum_i h_{i,v}(J_i+m_i),\\
 \omega&=\sum_v n_v\left(\frac{\lambda b_v}{R_*}
                    +\sum_i\frac{h_{i,v}+\iota_v}{S_i}\right).
\end{split}
\end{equation}
Here all bounds are nonnegative, poles are rounded up on the mesh,
and the norms are operator norms at infinity and maximum norms at
finite places. Use \(A/k+A\omega=o(1)\). As throughout this proof
such bounds allow \(o_{B_{\rm cl}}(1)\) at fixed \(k,n_*\), and their
constants after that limit are independent of \(n_*\).

Take depths \(S_i/A\), with independent uniform angles on the root
circles at infinity and a common generic phase at the finite place.
Let \(V\) be the normalized log volume and \(E\) the target
\eqref{geomtarget}, using all the variables with their indicated
depths. Then \(E\) exists, \(|E|=O(R_*)\), and at either rational
place \(v_0\) there is an exceptional set of places such that
\begin{equation}\label{rc-mean}
 \sum_{\substack{v\mid v_0\\v\ {\rm exceptional}}}n_v+
 \sum_{\substack{v\mid v_0\\v\ {\rm retained}}}n_v\,
     \mathbf E\frac{|V-E|}{R_*}
 \ll A/k+A\omega+o_{B_{\rm cl}}(1).
\end{equation}
At retained places the evaluated matrix also satisfies
\(\theta\log^+\|T\|_v=O(R_*)\) before scoring. One can impose the
norm bound for any fixed list of constituent matrices and inverses
with \eqref{rc-data}, adding their corresponding exceptional masses.
\end{prop}

\begin{proof}
We verify the changes of scale in the proof of the normalized volume
proposition of \cite[lines \psl{6407}{7006}]{PS}. For convolution on
the \(1/e_i\) meshes add one to each archimedean slope and
\(\sum_i\log(1-e^{-1/e_i})^{-1}\) to the archimedean offset per
factor. This bounds the sum over decompositions of a shifted
nonnegative multi-index by geometric series. It changes the right
side of \eqref{rc-mean} by at most a constant factor and a term
tending to zero in the cloud limit. In particular the estimate applies
to arbitrary tensor powers with these same slopes and the offset
multiplied by the number of factors. Take
\[
 \eta_v=\frac{\theta b_v}{R_*}
               +A\sum_i\frac{h_{i,v}+\iota_v}{S_i}.
\]
Exclude places with \(\eta_v>1/4\), of mass at most \(4A\omega\)
with the enlarged bounds. Summing the original series gives the
claimed log norm bound by \(\lambda S\cdot m=O(R_*)\). At infinity
the logarithm of the geometric sum on the mesh is fixed in the
cloud limit. At a finite place use the maximum norm. Round the
depths with relative error at most \(e^{-k^2}\) and the scores with
absolute error at most \(R_*e^{-k^2}\), using the divisible value
group of the completed algebraic closure.

At a hub \(z\ge2R_*\) let \(E_{z,\ell}\) be the maximum in
\eqref{geomtarget} before taking the power limit. Moving the cloud
to \((R_*,0)\) gives an upper bound for the geometric term after
hub subtraction of
\[
 O(R_*)+O\big((\lambda k)^2\log d/R_*\big)=O(R_*)
\]
per copy. The constant coefficient in the sector of balanced pivot
counts gives the reverse bound for the maximum in the power limit.
Indeed the logarithm of the multinomial multiplicity divided by
\(\ell\) tends to \(\log q\), compensating the block part of the hub
subtraction. Moving the hub out makes \(E_z=\limsup_\ell E_{z,\ell}\)
nonincreasing. This proves existence, boundedness and the cutoff
\(\lambda S\cdot |J|/\ell=O(R_*)\) on maximizing powers
\cite[lines \psl{6431}{6466}]{PS}.

Write \(V_z=P_v(T_{\rm sc})-(z+\iota_v\theta/2)\log d_*\). The
coefficient inequality for \(P_v\) gives
\[
 V_z\le L_{z,v}:=E_z+C R_*(\eta_v+e^{-k})
\]
also at archimedean depths \(S_i+1\). The Frobenius norm costs
\(\iota_v\ell\log d_*/2\) in log norm, exactly covered by the
subtraction. On the indicated cutoff the remaining costs are
\(O(R_*(\eta_v+e^{-k}))\) per factor. Beyond a sufficiently large
fixed multiple of the cutoff, at least a third of the decay of
each positive exponent survives and negative exponents cost
\(O(R_*)\) per factor. At fixed \(k,n_*,B_{\rm cl},z\) the number
of sectors and of mesh points in the cutoff is polynomial in
\(\ell\). The geometric tail and the sum inequality of
\cite[lines \psl{6513}{6534}]{PS} therefore cost \(o(\ell)\)
before division.

For the lower estimate put \(g=A\sqrt{\log k}\), \(z'=z+2g\).
Choose powers maximizing at \(z'\), with coefficient \(C\) of
exponent \(J\) and sector \(\nu\). Define
\[
 D_v=\mathcal H_z(C)-P_v(C)+
 \theta\left(\ell b_v+\sum_i h_{i,v}(J_i+\ell m_i)
                         +\frac{\iota_v\ell}{2}\log d_*\right)\ge0.
\]
In the bridge of \cite[lines \psl{4211}{4229}]{PS} designate the
wire legs at the cloud and the matching indices at the hub, of
dimension \(d^\ell\) on each side. After translating by \(g\) only
the flags and the hub block indices have to be moved to obtain
the placement at \(z'\). Their total log dimension is \(O(\ell)\).
Thus the movement deficit per copy is at most
\(E_z-E_{z'}+O(g)+o_\ell(1)\) by comparison at the two hubs.
Use the same \(\theta\) at every place in the bridge. The dimension
term cancels the archimedean Frobenius correction up to
\(\theta\log q/2\) per copy. The denominator term per copy is
\(O(\theta^2\log d/g)=O(g)\). Applying \eqref{rc-data} also
outside \(\Sigma=\{\infty,2,p\}\) gives
\begin{equation}\label{bridgedirect}
 \frac{\sum_{v\mid\Sigma} n_v\mathbf E D_v}{\ell R_*}
 \ll \frac{E_z-E_{z'}}{R_*}+A/k+A\omega
                      +o_\ell(1)+o_{B_{\rm cl}}(1).
\end{equation}
All weights here precede conditioning.

For a finite place, project at one flag onto counts \(\nu\) and
interpolate on the root torus. The strict slope margin permits
truncation to degree \(\ell^2\) in each root coordinate after
clearing monomial poles. The inverse Vandermonde matrices on a
grid of units with distinct residues have integral entries. The
generic phase attains the supremum, simultaneously for all the
expressions, by \cite[lines \psl{6653}{6762}]{PS}. Hence at
retained places
\[
 0\le L_{z,v}-V_z
 \le E_z-E_{z'}+D_v/\ell+
            O(R_*(\eta_v+e^{-k}))+o_\ell(1).
\]
Take the lower limit along the chosen powers and then send \(z\)
to infinity. Fatou's lemma for the nonnegative gaps gives
\eqref{rc-mean}, using the pointwise upper bound to control the
positive part. Measurability follows by taking countable dense
suprema at finite hubs as in \cite[lines \psl{6791}{6828}]{PS}.

At infinity form the product of the \(d_{\rm rot}=\prod_i e_i\)
rotations in the root variables. For this product use separate
column counts in each factor and one joint exponent. The balanced
pivot multiplicity is raised to the \(d_{\rm rot}\)-th power, pole
orders and log dimensions are multiplied by \(d_{\rm rot}\), and
the convolution bound uses the original offset per factor. Thus
all the preceding bounds for the product hold per factor, with
constants independent of \(d_{\rm rot}\). Write \(E^{\rm rot}\)
for its target. In the auxiliary finite calculation with \(A=1\)
every rotation has the same supremum at the generic phase. The
product upper bound and the single-factor finite estimate give
\[
 E^{\rm rot}/d_{\rm rot}\ge
 E-O(R_*(k^{-1}+\omega))-o_{B_{\rm cl}}(R_*).
\]
This prevents cancellation in forming the product from affecting
the required lower estimate.

The mean \(W_z\) over these rotations descends to the base torus.
Interpolation on the root cover at depths \(S_i+1\) and
\eqref{bridgedirect} for the product give the same bound for the
gap between its upper estimate per factor and \(\sup W_z\) there.
The radial change costs \(O(R_*\sum_i S_i^{-1})\) by the cutoff.
The function \(W_z+\lambda\sum_i m_i\log|Z_i|\) is separately
subharmonic across the coordinate axes after clearing poles.
The Poisson kernels from depths \(S_i+1\) to \(S_i\) on the base
are bounded below by \((e-1)/(e+1)\). The correction costs
\(\lambda\sum_i m_i=O(R_*\sum_i S_i^{-1})\). The number of
variables is bounded and \(\sum_i S_i^{-1}\le\omega\).
Consequently the integrated gap on the outer torus has the
required bound after the same two applications of Fatou's lemma
\cite[lines \psl{6931}{7006}]{PS}. The mean of \(W_z\) there is
the mean on the full root torus. Using the preceding lower bound
on \(E^{\rm rot}/d_{\rm rot}\) and twice the single-factor positive
part proves the absolute error estimate.
\end{proof}

\begin{cor}[The three prescribed rows]\label{rc-three}
Take the synchronized presentations of Section~\ref{rows}, with
the coefficient bounds, common polar divisors \eqref{pole} and
identification of the cleared germs at \eqref{gauss} stated there.
Assume these data for the same unscored matrices before sampling,
including the matched coefficient bounds for the constituent gates
and their inverses. At each fixed precision the arithmetic estimates
in part \textup{(i)} of Proposition~\ref{joint} follow. The claim
includes all retained exponents of Section~\ref{filters} and
\(k^{-7}\le\eta\le1\) in the mode bound. It requires no realization of a
geometric state.
\end{cor}

\begin{proof}
Fix the temperature interval, times and number of auxiliary
placements. There are boundedly many label factors of fixed rank
with \(O(\log k)\) digits per repeated copy. The remaining origin
factors, including the sheet index and the mode registers, have
total log dimension \(O_k(1)+O(\log(2+n_*B_{\rm cl}))\) at fixed
format. Thus \(\lambda^2\log d=O(\log k)+o_{B_{\rm cl}}(1)\).
The common product construction of
\cite[lines \psl{7025}{7089}]{PS} preserves this bound and gives
the required bounded list of temperatures of size \(O(k)\).

For the coefficient calculation use the rescaled variables of
Section~\ref{rows}. The monomial replacement \(s=q_0^{b_0}s'\)
with \(q_0=y-\alpha\) adds \(b_0 i_s\) to the base exponent and
subtracts \(b_0 S_\alpha\) from the depth of \(s\). The same
rule holds for each rescaled \(w\). This is a bijection of the
exponent tuples on a common refinement preserving the full radial
term and the target. The transformed depths are comparable to the
original ones since \(a<\beta<\gamma<1\). In these variables
\(m_i\le C D+C_k\), with no poles in \(u,r_*\). Thus
\[
 \frac{\lambda S\cdot m}{R_*}
          \ll \frac{\lambda D}{\sqrt{\log k}}+o_{B_{\rm cl}}(1)
          \ll 1+o_{B_{\rm cl}}(1).
\]
Put \(L_k=1+\log k\). The coefficient estimates of
Section~\ref{rows} for the expansions in \(t\) and \(x\) give
\[
\begin{aligned}
 \sum_v n_v b_v &\ll C_k+(D+D_*)L_k,\\
 \sum_v n_v h_{i,v} &\ll
 \begin{cases}
  L_k & i=t,s',w',r_*,\\
  L_k+N/M & i=x,\\
  (1+M)L_k & i=u .
 \end{cases}
\end{aligned}
\]
Here \(C_k\) is independent of the replica and cloud indices.
To combine bounds in a product add the pole vectors and take the
maximum of the slopes in each direction on the shifted
nonnegative exponents. In particular the extra \(x\)-slope of the
scalar polynomial need only be charged to its own nonnegative
degree. In a sum increase to a common pole vector. A bounded
number of scalar pivot operations and the convolution corrections
of \eqref{rc-data} preserve these estimates. This bookkeeping
applies to a fixed finite format regardless of the size of its
identity blocks.

Since \(\lambda D/R_*\ll k^{-1}\) and
\(\lambda D_*/R_*\ll k^{-9}\), the two applications of
\eqref{rc-mean} use the bounds
\begin{align*}
 k^{-1}+\omega^0 &\ll
       (k^{-1}+k^{-a}+k^{\mu-\gamma})L_k^2,\\
 k^{a-1}+k^a\omega^p &\ll
       (k^{a-1}+k^{a-\beta}+k^{a-\gamma}
         +k^{1-\mu-\beta}+k^{a+\mu-\gamma})L_k^2
          +(\log k)^{-2}.
\end{align*}
Terms tending to zero in the cloud limit are suppressed here.
Indeed \(k^a(N/M)/k^\beta\ll k^{1-\mu-\beta}L_k\) and
\(k^aL_k/S_{r_*}\ll(\log k)^{-2}\). These bounds tend to zero
uniformly on the stated box. The estimates also cover the
auxiliary finite calculation and the right complex end with gain
one. The left negative rows use \eqref{unmark} to replace their
targets by the right ones. For the left positive row
\eqref{upper} is pointwise on the common right evaluation. Its
proof applies the coefficient inequality to the cleared algebraic
Taylor coefficients, before summing at \(p+x\). No assertion that
\(p+x\) is a generic left argument is needed. For norm bounds at
this evaluation the unmarked gates and inverses are already in
the right matched tests. The extra mark acts on the evaluated
labels by a permutation. The sheet changes of basis have cost
\(o_{B_{\rm cl}}(1)\) at fixed \(k,n_*\) as in
Section~\ref{rows}.

For clarity, the angular law in this application is Haar measure
on a common refinement of the root circles. Choose independent
coordinates for the different variables and reuse each coordinate
in every test involving that variable. In the rescaled coordinates
one has, for example,
\((w')^{1/e}=w^{1/e}(q_0^{1/e})^{-b_0}\).
Conditionally on the root of \(q_0\) this is a rotation, so every
test has the required product marginal even though the two tests
are dependent. Passing to coarser meshes preserves Haar measure.
At the finite place choose the generic units \emph{in the rescaled right chart} and undo the substitutions to evaluate the original matrices. Use one common exponent \(b_0\) for all the rows, including on any unused variables. In particular the torus interpolation is applied before undoing the substitutions. After undoing them the marked left bound is pointwise.

Here generic units have the meaning of \cite[lines \psl{6653}{6661}, \psl{6742}{6762}]{PS}. On the common root mesh use a sequence of units with pairwise distinct residues per coordinate and a fixed order of iterated free ultralimits. At each cloud index, take bounded families modulo families whose norm tends to zero, before taking the hub limit. The functional passes to this field by the sum inequality and continuity in fixed format. The same phases on coarser covers follow by partitioning the lists into finitely many sets with distinct residues after powering. The marked section is evaluated pointwise along these lists. Its subgroup identities, the common matrix operations and the upper bound pass to that same limit. The argument requires no individual tuple in \(\C_p\) attaining all the suprema. For all comparisons use one fixed orientation
at infinity and allow every extension of the embeddings of the
fixed data field. Restricting \eqref{rc-mean} to either such
cylinder multiplies the bound by at most its reciprocal mass.
Conditioning on an arbitrary single root determination in a
growing cover would require another estimate.

Finally we check that the bounded row format can be chosen before
the random data. For a leaf \(VG_{\rm b}\) on the common product
compare along \(G_{\rm b},O,VO,VG_{\rm b}\). For a wire of
raw temperature \(t'=O(k)\) and dimension \(d_i\) the limiting variance
against the origin after division by \(R_*\) is
\(\lim_{B_{\rm cl}}\lambda^2\log(d_i)(t')^2/R_*^2=O(1)\).
Its law is Gaussian on the template events of
\cite[lines \psl{4742}{4775}]{PS}. Change one wire at a time.
The middle link has bounded relative coordinates divided by
\(R_*\) by the two norm estimates for \(V,V^{-1}\). For a chain
of \(r\) links the increment at \(s\ge0\) is at most the sum of
the link increments at \(s/r\). Integrate from \(s=M_0\) to
infinity in signal units and reverse the chain. This proves
uniformly vanishing second moments of the excess beyond \(M_0\)
in both directions. The template events can be imposed in
growing prefixes at each fixed replica level.

Thus one fixed clipping interval
\([G_{\rm b}[-M_0R_*],G_{\rm b}[M_0R_*]]\) suffices at the chosen
accuracy for every exponent and amplitude. On this interval the
join of \(X[ux]\wedge Y[-(1-u)x]\) over a mesh in
\([-2M_0R_*,2M_0R_*]\) approximates the segment at fraction \(u\)
with error at most the mesh spacing, uniformly in \(0\le u\le1\).
Reclipping is nonexpansive
\cite[lines \psl{7130}{7153}]{PS}. For the bounded number of
operations we can therefore fix a finite mesh in signal units
and a bounded number of columns with scores \(O(R_*)\) at each
fixed normalized threshold. The gates applied after clipping
preserve distances. For the final tails link each clipped operand
to its own image of \(G_{\rm b}\), then use the chains through
the origin and the images of the origin in both orders. This
proves uniform quadratic tails also after the terminal gates.

The exceptional masses and all normalized mean errors have thus
been bounded for each fixed list with constants independent of
the replica number after the cloud limit. Taking
\(\sup_j\limsup_{B_{\rm cl}\to\infty}\) at \(n_*=2^j\) preserves
the bounds. The argument allows increasing lists by diagonal
selection. It does not require a bound uniform in the accuracy
as that accuracy tends to zero.
\end{proof}

\subsection{Simultaneous parameters}
\begin{prop}[A sufficient uniformity statement]\label{joint}
Fix a band, the geometric data and a positive tolerance for \eqref{threeineq}. Use one prescribed family of expressions as in Sections~\ref{prepared}--\ref{rows}, and suppose the following statements hold for this family.
\begin{enumerate}[label=\textup{(\roman*)}]
\item For every finite list of its row tests, the matched estimates above hold in mean with excluded mass included, with the order of limits \(\sup_j\limsup_{B_{\rm cl}\to\infty}\) at replica number \(2^j\). The designated upper bound holds pointwise for the same algebraic germs. The common normalized log norm bounds for the terms and inverses and the uniform quadratic tails of the finite approximations hold on the matched good sets.
\item For every admissible complex background with the common grid constructed as in \cite[Theorem G.9]{AC} and the retained angles, the fixed seed and logarithm estimates hold on each sheet with the following quantifiers. The amplitude can be chosen to decrease sufficiently slowly after the background is known. For each such choice and each \(k\), the finitely many required distances and energies can be realized to the stated tolerances at every sufficiently large dyadic level. The errors after realization and calibration are uniform in the sheets in the limit over \(k\).
\end{enumerate}
Then the three comparisons \eqref{threeineq} hold with the required common point. In (i) the arithmetic expressions must be prescribed without using the representatives of the geometric states in (ii).
\end{prop}

\begin{proof}
At fixed precision prescribe the finite list of templates, linear equations, pivot choices and arithmetic operations. Include both orders of \eqref{switch}, the three references, a dense countable set of normalized thresholds and all retained combinations of rational exponents and dyadic amplitudes. The mesh, the clipping width and the number of auxiliary placements may depend on precision, but the row format for each fixed trial must be uniformly bounded. With translated baseline \(J_0'\), the subgroup references have tops \(J_0',J_0'+T_0b,J_0'+2T_0b\), using only the first and last for a single reading. The separate external seed template \(E_{\rm ext}\) retains the split step \(J_0',J_0'+T_0\) on negative and nonnegative digits, and its \(Z_*\)-fold extension for the calibration, independent of \(b\). Carry the same external factors in all three trials.

Use the construction of \cite[lines \psl{4276}{4338}]{PS} with one deterministic geometric functional on the algebraic tensors. Take the product of the two place marginals before restricting either embedding. This preserves the bound with each place charged only its own inverse cylinder mass. Fix the same complex embedding for both complex ends, restricting only its value on a fixed number field containing \(\mathrm i\). Fix a single embedding of this field into \(\C_p\) inducing the specified place. The masses of the corresponding cylinders are \(2/[K':\Q]\) at the chosen complex orientation and \(1/[K':\Q]\) at the finite place, where \(K'\) is this fixed field. All higher extensions are allowed. Conditioning the nonnegative deficit after \eqref{bridgedirect} costs at most these constant inverse masses. A bridge inequality applied directly to the conditional distributions would be unjustified.

Use independent angles for \(t,x\) at infinity and the same ordinary and cusp angles in the trials sharing them. Changes \(s=q^{b_0}s'\) and \(w=q^{b_0}w'\) preserve Haar marginals by conditional rotation. At the finite place round the original depths in the right chart jointly with relative accuracy \(e^{-2k^2}\) before choosing common generic units. Compute all rescaled depths by subtraction from the rounded depths. Since these differences have size comparable to the larger depth, the errors are within \(e^{-k^2}\) in relative units. Use powers of the same chosen roots at every coarser level. Matched suprema can be taken on a countable dense set before passing to the hub limit. Use the designated upper bound for all allowed phases after making this selection. In particular \(p+x\) need not be a generic phase for the left expansion.

Use the same pre-normalized sample for every dyadic replica level \(n_*=2^j\), scaling the functional, placements and its parameter as in \cite{PS}. The required failure bound is for \(\sup_j\limsup_{B_{\rm cl}\to\infty}\), in this order. If the preceding estimates hold, Markov's inequality for any finite list with any fixed tolerance gives such a bound tending to zero. Grow the initial lists and decrease the tolerance sufficiently slowly to give success of lower limiting probability at least \(1/2\) at every fixed level. At fixed \(k\) first take an ordinary subsequence realizing the countably many required limiting probabilities of the original cloud ultrafilter, by successive finite intersections. This includes the template events of \cite[lines \acl{3962}{3984}]{AC}. Include in every success bit a sufficiently slowly growing prefix of those conditions for the common pre-normalized sample, for every retained choice at that \(k\). The bounds persist by diagonal selection \cite[lines \psl{7550}{7595}]{PS}.

The fixed-angle selection lemma of \cite[lines \psl{7320}{7371}]{PS} now gives all angles fixed, a common subsequence of cloud indices and unboundedly many successful replica levels. Indeed take weak-star limits of the conditional probabilities of the countably many cylinders of success bits given the angles. Off a null set every positive conditional cylinder can be realized at arbitrarily large indices, by testing convergence on the set of eventual impossibility. The probability of successes arbitrarily far out is at least \(1/2\) by the decreasing intersection of the tail unions, since each union contains an event of probability at least \(1/2\). A string in the support with this property gives the desired sequence by realizing its successive prefixes. At fixed \(k\) stabilize both embeddings on the finite data field. Use one free cloud ultrafilter containing this subsequence for all replica levels. Take the common outer ultralimit in \(k\) for the grid data. Once the grid is known, approximate its continuity cuts using the retained rational lists. Then choose the slowly decreasing amplitude and a successful replica level exceeding all geometric thresholds.

\smallskip\noindent\emph{Realization and passage to distances.}
At the chosen angles and at each fixed \(k\), the geometric list includes all sheets, the holes of each individual bridge and shuttle with their lifts, the checkpoint permutations, the external readings and the finite calculations of the prescribed residues. Include also the distinct scalar endpoints, their energy and signed-swap tests, the three ideal references and the distances for changing the label coordinates. Realize this list as a single finite diagram. No mode operator occurs in the list. By the realization procedure in \cite[lines \acl{14926}{15003}]{AC}, shared factors use a common representative and the tolerance is available at every sufficiently high replica level. Doubling occurs in the completed centred spaces and finite representatives are chosen afresh at the selected level. Passive registers can be chosen disjoint for different tensor factors with unused reference states appended elsewhere. They need not split off from an intermediate state. The actual operators are constructed only at this level. For the seed product one uses the pointwise estimate \eqref{prepare}, and for the separate logarithmic steps one uses \eqref{jet}. The original angular parameter \(s\) is a single evaluation, so no estimate uniform over a subsequent Fourier array is needed.

Apply \eqref{switch} in both orders. For the marked left trial only its positive term uses the designated upper bound. The two subtracted terms have a matched return by \eqref{unmark}. The two right trials use matched comparisons throughout. Thus both orientations of the increment are controlled directly. This avoids using a small error in the means to deduce an estimate of second moments.

For each fixed finite approximation the scaled increments are Lipschitz in the normalized threshold. Their quadratic tails are controlled by the chains through the common line product, the origin and its images under the gates, as in \cite[lines \psl{7112}{7161}]{PS}. The clipped parts have bounded relative coordinates, the line products have Gaussian tails and the gate displacements at the origin have bounded scaled log norms. Use the two chains in opposite orders, including the terminal gates only after clipping. Thus the limiting comparison extends to the integral
\[
 d(X,Y)^2=\frac4{T_0^2}\int_0^\infty
              \left(\widehat F_{XY}(s)+\widehat F_{YX}(s)\right)\,ds ,
       \qquad \widehat F(s)=F(R_*s)/R_* .
\]
Remove the approximation errors only after integration. In particular restore each exact reference while keeping the same finite-place point. The three clipped templates themselves need not retain their midpoint. For \(D_b=(1+2b)\sqrt L\) the true complex distances are bounded by \(D_b\). A one-sided error \(\epsilon\le1\) in distance costs at most \((2D_b+1)\epsilon\) in the squared comparison, with the lower estimate following from \((d-\epsilon)_+^2\ge d^2-2d\epsilon\). Thus the tolerance in \eqref{threeineq} can be positive and fixed at the outset. Common weights on the sheets are sufficient for Proposition~\ref{three}.
\end{proof}

\subsection{Uniform geometric estimates on the two charts}

\begin{prop}\label{energyuniform}
Use the seed presentations of Section~\ref{prepared}, taking the fixed
geometric presentation also for the Tate line, and any of the regular
equivariant frames of Section~\ref{frame}. Use the grid construction
of \cite[Theorem G.9]{AC} on the chosen admissible thermal data.
Then the geometric assertion \textup{(ii)} of Proposition~\ref{joint}
holds. The two complex charts can use one grid and one amplitude.
\end{prop}

\begin{proof}
Write \(r_k=\log k\). Use distances \(\sqrt2\,d_{\rm raw}/(T_0R_*)\),
so the width \(T_0\) counts as one. An energy in the units of
\cite[\S D2]{AC} has to be multiplied by \(k^2/2\) to give raw
energy \cite[lines \mpl{6636}{6658}]{MP}. In particular the scale
for raw squared distances here is \(T_0^2R_*^2/2\).
All small errors below are in the outer limit, after the cloud limit
at fixed \(k,n_*\), with the grid and continuity cuts understood in
the limiting sense of Section~\ref{defect}. A fixed error budget for
finite expressions will be displayed separately.

\smallskip\noindent\emph{Which families and markings are used.}
By Section~\ref{unitgeometry}, following \cite[lines \mpl{3495}{3503}]{MP},
the moving sections and relative Kummer systems of
\cite[lines \mpl{4258}{4283}, \mpl{4494}{4516}]{MP} have
presentations of the kind in \cite[lines \ezl{1731}{1754}]{EZ},
with constant unit coefficients. Apply Lemma~\ref{fixed-geometry} to the separate families before
forming the tensor products. Choose the central section of the
moving family in its good open over the geometric function field
and spread it over the fixed auxiliary curve. A closed point in
that open requires at most a fixed finite extension. Choose the
Kummer centre in its good open, using the infinitely many roots of
unity of order prime to \(2p\). In forming a tensor product the
projective changes fixing \(0,1\) must separate the other punctures
at the generic centre. Each coincidence to be avoided excludes
only finitely many choices in this one-dimensional group. This also
works for repeated factors. Shrink the fixed curve to preserve these
conditions. The change of tangent scales preserves the presenting
chains and acts trivially on their quotients. For \(\Q(1)\) use the
annihilator chain of \cite[lines \ezl{4778}{4784}]{EZ}, with its
arithmetic pairing. Thus the only cusp estimate needed for this line
is pointwise.

At either end put \(D_y=2+|\log|y-y_0||\), \(y_0=0,p\), respectively.
It is \(O(1+k^\beta)\). On the fixed curve, on every local branch,
each required nonzero central function and its reciprocal have modulus
at most \(e^{O(D_y)}\), by their finite orders. In the independent
parameters the inverse function and regularity estimates of
\cite[lines \ezl{5498}{5521}]{EZ} give polydiscs of radius
\(e^{-C D_y}\) on which these bounds persist, including the
inverses of the differences of distinct marked punctures and of
their differences from the checkpoint. For the source, \eqref{factcoef}
and its binomial consequence bound the increments on the entire
radial path by \(e^{-k^\gamma+O(D_y)}\), independently of \(J\).
For the ordinary target the centre is fixed and the increments are
\(O(|u|+|r_*|)\). Here the independent coordinate in a Kummer
family is its argument near the good root of unity, so there is no
inverse power of its displacement from that root in the depth bound.
All these parameters have depth \(o(k)\) in the fixed charts.
The rescaled circles use depths \(S_s-b_0 S_\alpha,S_w-b_0 S_\alpha\),
so in the original coordinates \(|w|=e^{-C_0 k}\) exactly.
Paths inside the polydiscs have the same lifts as the straight paths
between their endpoints. The latter lie in a fixed semialgebraic
family, so only finitely many changes to sector markings occur, as
in \cite[lines \ezl{6069}{6075}]{EZ}.

Consequently the bridge comparison and extraction at a moving cusp
\cite[lines \ezl{5606}{5628}, \ezl{8206}{8251}]{EZ} apply with a
single enlarged band and sufficiently large fixed \(C_0\), chosen
before the background. These results concern the original fixed
families evaluated at the specified parameters. In the sector
marking the flag error is \(e^{-c C_0 k}\) with \(c>0\) independent
of \(C_0\). Grading removes the nilpotent exponential on the
quotient. Further turns preserve the chain and act trivially there.
Use the sector bounds \cite[lines \ezl{5886}{5906}]{EZ} and the
stability and gauge rules \cite[lines \ezl{7752}{7809}]{EZ} on
the inputs. In particular the truncation error in
Section~\ref{arcprice} beats the exponential stability bound,
and the displacement of the two dormant flags there is at most
\(e^{-k^\gamma/2}\) for large \(k\). One can therefore perform the
subsequent flag calculations with the ideal inputs. This order
avoids any need to preserve the rank of a singular intersection
under truncation.

Use the same Betti-to-arithmetic identification at each occurrence
of a common wire. A sheet specifies a lift of the fixed geometric
centre and finite-level bases. The latter act by permutations on
labels, including the two real copies. For the central maps this is
simultaneous change of coordinates, since their arithmetic
realizations intertwine the chains and the quotients. In particular
one uses the germ of \(p^{-u_*}r_0\) on the left, and on the right
only \(D_A\) and the restriction in \eqref{quotient} for the two
marked readings there. These are the tangential data of
Section~\ref{near}. A change of sector by base inertia fixes the
left quotient map and preserves the right subgroup and restricted
map, by the specialization maps at the respective ends. No bound on
a real lift of a finite-level basis change is used. All geometric
norm estimates are made before these permutations.

\smallskip\noindent\emph{Energy at the seed vertices.}
Use the actual Hodge-orthonormal field on every bridge and shuttle,
restricted to the band. By \cite[Theorem G.12, lines
\acl{13471}{13492}]{AC} its hyperbolic Lipschitz constant is
\(e^{O(k)}\) and its energy in base units is bounded by
\(\epsilon_k r_k/k\) times hyperbolic area, with \(\epsilon_k=o(1)\)
uniform for the fixed grid and rank bound. Each individual line
has bounded area by its bounded number of punctures. The degree of
the polynomial defining a parameter value does not enter this
number. Use \(z_{\rm old}=w+(1-w)z\) on each moving line. The
endpoints \(0,1\) in \(z\) are separated from every puncture
by \(e^{-O(k)}\). The same bound holds on the fixed short steps.
Take disjoint holes of radius \(e^{-C_3 k}\) in the normalized
coordinate, with \(C_3\) sufficiently large. The disk cutoff of
\cite[Lemma H.9, lines \acl{14874}{14889}]{AC} adds at most
\(O(e^{C_4 k-2C_3 k})\) in raw units. Indeed on the enlarged
holes a disk of radius \(e^{-O(k)}\) still lies in the punctured
line, bounding its hyperbolic density independently of \(C_3\).
At fixed \(k\) the cutoff farther out in the cusps has arbitrarily
small cost.

Pull each field to a connected component of the normalized
product of the finite covers for that step. Integration upstairs
multiplies the individual cost by the corresponding degree,
including for branching off the holes. Divide by the degree to
the common line. Product additivity, zero energy of stationary
factors and contraction under recentering now give a common raw
bound
\[
             J_{\rm seed}\le \varepsilon_k' k r_k,\qquad \varepsilon_k'=o(1).
\]
This is the degree normalization of \cite[\S\S C6,D1,H2]{AC}.
Even colliding punctures of different factors require no further
area bound. The number of factors is fixed at the chosen accuracy.
A change of a prescribed lift to another component is accommodated
by applying the deck permutation to both the endpoint data and the
frame values. At a checkpoint a marked vector is an integral Hodge
map from the unit, of bounded norm in the fixed Hodge metric.
Its shear and inverse preserve the two flags and have bounded norms,
so their displacements with the unit marker are \(o(1)\) by the
maps rule. After recentering one can replace the external marker by
the split external template up to \(o(1)\) by the marker and
one-carry comparisons \cite[lines \ezl{9698}{9726}]{EZ}.
The spanning translates are used only to analyze a loop. The
permutations actually used at its vertices are those of the marked
vectors in the prescribed bases.

\smallskip\noindent\emph{The scalar vertices.}
For a Tate line of index \(j\) let \(d(m)\) be an integer with
\(2^{d(m)}\asymp k^{-m}\). To obtain marker \(m\) take the natural
residue on the band shifted by \(d(m)-d(j)\) digits, then identify
the equal-width bands \cite[lines \psl{8412}{8420}]{PS}. This gives
the two markers \(E_0,-200\) with \(j=0,-1\), respectively.
The natural generator on the Tate quotient changes by \(\chi\)
when the chosen primitive root changes to its \(\chi\)-th power.
Use its dual permutation \(S_\chi\) on labels. Since
\[
  S_\chi P_{\rm mon}S_\chi^{-1}=P_{\rm mon}^{\chi},\qquad
  S_\chi\Pi_{\chi j}S_\chi^{-1}=\Pi_j ,
\]
the embedded projectors in \eqref{jet} give exactly the geometric
gate in these coordinates. The fractional powers of the units in
\eqref{kumpoly} use the root equal to one at \(u=0\).
In particular the cyclotomic identification also applies at the
initial endpoint. There is no invariance assumption on a state
under multiplication by an arbitrary dyadic unit.

Each terminal coordinate moves on its own punctured line with
coordinate \(z\). The frame on the underlying vector space is
\(g=1+\sum_i L_i N_i\), where \(L_i\) are signed logarithms divided
by \(2\pi\mathrm i\), and the integral \(N_i\) map inputs to
outputs with \(N_iN_j=0\) for every pair. Thus \(g^{-1}dg=N_i\,dL_i\)
on the moving line. By \eqref{kumpoly} the endpoints lie near one,
with bounded determinations of their logarithms. Insert the
intermediate point \(-1\) with the same determination on the two
legs if necessary. In both directions the jets telescope exactly.
For endpoint disks of radius \(e^{-k^4}\) the separation required
in \cite[lines \psl{8949}{8957}]{PS} holds on both legs.

For clarity, the local density bound used here is the adjacent
holomorphic lowering estimate of \cite[lines \psl{8967}{9048}]{PS}.
In the lower recursion of \cite[lines \acl{13244}{13270}]{AC}
start from the same weight-one path and use the normalized
comparator, as in \cite[lines \psl{8995}{9012}]{PS}.
The normalizations are fixed dilations and give the same limiting
assignments. In the notation
of that estimate the parallel comparison gives \(H=O(1)\) and
the lifted reverse shear gives \(Y=O(1)\), hence \(X\le 2H+2Y\).
For the two orientations use the higher comparator of
\cite[lines \psl{9050}{9097}]{PS}. With \(D\) here denoting the
diagonal of the marker multipliers, the nonzero entry of
\(D^{-1}g^{-1}dgD\) has size \(O(k^{-200-E_0})|d\log z|\).
Multiply the column of index \(j\) by
\((1+(|\log|z||-k^3)_+/k^{50})^{-j}\). The squared logarithmic
gradient integrates to \(O(k^{-50})\) on the cylinder, and the
squared damping factor on the lowering term integrates to
\(O(k^3+k^{50})\). The resulting base energy is
\[
           O\big(k^{-50}+k^{-400-2E_0}(k^3+k^{50})\big).
\]
The cutoff is one on the doubled endpoint disks. Their collapse,
restriction to the band and the cusp cutoff of
\cite[lines \psl{9168}{9195}]{PS} give \(J_{\rm log}=O(k^{-20}R_*^2)\)
in raw units after recentering. At shared endpoints use the
values of this field itself, whose moving matrix and inverse are
bounded. Other representatives of the same flag are compared
separately in distance.

\smallskip\noindent\emph{Realization before the operators.}
Choose a positive dyadic \(\eta\to0\) with \(\varepsilon_k'/\eta\to0\).
For example round \((\varepsilon_k'+1/k)^{1/2}\) upwards to a dyadic power.
If the retained initial list of amplitudes ends at \(2^{-h_k}\),
take the maximum with \(2^{-h_k}\), where \(h_k\to\infty\).
Any slower vanishing choice works. At fixed \(k\) and the selected
angles form one finite diagram containing both charts, all sheets,
the vertices and all lifts of the holes on each cover, the
permutations, products, geodesic calculations of residues, changes
of representatives and reference distances. Include the following
additional tests for every capped main seed product and scalar
endpoint \(x\). Put \(x\) alongside \(m\) copies of the bottom
anchor \(c_-\) of the enlarged recentering interval. Include the
signed exchanges with each copy, the two cap tests with the bottom
and top \(c_-,c_+\), and the successive geodesic mean of the
exchanged points compared with the all-bottom product.
One may use \(m=k\) rounded up, since these are auxiliary tests
on representatives only.

Apply \cite[\S H4c, lines \acl{14926}{15003}]{AC}. Finitely many
values at the lifts determine each energy continuously for the
fixed cover. Choose the ray approximation, then disjoint finite
spectators for different product factors, appending unused reference
states elsewhere. A shared factor uses one representative. Doubling
in the completed centred spaces preserves these tests with replica
normalization. Make the final finite approximations afresh at the
chosen level. Thus at every sufficiently large dyadic \(n_*\)
we may require errors at most \(1/k\) in normalized distances,
\(\eta r_k\) in raw seed energies and \(k^{-20}R_*^2\) in raw
scalar energies, or any smaller positive tolerances. The threshold
may depend on all the lifts and on \(\eta\). No operator on Taylor
modes is included in this finite diagram.

Here is the tail consequence of the extra tests. Write \(I_h\)
for the integral from \(h\) to infinity of the two normalized
increments of Proposition~\ref{joint}, so \(4I_0=T_0^2d^2\).
For a chain of \(l\) links the triangle inequality for increments
gives \(I_h\le l\sum I_{h/l}\) over the links. More explicitly put \(v=x\otimes c_-^{\otimes m}\) and let \(v_i\) exchange the first and the \(i\)-th auxiliary coordinates by \((z,w)\mapsto(-w,z)\). Before recentering \(d(v,v_i)=\sqrt2\,d(x,c_-)\). Recentering retains these comparisons with the permutation acting only on active coordinates \cite[Lemma H.2]{AC}. A signed exchange is three shears. The lower cap tests one direction and replacing
the bottom by the top tests the other. Thus each exchange is
controlled through a bounded number of links of vanishing distance
or of anchor comparisons up to isometry. Cancel the common factors from each anchor link first, including \(x\) with its spectators. Only a fixed number of factors remains, so \cite[Lemma H.3]{AC} gives uniformly vanishing tails independently of \(m\). Convexity of \(I_h\) along geodesics follows by applying subharmonicity of the increments to a geodesic with harmonic parameter \cite[lines \acl{4531}{4545}]{AC}. This convexity gives the same control against the successive
mean without a factor \(m\). By product geometry that mean has
distance \(d(x,c_-)/\sqrt m+o(1)\) from the all-bottom point.
The numerator is bounded by the cap tests and the anchor distance.
Apply the chain inequality once more and cancel common anchors.
This proves uniform decay of \(I_h(x,c_-)\) in the realized
diagrams, as in \cite[lines \psl{9397}{9464}]{PS}. The same holds
after adjoining the explicit external reading, by the product
comparison and \cite[Lemma H.3]{AC}.

\smallskip\noindent\emph{The realized gates.}
Now take \(\lambda D\asymp\eta\sqrt{r_k}\) and
\(\lambda D_*\asymp R_*k^{-9}\).
At fixed \(k\) the regular frames and inverses are bounded on the
enlarged endpoint disks by a constant independent of \(n_*,B_{\rm cl}\),
since the group elements act by norm-one permutations on whole
strings. The same assertion for the scalar frame follows from
its orthogonal character projectors on the root cover. In either
case, with input centre \(a_1\) and mode count \(D'\), the section
\[
       (z-a_1)^{-D'} F[F^{-1}V]_{a_1,D'}
\]
has the prescribed principal part in affine powers. All other
poles are bounded by the fixed divisor of \(F\), since the
polynomial divided by \((z-a_1)^{D'}\) vanishes at infinity.
This divisor misses the enlarged holes. Unit-circle conversions,
translation, and multiplication or division by \((z-a_1)^{D'}\)
at the other centre cost \(O(H D')\) in positive log norm, with
\(H=k\) for seed steps and \(H=k^4\) for scalar steps. Indeed the
absolute log radii and the log costs of endpoint differences are
\(O(H)\), and the binomial and negative-binomial entries through
degree \(O(D')\) are \(e^{O(D')}\). The relative scalar coordinates
add bounded log costs per degree. Cauchy's estimate adds
\(O_k(1)+O(\log(2+D'))\) for the frame on doubled disks.
The ratio of output and input lengths is \(1\) or the fixed
short-step multiplier \(C_1\). At fixed \(k,n_*\) both scaled
lengths lie in a compact subinterval of \((0,\infty)\).

These are the hypotheses of \cite[Theorem C.29, lines
\acl{7229}{7255}]{AC}. In that theorem the unscaled cloud
parameter is \(\sqrt{n_*}\lambda\), the total energy per covering
degree is \(n_*J_{\rm raw}\), and the conversion of the leak to
raw units divides by \(\sqrt{n_*}\). Dividing by the input mode
count, the register dimension and \(R_*\), then including the
scalar mode operations by \cite[Lemma C.28]{AC}, yields
\[
 O\left(\frac{J_{\rm raw}}{\lambda D'R_*}
                     +\frac{\lambda H D'}{R_*}\right)
 =
 \begin{cases}
 O(\varepsilon_k'/\eta+1/k+\eta),&D'=D,\\
 O(k^{-11}+k^{-5}),&D'=D_* .
 \end{cases}
\]
All fixed-level frame offsets vanish in the cloud limit.
The same norm calculation bounds the scaled positive log norms
of the gates and inverses by \(O(\eta)\) and \(O(k^{-5})\),
respectively. For \(U\) use subadditivity through the bounded
number of elementary blocks at the checkpoint and the two bridge
steps. The vertex permutations have vanishing leak by their
distance tests. The reverse gap equals the forward gap because
\(\det U=1\). For the scalar transport apply the estimate to its
exact inverse for the other gap. Its determinant mean after
scaling is \(O(k^{-5})\) by the two norm bounds.

For each gate \(T\) with source and target \(X_1,X_2\), use the
chain \(TX_1,To,o,X_2\), where \(o\) is the recentered bottom
with the common passive states. The outer links have the tail
bounds proved above and the middle one has vanishing distance
by the norm bounds. On any bounded interval of thresholds the
two increments for \(TX_1,X_2\) are bounded by their gaps at
zero. Consequently \(d(TX_1,X_2)=o(1)\), including
\(d(UP,P)=o(1)\) for \(P=P_{\rm true}\).

\smallskip\noindent\emph{Recovery and the marked tests.}
Put \(E=E_{\rm ext}\), \(a_1'=d(o,E)\), \(v=UE\).
By the seed profile \cite[lines \ezl{8076}{8084}]{EZ} and the
translation formula, \(d(P,E)^2=(a_1')^2+o(1)\). Indeed if \(L_\pm\)
are the log sizes of the two digit alphabets divided by \(r_k\),
both squared distances are
\[
     \big((J_0')^2L_-+(J_0'+T_0)^2L_+\big)/T_0^2+o(1).
\]
At the checkpoint choose integral columns whose translates under fixed shuttle paths form a rational basis, as in \cite[lines \ezl{9128}{9177}]{EZ}. Reserve one external unit coordinate in its fixed basis for each column, on both real copies. To add a translate, follow the inverse path, perform the marked shear and return along the path. Choose the subdivision vertices over the fixed field and lift each vertex consistently on repeated visits before taking conjugates. Thus no invariance of a split reading under arbitrary changes of dyadic basis is needed. On the normalized disk of radius four,
the first truncation costs \(O_k(1)e^{c_1D}\) in norm and reading
back at the input costs at most \(e^{c_2D}\). Taking \(C_1\) with
\(C_1\log 2>c_1+c_2\) gives error \(O_k(1)e^{-c_3D}\) for some
\(c_3>0\). Since \(\lambda D\) is bounded below at fixed \(k,n_*\),
the tangent action is the ideal pair by \cite[lines
\acl{14465}{14485}]{AC}. Its two shears replace an external label
\(\xi\) by \(\xi\pm H_0^{\mathsf t}x\) for a uniform main label
\(x\). The full-rank integral blocks of \(H_0\) come from a fixed
finite list, with identical bands on the two sides of each block.
Choose \(l\) larger than the dyadic valuations of their Smith
divisors. Given \(\xi\), the new label is uniform on a coset
containing complete fibres of reduction modulo \(2^l\).
Discarding the lowest \(l\) bits in each coordinate therefore
makes the retained readings independent. Both readings can then
be completed to separate product
coordinates, with the complementary labels at the origin. The
discarded bits cost \(O(r_k^{-1/2})\) in distance. Hence the squared
tangent displacement is \(2(a_1')^2+o(1)\) on averaging the two
mode sectors. Returning through \(M\) costs \(O(\eta)\) in distance
on the explicit reading, by its norm bound after determinant
normalization and the fact that \(M\) fixes the external register.
Convexity gives \(d(E,v)^2\ge 2(a_1')^2-o(1)\).

By isometry and the preceding calibration both \(d(P,v)^2\) and
\(d(o,v)^2\) equal \((a_1')^2+o(1)\). Put \(t'=1/Z_*\).
Apply squared-distance convexity to \([v,E(Z_*)]_{t'}\) from
\(P\), then to \(E=[o,E(Z_*)]_{t'}\) from \(v\).
Using \(d(P,E(Z_*))^2=d(P,E)^2+(Z_*-1)^2(a_1')^2\) gives
\[
 d(P,[v,E(Z_*)]_{t'})^2
 \le (1+(1-t')^2)(a_1')^2-(1-t')d(v,E)^2+o(1)
 \le (t'a_1')^2+o(1).
\]
This proves \eqref{prepare}.

Finally apply residue preparation \cite[Proposition 10.4, lines
\mpl{6916}{6976}]{MP} to the fixed product after duplicating
reused inputs. With the notation of Section~\ref{prepared} its
errors are \(O(1/A'+1/\sqrt{M'})+o(1)\). The cyclic sections cost
at most \(O(1/\sqrt{r_k})\) for the fixed recentering interval by
\cite[lines \mpl{6847}{6855}, \mpl{6893}{6901}]{MP}. This applies
also to each single reading and hence by convexity to the nested
midpoint. After fixing \(A',M'\) and the interval, take \(Z_*\)
large for the finite number of occurrences of the seed product.
Convexity, product geometry and isometry bound the accumulated
error by the sum of the leaf errors. The common-wire padding of
\cite[lines \psl{7025}{7089}]{PS} costs \(O(1/\sqrt{m_0})\).
Clipping and interpolation are done before the final gates.
Their explicit leaves have the uniform tails of \cite[Lemma H.3]{AC}
by the scaled norm bounds, so fixed precision requires only fixed
clipping and mesh parameters. On the ideal product apply the scalar
estimates successively, with unused mode factors at the origin.
Isometry carries the same approximation error on the prepared
operand through the entire composition. The subgroup permutations
act on the references separately. In particular the logarithm
monodromy need not preserve any of the three marked partitions.

All outer small errors are uniform over the finite sheets at each
\(k\). Indeed any sequence of choices of a worst sheet still lies
in the same fixed charts with the same depth, rank, area and
conditioning estimates after the indicated relabellings. Only
the finite-level frame offsets and the replica threshold may
depend on the whole sheet list. This proves the assertion for
the same prescriptions at both ends.
\end{proof}

\subsection{The arithmetic registers and the common point}\label{registers}

We give the prescription explicitly. In particular, the number of
registers needed to realize a capped state at infinity need not be
bounded by the format of a row test. We use the product and template
calculus of \cite[lines \acl{2874}{2922}]{AC} and
\cite[lines \psl{4474}{4498}, \psl{4667}{4702},
\psl{4742}{4775}]{PS}. All statements here about approximations by
the geometric states use the local estimates of the preceding
subsection.

\begin{lem}\label{register-lemma}
Fix the main band, the time \(b\) and a distance tolerance \(\xi>0\).
For each of the retained choices of the parameters there is a
prescription, prior to sampling, with the following properties.
\begin{enumerate}[label=\textup{(\roman*)}]
\item The three pairs are \(G_*\mathcal A,g_j\mathcal E_j\) on a
single register, with the very same first expression in all pairs.
Before the final gates each expression uses shifts, binary joins and
binary meets of invertible images of one ordinary wire product. At
each fixed normalized threshold both switch presentations have
bounded numbers of block columns, equation blocks and temperature groups,
independently of \(k,n_*,B_{\rm cl}\).
\item On each evaluated sheet the exact comparison points have
the form \(R_j\otimes C\) with the same \(C\). Here \(R_j\) is
the corresponding reading on the original output group. At the
finite place these points satisfy the exact midpoint identity. On
the selected sequence the change in each distance is at most
\(\xi+o(1)\) when we restore the indicated references and, at
infinity, use the geometric approximation. The point tested at the finite place stays
on the enlarged register throughout.
\end{enumerate}
\end{lem}

\begin{proof}
\emph{Labels and the two divisions.}
Put \(N_{\rm str}=n_*B_{\rm cl}\). For a finite alphabet \(D_0\)
write \([D_0]\) for the register based on \(D_0^{N_{\rm str}}\).
A set bijection of alphabets acts entry by entry. The identity
\([D_0\times D_1]=[D_0]\otimes[D_1]\) uses the full strings on
both sides. In particular a change of section needs just one
permutation matrix. We include both real copies in the alphabets.
For a label alphabet \(H\) denote by \(c_t(H)\) the explicit
recentered template on \([H]\) with bottom zero and raw top
\(k(J_0'+t)\). Write \(O\) for the appropriate origin \(Q(0)\).

Take one product of the seed inputs for the two basis graphs,
the target addition and the split logarithmic coordinates, including
the bands for their shifts. Duplicate inputs used in distinct factors
of a product. Add the cold targets for the integral identifications.
Denote the resulting wire group by \(W\). There is a prescribed
chain \(K\subset V\subset W\) with \(V/K\) identified with the
wire group of \(U\oplus T\) before the logarithmic motion. To see
this, take direct sums of chains on products. Given a previous
quotient map \(\pi:V_1\to V_1/K_1\) and a new chain
\(K_2\subset V_2\subset V_1/K_1\), take
\(\pi^{-1}K_2\subset\pi^{-1}V_2\) in \(V_1\). The induced quotient
is the indicated new quotient with its grading by transitivity.
Use the saturated lattices and the surjections with cold targets
of Section~\ref{prepared} before this reduction
\cite[lines \ezl{8622}{8640}]{EZ}. Neither the subgroup \(S\) used
to obtain \eqref{source} nor the row \eqref{equation} is imposed in this chain.
In particular the scalar input and output labels both survive.

Use the following two divisions on \emph{labels}. Put
\[
 Q_1=V^\vee,\qquad H_1=(W/V)^\vee,\qquad
 Q_2=K^\vee,\qquad H_2=(V/K)^\vee .
\]
First use \(W^\vee\to Q_1\) with kernel \(H_1\) and retain the
quotient. Then use \(Q_1\to Q_2\) with kernel \(H_2\) and retain
the kernel. Choose cyclic sections in the arithmetic bases by a
fixed ordering. Let \(h=T_0\) and denote the distant time by \(A_d\)
to distinguish it from the subgroup \(A'\). Take \(A_d\ge h\) and
first translate the old caps by \(-1/4\) to \([0,T_0]\). Choose \(J_0'\ge A_d-h\) with the enlarged interval containing \(h-A_d,A_d+h,2T_0b\) prior to translation by \(J_0'\) \cite[lines \acl{14025}{14046}]{AC}.
In the original group law interpolate towards the recentered quotient reading. In the explicit formula use the section permutation to write this endpoint in \(Q_i\times H_i\) coordinates. Move a fraction \(h/A_d\) from the current
operand towards
\[
                     c_{A_d}(Q_i)\otimes c_0(H_i).
\]
All previously accumulated reference factors also occur on the new
endpoint. The change-of-law comparison of \cite[lines \mpl{6944}{6955}]{MP} is required only at the distant reading and at the ideal separated product. Both are capped for both laws. There is no cap assumption on the initial state for the split law. For division one, adjoin \(M'-1\) copies of \(c_0(H_1)\),
place the old \(H_1\) in each of the \(M'\) positions by permutations,
and take the successive mean with fractions \(1/j\). Cool \(Q_1\)
by the fraction \(h/A_d\) towards \(c_{h-A_d}(Q_1)\), carrying the
\(M'\) anchor factors on the endpoint. For division two perform the
same placement and mean on \(Q_2\) using \(c_h(Q_2)\) and omit
cooling. The retained register is now \([H_2]\). The two lists of
auxiliary factors on every reference are
\[
                 c_0(H_1)^{\otimes M'}\otimes c_h(Q_2)^{\otimes M'} .
\]
In a placement the permutation acts on the whole current operand,
even when its \(H_1\) or \(Q_2\) coordinate does not split off.
On the ideal separated product each unwanted factor ends a fraction
\(1/M'\) from the specified anchor. The resulting distance is the
distance of that factor from its anchor divided by \(\sqrt{M'}\).
Convexity bounds the error of the mean by the maximum error of its
placements. Thus no factor \(M'\) multiplies the separation error.
By \cite[lines \mpl{6916}{6976}]{MP} the two divisions together cost
\(O(h/A_d+1/\sqrt{M'})+o(1)\). In the change of law it is the
number of cyclic factors of a single quotient that counts, since
the entropy of the product and the normalization both acquire
the repetition factor.

\smallskip\noindent
\emph{The mode registers.}
For the initial product use the simultaneous bridge of
\cite[lines \ezl{9114}{9153}]{EZ}. Tensor the separate frame
values for a simultaneous step over the synchronized coefficient
algebra before taking jets. Adjoin the prescribed external labels
and one origin of dimension \(2D\). This last space is the direct
sum of two Taylor spaces of dimension \(D\). The elementary block
operations of \cite[lines \ezl{9192}{9212}]{EZ} act on those
two sectors of the \emph{same} mode index. Only the complete
invertible operator \(U\) of Section~\ref{frame} is used as a
gate on a leaf. The rectangular
\(C_1D\) calculation is internal to its entries. Use
\([UE_{\rm ext},E_{\rm ext}(Z_*)]_{1/Z_*}\) on the seed, external
and mode registers, tensored with the cold targets. Retain the
external reading and the mode origin on all subsequent reference
endpoints. All divisions above are the identity on these registers.
One can also take a fixed product of such preparations on disjoint
registers, using a separate \(2D\) index for each.

At the end reserve an origin of dyadic dimension \(D_*\) for the
scalar gates, with the same mode basis at successive endpoints.
The shear permutations in \eqref{jet} use the scalar labels in
\([H_2]\), in their prescribed Tate bases. Every other register is
left alone. This uses a bounded number of matrices, since
\eqref{source} has fixed numbers of variables and entries. The
growing degrees in \eqref{kumpoly} occur in their coefficients.
Each reference permutation \(g_j\) acts only on \([H_2]\).
Use the two temperature blocks for each single reading and the
three blocks for the nested reading. The latter have tops, in
units of \(k\),
\[
     J_0'+2T_0b,\qquad J_0'+T_0b,\qquad J_0'
\]
on the successive coordinates of restriction to \(I\), extension
to \(J_0\), and extension to the whole group. These block sizes are
known in advance. In fact \(\rho=1\) gives
\(|Z_f|=|S|\), \(|I|=|S'|\), independently of the entries of the
mark. The full mark occurs only in \(g_Z\). Thus the three standard
templates and all their size data may be prescribed without it.

\smallskip\noindent
\emph{One list of wires.}
First distribute the tensor products over segments one factor at
a time and distribute isometries over segments. This gives finitely
many leaves, each a product of templates followed by a prescribed
matrix. In this step take all four expressions together, before
the terminal gates. A repeated occurrence in a segment uses the
same output register. It does not create a new physical copy.

Here are explicit counts for the padding of
\cite[lines \psl{7025}{7089}]{PS}. Leave the mode origins aside
in counting bits. Write \(r\) for the common number of bits on
each leaf (summed over all \(N_{\rm str}\) entries), including
all external and division labels, and \(m\)
for the number of leaves in the four expressions. Replace each
whole template of raw top \(u\ge0\) by the two ordinary wire
endpoints with temperature pairs \((0,4u)\), \((0,2u)\) on twice
as many bits. In the second endpoint use coordinates \(x,x+y\)
and in the first \(x,y\). In the apartment with top forms \(x+y,y\)
and bottom forms \(x,x+\zeta y\), \(\zeta\ne0,1\), the midpoint
in \(x,y\) coordinates is \(R(0,u)\otimes R(3u,2u)\).
Here \(R\) denotes the centered template of \cite{PS}. One may
use a finite field on the whole string alphabet, of size at least
four for every nontrivial group once \(B_{\rm cl}\) is large.
Omit empty groups. For \(u=0\) use two origins. This construction
uses only permutations at the endpoints. In particular, the
volume normalization used in the definition of a shared-label
template never appears as a column score.

Concatenate the \(2m\) lists of \(2r\) bits. Use \(r\) active bits
and one auxiliary slot of \((4m-1)r\) bits. Each endpoint sends
its own list to the active bits and the first \(r\) bits of the
slot, filling the remaining \((4m-2)r\) bits with the other lists
in fixed order. Refine the two filler lists for a given midpoint
at the union of their breakpoints. Each resulting filler midpoint is a
wire at the averaged temperature. Act by the original leaf matrix
on the active and indicated mode registers alone. The result of
this midpoint is the desired leaf tensored with a centered factor
\(F\) on the slot. Its distance to the slot origin is bounded
uniformly in signal units by the template formula, since
\(\lambda^2r=O(\log k)\) and all raw temperatures are \(O(k)\).
This bound precedes the choice of \(m_0\).

Adjoin \(m_0-1\) further slots at the origin. Permute the occupied
slot in turn into each position and use the successive mean.
This leaves the active factor fixed and costs \(d(F,O)/\sqrt{m_0}\)
against the all-origin slots. The bound for each leaf propagates by
convexity. Thus \(G_{\rm b}\) is the concatenated ordinary product
with these additional origins and the prescribed mode origins.
There are \(r+m_0(4m-1)r\) bits besides the modes. The latter and
the one sheet index add at most
\(O_k(1)+O(\log(2+n_*B_{\rm cl}))\) to log dimension. The sheet
index is introduced by the regular representation only after all
operations on the same sheet. All endpoint lists, including their
bit multiplicities, are common across the sheets. The number of
distinct temperature groups is bounded by the list lengths before
expanding the bit multiplicities.

\smallskip\noindent
\emph{Finite rows and order of choices.}
First fix the divisions and the recentering interval, then \(Z_*\)
in \eqref{prepare}. Its extension is taken on the explicit
recentered template, so it calls for no further increase of that
interval. Next fix \(m_0\). The leaf matrices \(V_i\) and their
inverses are now bounded words in the original gates, permutations
and identity amplifications. At either place
\[
 \|V\otimes 1_a\|_v=\|V\|_v,\qquad
 \frac{\log|\det(V\otimes 1_a)|_v}{a\dim V}
       =\frac{\log|\det V|_v}{\dim V}.
\]
The same norm assertion holds for each coefficient. By the
constituent norm estimates and the Gaussian wire laws the chains
\(G_{\rm b},O,V_iO,V_iG_{\rm b}\) have uniform quadratic tails
in signal units on the good sets, as in Corollary~\ref{rc-three}.
Only these constituent bounds are needed to choose the clipping
width \(M_0\). They precede any row estimate for the clipped
expressions.

Clip each leaf by the join and meet with the lower and upper shifts
of \(G_{\rm b}\). At fraction \(u\) replace a segment by
\[
      \bigvee_{x\in\mathcal N}\bigl(X[ux]\wedge Y[-(1-u)x]\bigr)
\]
and clip again. The interval is convex and the error per segment
is bounded by the mesh spacing in raw units
\cite[lines \psl{7130}{7153}]{PS}. Choose the mesh on
\([-2M_0R_*,2M_0R_*]\) using the number of segments before expansion.
Each geodesic approximation is estimated on its two current inputs.
Convexity for the exact segment then propagates their errors, so
the number of copies made by expanding the mesh never enters the
choice of \(M_0\). All these choices apply to both places.

Distribute shifts and final gates to leaves. In each meet use
independent copies of the two input presentations and append the
difference of their outputs as a new equation, retaining the first
output. At a join add the outputs without a new equation. Consequently
the number of columns is the number of expanded leaves and the
number of internal row blocks is the number of binary meets. Both
are bounded at fixed accuracy. Each score is the sum of the shifts
along one path, including at most one threshold shift, hence is
\(O(R_*)\) for each fixed normalized threshold. The scalar pivot rule of
Section~\ref{rows} applies also to every clipping operation.
At \(p\) round each shift once before distributing it. If \(d_{\rm tree}\) bounds the number of shifts on one path, use error at most \(R_*e^{-k^2}/((1+d_{\rm tree})(1+B_{\rm cl}))\) per shift. This keeps the total error within \(R_*e^{-k^2}\) and makes it tend to zero in the cloud limit. Use the same realization
in all occurrences of a shared expression. The threshold shift in
\eqref{switch} is made only for the indicated test and leaves the
original operands unchanged.

\smallskip\noindent
\emph{Realization and cancellation.}
For a common factor \(P\) write \(i_P(X)=X\otimes P\). In the
small spaces \(i_P\) preserves relative laws, segments, shifts,
joins and meets. Use the full small completion for the clipped expressions, which may have nonzero centre. We only need addition of squared distances on the centred products. Common origins required for the template identities may be appended isometrically at both places after the row calculation \cite[lines \psl{4748}{4749}, \psl{5047}{5058}]{PS}. For finite presentations the latter two identities
follow by taking the equations of the common factor first in the
interchange of subquotients \cite[lines \acl{2874}{2887}]{AC},
valid also at \(p\) by \cite[lines \psl{4667}{4685}]{PS}.
In particular adjoining the scalar mode origin after clipping
amounts to tensoring every row block with its identity and using
the same scores. Equivalently one may include that origin in
\(G_{\rm b}\) from the start.

At infinity apply \cite[lines \acl{14926}{14988}]{AC} to the
finite diagram of geometric tests. Shared endpoints have one
representative. Use disjoint spectators for separate factors and
append unused reference states on the remaining lists. The old
registers of recentering and the extra spectators for this step
can depend on the chosen background. Every explicit operand can
be tensored with their common reference product \(P\), since
\((V\otimes1)i_P(X)=i_P(VX)\) and segments with this fixed factor
are preserved. One can perform this amplification on the completed
explicit expressions after estimating their clipping errors by
isometry. Thus no row count or coefficient bound uses the size of
\(P\). Neither a general realized state nor an intermediate
residue is required to split off \(P\). The signed exchanges and
their extra copies are distance tests in this diagram only. Doubling
applies to the states and tests before the choice of operators at
the final replica level. In particular it requires no compatibility
of the Taylor matrices under tensor squaring.

For the action on the centered completion at infinity, one may
replace a scalar gate \(G_i\) of dimension \(d_i\) by
\(|\det G_i|^{-1/d_i}G_i\). The difference is a common scalar
shift of raw size \(\lambda|\log|\det G_i||/d_i=o(R_*)\) by
the two norm bounds. This estimate is unchanged by identity
amplification. Use this normalization only in the geometric
comparison, restoring the original gate at this cost. The
arithmetic rows always use \eqref{jet}.

For the scalar motion let \(Y_i\) denote its realized endpoints,
including the mode origin, and \(P_1\) the remaining factors on
the ideal product. At the start one has the geometric estimate
for \(i_P(\mathcal A)\) against \(P_1\otimes Y_0\). Since each
\(G_i\) acts trivially on \(P_1\), the error at the end is at most
the initial error plus \(\sum_i d(G_iY_{i-1},Y_i)\). This applies
to the actual clipped expression regardless of its factorization.
Write \(r_{j,Q}=o+w_j\) for the uncentred reading in the original complex comparison at \(Q=L,R\), \(R_{j,Q}\) for its split register template, and \(P_X\) for its common spectator reference. Denote recentering by \(\mathcal R\). In the present final free modules the adapted bases of Lemma~\ref{labels-descent} give group isomorphisms. Equivariance of recentering yields
\[
 d(\mathcal R r_{j,Q},R_{j,Q}\otimes P_X)=o(1)
\]
with the appropriate template representatives \cite[lines \acl{14035}{14051}]{AC}. For the nested reading use the two recentered endpoints and their midpoint. Let \(C'\) collect the other shared factors including their spectator references. If \(\epsilon\) bounds the chosen finite errors in the two operands, then
\begin{align*}
 d\big(i_P(G_*\mathcal A),i_P(g_j\mathcal E_j)\big)
 &= d(\mathcal R X_Q\otimes C',\mathcal R r_{j,Q}\otimes C')
       +O(\epsilon)+o(1)\\
 &=d(X_Q,r_{j,Q})+O(\epsilon)+o(1).
\end{align*}
The last step cancels \(C'\) and uses the recentering isometry. It leaves the old spectator coordinates of \(\mathcal R X_Q\) in place.
The fixed errors above may each be taken arbitrarily small in
their stated order, leaving a total of at most \(\xi+o(1)\).

At \(p\) retain the point \(G_*\mathcal A\) on the entire arithmetic
register. Restore only the three references, keeping in \(C\) the
division anchors, external reading, mode origins and all padding
origins. On the common evaluation of a sheet choose the four
coordinates in Proposition~\ref{three}. Changes of sections preserve
the exact references by the controlled permutation rule. Thus
\[
 [R_Z\otimes C,R_{A'}\otimes C]_{1/2}=R_{I,J_0}\otimes C,\qquad
 d(R_Z\otimes C,R_{A'}\otimes C)=d(R_Z,R_{A'}).
\]
This is the flat needed in the midpoint inequality. Cancelling
\(C\) from a distance involving the actual \(G_*\mathcal A\)
would require a splitting that has not been proved. Keeping \(C\)
on the flat avoids this step. The bound \(L\) concerns only the
original complex objects. The same argument on each sheet permits
the common weighted sum of squared distances.
\end{proof}

\subsection{Comparison for a single family of matrices}\label{same-family}

We collect the results from the recent preprints used in this proof. Throughout, the variable \(k\) tends to infinity, the ranks of the geometric systems are fixed, and all measurements use binary digits. We work with a fixed odd prime \(p\). The number fields used for the tensor estimates contain \(\mathrm i\). The field supporting a finite presentation can grow with \(k\). It is fixed while the replica number and cloud index vary. The second comparison in Section~\ref{static} uses the same local results with two complex embeddings.

\begin{enumerate}[label=\textup{(\alph*)}]
\item The adelic comparison of \cite[Theorem A.1]{AC} supplies local functionals with a common geometric bound. We use the meromorphic transport theorem C.29 on finite covers of the two-hole lines, the metric formula D.12 with equation (D7), the grid and band results G.9 and G.11, the energy estimate G.12, the finite realization of H4c, and the marked radius lemma H.13. For the energy calculation the grid is built from the same weight-one path throughout. A choice of unrelated representatives of the same limiting order classes would not control their derivatives. The uses of (D7) are on fixed bands with bounded normalized logarithmic group order, so lengths and both defects are bounded, as required for locality \cite[lines \acl{8423}{8439}, \acl{8624}{8628}]{AC}.
\item The grading, separation and preparation of an arithmetic residue of \cite[lines \mpl{6464}{6595}, \mpl{6916}{6976}]{MP} and the metric results of \cite{EZ}. For the column calculation we use the statistic readings and the marker comparison of \cite[\S\S D2--D3, E8]{AC}. On the geometric inputs of Section~\ref{unitgeometry} we use the bridge comparison, sector bounds, activation and moving cusp estimates \cite[lines \ezl{4483}{4515}, \ezl{5606}{5628}, \ezl{5886}{5906}, \ezl{7304}{7311}, \ezl{8206}{8252}]{EZ}. Section~\ref{defect} combines the nested projections in \cite{PS} with the common-frame, gauge and grading rules in \cite{EZ}.
\item The common local functional laws and coefficient bridge \cite[lines \psl{4211}{4229}, \psl{4276}{4338}]{PS}, the metric, templates and calculus at both places \cite[lines \psl{4474}{4512}, \psl{4742}{4775}, \psl{5237}{5287}]{PS}, torus interpolation and phase selection \cite[lines \psl{6653}{6762}, \psl{7320}{7371}]{PS}. The local energy input for the last steps is the adjacent logarithmic descent estimate \cite[lines \psl{8967}{9097}]{PS}. We do not assume a comparison theorem for the two centres of our family.
\end{enumerate}

\begin{prop}[Simultaneous arithmetic and geometric estimates]\label{relativeprop}
For the fixed geometric charts of Sections~\ref{laurent}--\ref{frame}, both parts of Proposition~\ref{joint} apply to the same prescriptions. In particular they require no positive-mass choice of an extension fixing the full mark at the right-hand centre.
\end{prop}

\begin{proof}
Fix the geometric data, band and time in that order. The band can be fixed before taking \(\delta\) in \eqref{eta}, because the grid range, the finite list of rank bounds and the polynomial gauge exponents were fixed first. Bound the normalized log order of the main labels by \(L\). Put \(D_b=(1+2b)\sqrt L\) and choose
\[
 0<\xi<\min\{1,\eps_2/(2D_b+1)\}.
\]
We will use at most \(\xi\) of one-sided distance error in each of the three comparisons. First choose the division and auxiliary-slot parameters in Section~\ref{prepared} to make their errors smaller than \(\xi/10\) for the entire fixed diagram. This fixes a recentering interval containing all physical and reference temperatures. Next choose the external extension \(Z_*\) for the resulting finite number of leaf occurrences to make their total recovery error smaller than \(\xi/10\). Fix the common ordinary wire list and its extra placements at error less than \(\xi/10\). Use the bounds in Corollary~\ref{rc-three} for the explicit leaf tails to choose the clipping and interpolation meshes with total error less than \(\xi/10\) at each compared place. These choices use norm bounds at the good evaluations, independent of the sampled values. They do not clip an unknown Hodge state. The remaining errors tend to zero on the chosen sequence. One may decrease all four preliminary allocations by any fixed factor.

At each \(k\) and for each retained parameter combination form the following data in the listed order.
\begin{enumerate}[label=\textup{(\roman*)}]
\item Pull the fixed families back along the actual polynomial increments. Use the same central sections and the same power of the root coordinates at all repeated occurrences. Choose once on the prescribed open a regular group-algebra unit with regular inverse at each required level. Do this separately for a target chart involving \(r_*,u\), without \(y\). The chosen units need not have heights bounded in \(k\). Their fixed-level offsets precede the limit in \(B_{\rm cl}\).
\item Fix the word of algebraic operations comprising the two jet maps, translated short loops, the doubled conjugation, the templates and the scalar jet steps. The occurrence of a jet length in this word instructs one to use the indicated dyadic length at that replica and cloud index. The length changes neither the fields of coefficients nor the central frames. At the auxiliary sheets use the trace basis of Lemma~\ref{common-germs}. Select the subgroup tables in those frames. Only the table for \(Z_f\) uses the full left Hom section. The restrictions to the other two tables, including the common nesting, are those of \eqref{quotient}. This construction uses the arithmetic map at two, before any statement about its rationality in Betti coordinates.
\item Make the lists of scores and the scalar pivot selections on the prescribed expressions, at both orders of the switch. For a given value of the parameters there is one geometric expression and one scalar gate product, shared by all the switches. The elementary changes at a hub or along a cloud leg in Section~\ref{rows} apply to the evaluated matrices for these words. No frame, pivot or label is selected by optimizing a sampled functional.
\end{enumerate}
For this prescription the fixed-chart bounds and \eqref{common-radius} hold for the matrices and their inverses. On a direction with lower exponent \(-m_i\), \(J_i^+\le J_i+m_i\). Thus the geometric bounds have precisely the shifted form in \eqref{rc-data}. The offset also covers the \(O(D)\) jet cost times the local slope. For the scalar part use Lemma~\ref{scalargerm} without a pole shift. In products first shift the geometric and scalar exponents separately. In particular the extra translated slope \(N/M\) need never be multiplied by the negative geometric \(x\)-order in an offset. All these bounds also hold after the scalar pivots and the fixed-format products. At an actual evaluation on the right the full mark is just a permutation on each sheet. Its designated left upper bound comes from \eqref{gauss} and \eqref{upper} and does not require a right packet for it. This verifies the coefficient and germ data of Corollary~\ref{rc-three}, hence part \textup{(i)} of Proposition~\ref{joint}.

For part \textup{(ii)}, specialize the same words at the selected complex points and in the evaluation basis. At a fixed ordinary section, extracting a jet of order \(D\) commutes with this evaluation by formal \'etaleness. At a cusp it does so after the chosen root change, since the series converge on the smaller chart and the formula for each coefficient is the differentiated Laurent expansion in Section~\ref{frame}. At the scalar endpoints \eqref{jet} is an identity in the truncated polynomial rings. Thus the maps being tested are exactly those of Proposition~\ref{energyuniform}. In particular the principal parts in the energy estimate do not depend on an independent analytic trivialization. The ideal, untruncated Kummer germs occur only in the flag calculation, after applying stability on the input objects. They do not occur in the coefficient system.

The distribution of the first stage supplies unboundedly many successful replica levels for the same background. If the retained exponents or amplitudes vary with \(k\), choose the cuts from the finite lists as in Proposition~\ref{joint} and a retained amplitude at least \(\max\{k^{-7},(\varepsilon_k'+1/k)^{1/2}\}\) tending to zero, rounding up dyadically. Here \(\varepsilon_k'\) is the seed error before the mode choice in Proposition~\ref{energyuniform}. Such a choice exists by slow exhaustion of the lists. After the inner limit the estimates of \textup{(i)} are uniform over those choices. For \textup{(ii)}, take one successful level above the threshold of the entire geometric diagram. The geometric representatives at that level affect no arithmetic instruction. At infinity cancel the common factors in the ideal comparisons. At the finite place keep the tested point on the enlarged register and tensor the entire reference flat with the same auxiliary templates, as in Lemma~\ref{register-lemma}. This proves simultaneous applicability. Proposition~\ref{joint} now gives \eqref{threeineq} in the product metric. We give the details of this last passage below.
\end{proof}

\subsection{Passing from row estimates to the three readings}\label{transfercheck}

We make explicit the last comparison in Proposition~\ref{relativeprop}. The common point in Hypothesis~\ref{mix} belongs to a metric product whose number of factors may grow. No choice of a favourable sheet is needed.

At fixed \(k\) write \(d_k=\rk_{R_k}\mathcal B_0\), and let \(\Omega_{k,Q}\) be the set of sheets in the evaluation basis at \(Q=L,R,p\). Use the inner cloud limit for the chosen level. On the product of the resulting metric spaces put
\[
 \|d_Q(X,Y)\|_2^2=\frac{1}{d_k}\sum_{\omega\in\Omega_{k,Q}}
                   d_{Q,\omega}(X_\omega,Y_\omega)^2.
\]
We use equality of cardinalities. We do not identify the sheets across places or between the complex endpoints. On the finite side there is just one set \(\Omega_{k,p}\) at the right evaluation. Use it in every test, with the same splitting of the sheet algebra and the same determination of the scalar mark as in Lemma~\ref{labels-descent}.

Let \(j=Z,A,N\) denote respectively the full graph, the restriction on the input and the nested reading. Here \(N\) as a subscript has no connection with the truncation order. Write \(Q(Z)=L\), \(Q(A)=Q(N)=R\). Use a tilde for the operands given by finite expressions. Let \(\bar F^{\pm}_{Q,j}(s)\) be the arithmetic mean over the sheets of the normalized increments between \(\widetilde X_Q\) and \(\widetilde R_{Q,j}\) at threshold \(s\ge0\) in the two orders, with normalization as in Proposition~\ref{joint}. For each tested threshold we have in the outer limit
\begin{align*}
 \bar F^{\pm}_{p,Z}(s)&\le\bar F^{\pm}_{L,Z}(s)+o(1),\\
 \bar F^{\pm}_{p,A}(s)&=\bar F^{\pm}_{R,A}(s)+o(1),\\
 \bar F^{\pm}_{p,N}(s)&=\bar F^{\pm}_{R,N}(s)+o(1).
\end{align*}
Indeed, in \eqref{switch} let \(q_+,q_1,q_2\) be the three numbers of row blocks. Before dividing by \(R_*\), the contribution of their normalized volumes is \(q_+V_+-q_1V_1-q_2V_2\). The block counts are nonnegative and bounded at fixed precision. The two negative volumes in the first comparison return to the right by \eqref{unmark}, and the positive one uses \eqref{upper}. For the other two comparisons use \eqref{rc-mean} on all three terms. The changes conjugating the sheet algebra and the copying of its tag have vanishing cost in the inner limit by Section~\ref{rows}. The pivot determinant errors are \(o(R_*)\). Thus these are estimates of the means themselves, with the same factors \(1/d_k\) even when the numbers of equations differ between presentations.

All three estimates pass to integrals. On a compact interval convergence of the one-sided excess, or of the absolute difference in the other two cases, is uniform by a finite net of the dense thresholds and the Lipschitz bound. The omitted tail is uniformly small by Corollary~\ref{rc-three}, also after averaging. Hence the first inequality and the other two equalities apply to the squares of the corresponding product distances by \cite[lines \psl{4474}{4499}]{PS}.

The exact complex distances are bounded by \(D_b\) from Section~\ref{same-family}. Choose the total distance error of restoring the references and approximating the complex operands smaller than \(\xi\) as there. The triangle inequality in the metric product then gives
\[
 \begin{aligned}
 \|d_p(X_p,R_{p,Z})\|_2 &\le \|d_L(X_L,R_{L,Z})\|_2+\xi+o(1),\\
 \|d_p(X_p,R_{p,A})\|_2 &\le \|d_R(X_R,R_{R,A})\|_2+\xi+o(1),\\
 \|d_p(X_p,R_{p,N})\|_2 &\ge \|d_R(X_R,R_{R,N})\|_2-\xi-o(1).
 \end{aligned}
\]
Here \(a^2\le b^2+o(1)\) for nonnegative \(a,b\) gives \(a\le b+o(1)\) even if \(b\) tends to zero. The finite point is \(X_p=\widetilde X_p\) throughout. Only its three reference points have been restored. Each includes the same auxiliary product of Lemma~\ref{register-lemma}. In particular this product is retained in every distance to \(X_p\).

By the simultaneous decomposition \(J_0=I\oplus E_h\oplus B_t\) the third finite reference is the exact midpoint of the other two on each sheet. The full mark determines the first reference, but only its restriction enters the third. The product metric preserves the midpoint identity and squares each endpoint separation before averaging. For an exact complex distance \(0\le r\le D_b\) we have
\[
       (r+\xi)^2\le r^2+(2D_b+1)\xi,\qquad
       (r-\xi)_+^2\ge r^2-2D_b\xi.
\]
Since \((2D_b+1)\xi<\eps_2\), this proves the weighted version of \eqref{threeineq}. On the complex side the length estimates in \eqref{gaps}, once Hypothesis~\ref{fix} is supplied, hold for every sequence of sheets by the prescribed geometric identifications. If the errors failed to tend uniformly to zero, a sequence of worst sheets would contradict these estimates. The averages therefore satisfy the same equalities and the same lower bound in \eqref{gaps}. Proposition~\ref{three} requires no grading of the finite point.

\section{A fixed fibre at two complex embeddings}\label{static}

The same subgroup tests both rationality and the de Rham comparison.
We use the constant case of the construction in Sections~\ref{construction}--\ref{selection}.
There is one ordinary parameter and a cusp parameter for the seeds.
All rows are evaluated at matched radii. The two embeddings may give
different Betti spaces, shuttle paths and Hodge grids.

\begin{prop}[Fixed-fibre implication]\label{static-prop}
For the centroid of Section~\ref{classical}, over a field trivializing its finite dyadic action, the transport \(u_g\) is rational and satisfies \eqref{static-id} on \(F\). Thus Hypothesis~\ref{fix} holds.

\end{prop}

The fixed spreading in \cite[lines \mpl{2613}{2624}]{MP} and the ground
field in \cite[lines \ezl{6531}{6546}]{EZ} require agreement of the
embeddings on an auxiliary field. We give the changes needed to the
local construction for the present two embeddings. In particular we
will use no arithmetic transport theorem on two packets as an input.

\subsection{The cost of a column of algebraic entries}

We need only a special case of the marker count of \cite[lines \ezl{7901}{7968}]{EZ}. We give a direct calculation using a nearest lattice point. It also gives the size of the loss for every rational rank of the column.

\begin{lem}[A column on a wide band]\label{column-loss}
Let \(q\in\Z_2^n\) be primitive, with entries in a number field \(D\subset\Q_2\), and let
\(d=\dim_\Q\sum_i\Q q_i\). On the band \([-B',R']\) assume \(B'>0\) and
\(B'+R'>[D:\Q] B'\). Write \(P\) for the product marker of index and norm exponent zero, and \(H\) for the subgroup generated by \(q\) on each real copy. In the units of Section~\ref{metric},
\[
                    m_P(H)=2\bigl(R'-(d-1)B'\bigr).
\]
\end{lem}
\begin{proof}
Use one real copy first. Put \(N=2^m\) for the order of a coordinate and \(L\) for the number of possibilities in its low digits. Thus \(L\mid N\),
\[
       \log N=(B'+R'+o(1))\log k,\qquad \log L=(B'+o(1))\log k .
\]
The literal statistic \(P_0\) records the coordinatewise integer parts after division by \(L\) in representatives from \(0\) to \(N-1\). Its reading over the cap width is at vanishing normalized distance from the actual marker by \cite[lines \acl{9836}{9838}, \acl{9938}{9949}]{AC}. We use the subgroup identity for the capped marker only. The other points in the calculation require only the reading estimate and Busemann formula of \cite[lines \acl{7733}{7764}, \acl{7811}{7847}, \acl{8165}{8180}]{AC}. In particular, two statistics of bounded conditional entropy in either direction give readings at normalized distance \(O(1/\sqrt{\log k})\). Their normalized Busemann values for \(H\) therefore differ by \(o(1)\), since the normalized speed stays bounded.

The lattice of integer relations among the \(q_i\) is saturated. Extend its basis to a unimodular basis and use it for the label coordinates, with the relations last. Thus only the first \(d\) entries of the transformed column are needed and these are rationally independent. A fixed unimodular change of basis and its inverse introduce only bounded carries in \(P_0\), since each new low contribution divided by \(L\) is bounded by the row sum of absolute coefficients. The last \(n-d\) coordinates are independent and the reading of \(H\) ignores them. We can therefore work on the first \(d\) coordinates alone, writing \(q\) again for the resulting column.

For a uniform label \(x\in(\Z/N)^d\) the reading of \(H\) uses \(u=xq\bmod N\). Define
\[
                  \Gamma=\{z\in\Z^d:zq=0\bmod N\}.
\]
Every nonzero member of \(\Gamma\) has Euclidean length greater than \(\sqrt d\, L\) for large \(k\). Indeed clear the entries of \(q\) by a fixed integer into the ring of integers of \(D\). A nonzero \(z\) gives a nonzero scalar by rational independence. Its cleared norm is divisible by \(N\) because of the given embedding at two. For \(\|z\|\le\sqrt d\, L\) that norm is \(O(L^{[D:\Q]})=o(N)\), a contradiction.

For each value \(u\) choose a shortest integral representative \(s(u)\) of that coset of \(\Gamma\), resolving ties once. For the indicated lift of \(x\), the vector \(\lambda_x=x-s(u)\) is a nearest point of \(\Gamma\). In a single box of \(P_0\) there are at most \(2^d\) possibilities for this vector. Otherwise two distinct nearest points in the same class modulo \(2\Gamma\) have the form \(\lambda,\lambda+2t\) with \(0\ne t\in\Gamma\). Compare the distances of their respective labels \(x,x'\) with the distances to \(\lambda+t\). This gives
\[
 \langle x-\lambda,t\rangle\le\|t\|^2/2,\qquad
 \langle x'-\lambda,t\rangle\ge3\|t\|^2/2 .
\]
Consequently \(\|x'-x\|\ge\|t\|>\sqrt d\,L\), larger than the box diameter.

Put \(w=\lambda_x\bmod N\). The pair \((u,w)\) gives independent uniform coordinates, since the column is primitive and \(s\) is a section. The second coordinate has \(N^{d-1}\) possibilities. The statistic
\[
                  \big(w,P_0(s(u)\bmod N)\big)
\]
and \(P_0(x)\) have bounded conditional entropy in both directions. In one direction first use the box bound to recover \(w\) up to bounded ambiguity, then subtract it with at most one borrow per coordinate. In the other direction add it with at most one carry per coordinate. Independence now gives
\[
 H_{\rm Sh}\big(P_0(s(u)\bmod N)\big)
            = d\log(N/L)-(d-1)\log N+O(1)
\]
for Shannon entropy in natural units. On this product reading the Busemann function of the \(u\)-ray sees just its \(u\)-factor. Its negative equals the entropy on the left divided by \(\log k\) in the limit, by the full anchor translation formula. This gives \(R'-(d-1)B'\). Adding the second real copy proves the lemma.
\end{proof}

\subsection{One subgroup and its two possible losses}
Adjoin \(\mathrm i\) to \(K\) if necessary, taking any lift of \(g\).
Choose \(b\) generating the finite \'etale algebra \(F\) over \(\Q\).
For instance, avoid equality of any two distinct embeddings on \(b\).
Put \(X=\one\oplus A\), of rank \(n\), and use the split lattice,
with the lattice on \(A\) obtained by saturation in the geometric
presentation of Section~\ref{arc}. Write \(c_j\) also for the
comparison extended by the identity on \(\one\), for \(j=1,g\).
The two Betti algebras \(F,F_g\) are finite \'etale, since their
complexifications are isomorphic to the corresponding de Rham
algebras. The Hodge action preserves multiplication and the unit.
It is trivial by connectedness, so \(X\) has type \((0,0)\) at
both embeddings. The scheme of algebra isomorphisms between \(F\)
and \(F_g\) is finite \'etale over \(\Q\). In particular all entries
of its \(\Q_2\)-point \(u_g\) are algebraic over \(\Q\).

Multiply \(b\) by a fixed integer to clear its lattice denominators.
The arithmetic column corresponding to \(q_1=(1,b)\) at the initial
embedding is then integral at two. Its value at the other embedding
is \(q_g=(1,u_g b)\) in the completed Betti lattice. Both columns
are independent of further lifts of the embeddings by triviality
of the arithmetic action on \(A_{\et,2}\). At every level \(2^m\)
use the subgroup \(H\) generated by this one arithmetic column
separately on each real copy. Each generator is primitive because of
its first coordinate.

The de Rham input is the algebraic line \(W=K(1,c_1b)\). In chart
\(j\) take the active flag with steps
\[
       F^1=0,\qquad F^0=c_j^{-1}(jW)_\C,\qquad F^{-1}=X_{B,j,\C}.
\]
Use the ordinary Hodge flag for the dormant part and the constant
Hodge norm. Denote this object by \(X_j\). Write \(\eta_j\) for the
active length per step. We can use a common continuity cut with
exponent in \((4/5,9/10)\), hence \(\eta_j\ge1/10\) by
\cite[lines \ezl{7251}{7263}, \ezl{7304}{7311}]{EZ}.
On a sufficiently large fixed band \([-B',R']\), the initial
subgroup is a rational line in each copy. The two-flag residue
and size rules of \cite[lines \ezl{6351}{6407}]{EZ} with \(N=1\)
give
\[
                        m_{X_1}(H)=2R'.
\]

For the other chart let \(P\) have both flags concentrated at
zero, on the same lattice and in the same norm. The identity gives
an arrow \(X_g\to P\), and \(P\) is a product of ordinary markers up
to a bounded change of norm. Take \(B'\ge1\) large enough for resolution. Choose \(R'\) large enough that \(B'+R'>[D:\Q]B'\) for a number field \(D\subset\Q_2\) containing the entries of \(q_g\). Neither \(D\) nor the column depends on the band. If \(u_g b\) is irrational, then \(d=\dim_\Q\sum_i\Q (q_g)_i\ge2\) since the column contains one. Lemma~\ref{column-loss} gives
\[
           m_{X_g}(H)\le m_P(H)=2(R'-(d-1)B')\le2(R'-B').
\]

If \(u_g b\) is rational,
the saturation of \(\Q q_g\) at two is exactly \(\Z_2q_g\), again
by the first coordinate. In this case a fixed adapted frame is
available. If \(c_g q_g\) misses \(gW\), the restricted active flag
jumps at \(-1\), giving \(m_{X_g}(H)=2(R'-\eta_g)\).
Thus for \(\delta=1/40\) it suffices to prove
\begin{equation}\label{constant-test}
                     m_{X_1}(H)-m_{X_g}(H)<\delta .
\end{equation}
Indeed the two losses would each be at least \(2\delta\).
Once the column is rational and lies on the indicated line, its
first coordinate fixes the scalar to be one. The unit and
multiplication then give \eqref{static-id} and rationality on all
of \(F=\Q[b]\).

\subsection{Conjugating the construction of the line}
First suppose the two embeddings agree on \(\mathrm i\), and take
them distinct, the identity case being immediate. Choose extensions
to the algebraic closure. The geometric maps in this argument must
admit compatible realizations at \emph{both} embeddings. For \(A\)
use the whole motivated presentation of Section~\ref{classical}.
Algebraic correspondences, the Lefschetz isomorphisms and their
inverses, the commutator kernel and its inclusion are available on
each conjugate model. The individual \(b\) is used only to prescribe
the de Rham input and, separately, the finite arithmetic subgroup.

Apply Lemma~\ref{nosp} over \(\overline{\Q}((s))\) to \(X,W\).
For clarity, the single affine source of
\cite[lines \mpl{3495}{3584}]{MP} uses geometric pullbacks, the
relative sequence, K\"unneth maps and inverses on their images.
In the moving-section sequence take the subquotient of the constant
quotient by inverse image under restriction to the affine open
\cite[lines \mpl{4076}{4088}, \mpl{4103}{4136}]{MP}. These maps,
the defining graph \(R\) of Lemma~\ref{nosp}, and the power-map
splitting of the Kummer system at a root of unity all have the
required realizations. Use a finite list of directions and tests
obtained at the first embedding. In algebraic de Rham frames the
ordinary transport equations, the scalar series \eqref{exactarc},
and the minors computing each image and inverse image have
coefficients in a single number field. These follow by recursion
from the finite data. A field embedding carries a zero series to
zero and preserves the order of every nonzero minor. Consequently
the same diagram gives \(gW\) in the second de Rham chart. This
argument uses no action on the complex periods in the Betti frames.
Strictness on the central mixed Hodge structures gives the dormant
flag separately in each chart.

Take \(|s|=\exp(-k^\gamma)\), \(4/5\le\gamma\le9/10\).
In Section~\ref{arcprice} the base depth is bounded here, so the
ideal frames and inverses cost \(|s|^{-O(1)}\). Truncate the scalar
arcs at \(\lceil k^{1-\gamma}(\log k)^2\rceil\). In both charts
the errors are \(o(e^{-Ck})\) for every fixed \(C\), and the
dormant input flags differ from their central values by \(O(|s|)\).
Use stability on the inputs before the subquotients. The arithmetic
chains use saturated sublattices, their quotients and the fixed
isogenies of Section~\ref{prepared}. In particular, the same finite
subgroup instructions compute the two outputs in their respective
Betti markings.

\subsection{One arithmetic prescription for both embeddings}
Use the unit anchor in the seed construction of
\cite[lines \ezl{4483}{4517}, \ezl{4640}{4707}, \ezl{4768}{4784}]{EZ}.
The elementary checkpoint vector is a difference of algebraic
cycle classes, integral after a common scaling. Its translates
span on either conjugate, and the presenting maps are differences
of restrictions to the marked smooth opens. These operations
commute with arithmetic transport. For a dual Tate factor use
the annihilator chain in the same seed. Keep sums as separate
factors. For tensor seeds use the tensor of the marked vectors
and the shuttles in one factor at a time. Thus for each seed type
one fixed arithmetic vector suffices. Each general shuttle line
may be chosen in the good open at both embeddings.

In \cite[lines \ezl{9128}{9153}]{EZ} the short paths are chosen
over a common embedded ground field. Here choose a basis of
translates of the indicated vector independently in each chart
and pair the basis columns in any order. For each pair concatenate
the two lists of shuttle lines, using a contractible loop at the
checkpoint where a shuttle is unused in that chart. Subdivide
the loops into the same number of short steps on each paired
line. Small excursions and further subdivision allow distinct
successive vertices and a strict margin for the normalized
radius-four discs in both directions. These are open conditions
on the intermediate vertices, and small perturbations preserve
the relative homotopy classes. The two embeddings agreeing on
\(\mathrm i\) represent distinct archimedean places. For embeddings \(\sigma,\sigma'\) choose an algebraic \(a\) in the fixed data field with \(\sigma(a)\ne\sigma'(a)\). The pairs of images of \(x+ya\), \(x,y\in\Q(\mathrm i)\), are dense in \(\C^2\) because the rows \((1,\sigma(a)),(1,\sigma'(a))\) are linearly independent. Thus one list of algebraic vertices in this field realizes both choices. Keep the actual checkpoints fixed.

Reserve an external coordinate for each column. Follow the inverse
path, add the original marked vector times that coordinate, and
return. At each finite level lift a vertex consistently on
repeated visits. This gives a single word in algebraic jet
operators and checkpoint permutations. The two Betti matrices
of translated columns may differ. Each is a fixed full-rank
integral matrix, so the bound on the valuations of their Smith
divisors in the proof of Proposition~\ref{energyuniform} can be
chosen simultaneously. Changes of finite-level bases relabel
the corresponding wires and tests together. No estimate for a
real lift of such a change is needed.

\subsection{Comparison at a fixed time}
Let \(L_0\) bound the normalized log order of the whole output
group on this band. Fix \(\tau>(L_0+1)/(2\delta)\).
We compare the squared distance to the reading of \(H\) at time
\(\tau\), with error at most one. We detail the specialization
of the row and selection arguments since the embeddings of the
constant data differ.

Use the same recentering, preparation of a residue and clipping
as in Sections~\ref{prepared} and~\ref{rows}, with just this
reading, no terminal scalar gates and no moving base. Take the
preparation accuracy small enough that the errors in both squared
distances total less than one, using
\((1+\tau)\sqrt{L_0}\) as a bound on the true distances. At each
level extend the field to contain the central tangential frames,
the vertex lifts and the regular units of Section~\ref{frame}.
Here we may choose the frames themselves over that field. Use
the same choices at every occurrence and allow all extensions
of the two fixed embeddings. Cusp inertia preserves the chains
and acts trivially on the final quotients. This leaves \(H\)
unchanged. The permutations, subgroup tables and scalar pivots
are fixed before sampling.

Use \(S_s=k^\gamma\), \(S_w=C_0 k\) for each cusp, and gain one.
For the constant charts of Lemma~\ref{common-germs} the only
negative exponents are in the cusp variables, bounded below by
\(-C_k-CD\). The ordinary increment slopes have sum
\(O(1+\log k)\) by Section~\ref{arcprice}. The fixed short
vertices change only the fixed chart constants. The radius and
jet bounds \eqref{common-radius}, including the inverse matrices,
therefore give in \eqref{rc-data}
\[
 \lambda S\cdot m=O(R_*),\qquad
 \omega\ll (k^{-4/5}+k^{-1})(1+\log k)+o_{B_{\rm cl}}(1).
\]
Indeed the offset before multiplication by \(\lambda/R_*\)
is \(O_k(1)+O(D(1+\log k))\), with
\(\lambda D/R_*=O(1/k)\). These bounds hold after the fixed
pivot operations in both orders of \eqref{switch}.
Proposition~\ref{matched-row} gives \eqref{rc-mean} at infinity
for each such row with a single deterministic target, since
both packets evaluate the same algebraic coefficient tensors.

Fix the field \(E\) of the geometric data, the two embeddings
and the short vertices before taking levels. Under the oriented
law of \cite[lines \psl{4276}{4316}]{PS} each cylinder has
mass \(2/[E:\Q]\). Restrict the nonnegative errors in
\eqref{rc-mean} to the two cylinders after averaging over all
places. Take two samples from the resulting conditional laws,
with independent angles between packets, and retain the common
geometric functional. Here the geometric functional is deterministic on algebraic tensors before either embedding is sampled \cite[lines \acl{386}{413}]{AC}, \cite[lines \psl{4276}{4316}]{PS}. We use the same tensor in both applications, with no claim that this functional is invariant under conjugating its entries. For global error \(\epsilon\) in one test, Markov's inequality and the two cylinder masses bound the joint failure at tolerance \(0<t\le1\) by \([E:\Q]\epsilon/t\). The union bound and the fixed-angle
selection in the proof of Proposition~\ref{joint} apply to the
pair, using one success bit for all tests in both packets at a
given replica level. Include growing lists of rational exponents,
dyadic amplitudes and normalized thresholds. After the cloud
selection and the outer limit for the grids, avoid the countable
union of their discontinuities and approximate that common cut
from the retained lists. Choose the amplitude slowly enough for
both seed energy bounds and a successful dyadic level above both
realization thresholds. Proposition~\ref{energyuniform} applies
to the seed calculation in each chart with the paths just
constructed. It needs a common grid within each chart only.

The two orders of \eqref{switch} now have equal limiting
increments for the finite approximations. The uniform quadratic
tails and integration in the proof of Proposition~\ref{joint},
followed by the preparation error bound, give
\[
 \left|d(X_1,o+\tau v_H)^2-d(X_g,o+\tau v_H)^2\right|\le1 .
\]
The notation denotes the corresponding rays in the two spaces.
Their squared speeds agree since the arithmetic subgroup is the
same. Applying \eqref{bus} gives
\[
        m_{X_1}(H)-m_{X_g}(H)
                  \le (L_0+1)/(2\tau)<\delta .
\]
This proves \eqref{constant-test}.

Finally, if \(g\) reverses \(\mathrm i\), first use the embedding
obtained by composing \(g\) with complex conjugation. The arithmetic transport for the composite is defined by any lift to the algebraic closure, since the action over \(K\) is trivial on this algebra. No Frobenius condition is needed in this fixed calculation. Geometric
complex conjugation on the two Betti realizations is rational,
agrees with arithmetic transport at two and intertwines the
comparison maps with conjugation of de Rham coordinates, including
the signs on Tate factors. Composing gives the required formula
for \(g\). This finishes the proof of Proposition~\ref{static-prop}.

\subsection{Proof of the main theorem}\label{conclusion}

Suppose \(E\) has infinite monodromy. Apply Theorem~\ref{obstruction} after the specialization of Section~\ref{classical}. Take a prime \(v\mid p\) there, outside the fixed exceptional set of Section~\ref{arc}. We have
\[
 g\chi=\chi_0,\qquad H(p)=\pr_{\chi_0}\Phi_{A,v}(e_\chi)=0.
\]
Proposition~\ref{static-prop} gives a rational isomorphism \(u_g\) and the equality \(c_g u_g b=g(c_1 b)\) on the rational algebra. In particular \(u_g^{-1}c_g^{-1}g(e_\chi)=\epsilon_{\chi_0}\). The two grids of the proof of Proposition~\ref{static-prop} have no further role.

Keep this prime fixed. In the moving comparison, choose the common band from the ranks, index range and polynomial bounds on the gauges. This gives the bound \(L\) before choosing the reading time \(b\ge2L/\delta\) and the error \(0<\eps_2\le b\delta/2\). Here \(b\) denotes time and is independent of the generator of \(F\) used in the preceding argument.

The two complex measurements have the flags of Section~\ref{defect} by Lemma~\ref{nosp}, the truncation estimates of Section~\ref{arcprice} and the preparation in Section~\ref{prepared}. For the arithmetic comparison, the zero \(H(p)=0\) supplies the coefficient bound on the correction term in \eqref{polys}. Lemmas~\ref{labels-descent}, \ref{scalargerm} and~\ref{common-germs} establish the marking and coefficient estimates for those same expressions. Proposition~\ref{relativeprop} and Section~\ref{transfercheck} give Hypothesis~\ref{mix}. In particular, the lower comparison for the midpoint uses the restricted marking of \eqref{quotient} on every sheet. This is why it is enough to compare a single entry of the first crystalline Frobenius.

By Proposition~\ref{two-gaps}, the right-hand defect is at least \(2\delta\), the left-hand defect is zero, and the two size differences vanish. The same estimates hold after averaging. Proposition~\ref{three} now gives
\[
                2\delta\le e_R\le \frac{L}{2b}+\frac{\eps_2}{b}
                                  \le\frac{3\delta}{4},
\]
which is impossible. This is the contradiction of Theorem~\ref{criterion}. It excludes the infinite monodromy of the specialization, hence also of the original summand. Regular singular comparison gives the asserted horizontal basis after finite \'etale pullback. \hfill\(\square\)

\smallskip
\noindent\textbf{Scope.}
The proof uses the local theorems of the cited preprints. It does not apply a global comparison theorem that presupposes agreement of the two embeddings on an auxiliary number field. In the moving family, the comparison after removing the full mark is the two-centre calculation of Section~\ref{unmarked}. The upper estimate with that mark is the distinct calculation of Section~\ref{designated}. In the original connection the sole vanishing condition is \eqref{pc} on \(E\).

\noindent{\footnotesize\color{quiet}The linked source-line ranges refer to the
\href{https://github.com/openai/math/blob/2c4c41bc28c6b9ea621a8ca587988cfff55c269c/history.md\#december-12-2026}{12 December 2026 release}, repository revision \texttt{2c4c41bc28c6}.}
\end{document}